\documentclass[12pt,a4paper,twoside]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=16cm,textheight=23cm,centering,headheight=16pt]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{enumitem,fancyhdr}

\setlist{nosep,leftmargin=2.1em,topsep=3pt}
\allowdisplaybreaks[2]
\theoremstyle{definition}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}

\numberwithin{equation}{section}

\title{Cycles of consecutive even lengths\\in $2$-connected graphs}
\author{Chengli Li$^1$, Yurui Tang$^2$\thanks{Corresponding author.}~~and
        Xingzhi Zhan$^2$}

\begin{document}

\maketitle
\footnotetext[1]{School of Mathematical Sciences, South China Normal University,
Guangzhou 510631, China.\newline
E-mail: lichengli0130@126.com (C. Li).}
\footnotetext[2]{Department of Mathematics, East China Normal University,
Shanghai 200241, China.\newline
E-mail: tyr2290@163.com (Y. Tang),
zhan@math.ecnu.edu.cn (X. Zhan).}

\begin{abstract}
We prove that for any integer $k\ge 3$, every $2$-connected graph of
minimum degree $k$ and order at least $2k$ contains cycles of $k-1$
consecutive even lengths. Both the order threshold and the number of
lengths are sharp. As a consequence, we prove Verstra\"{e}te's conjecture
that every graph of order $n$ containing no cycles of $t$ consecutive even
lengths has size at most $(2t+1)(n-1)/2$, with equality if and only if
the graph is connected and every block is a complete graph of order $2t+1$.
\end{abstract}

\noindent\textbf{Key words.} Cycle length; cycle spectrum; even cycle; minimum degree.

\noindent\textbf{Mathematics Subject Classification.} 05C38, 05C07, 05C40

\section{Introduction}

We consider finite simple graphs and use standard terminology. The {\it order} of a graph is its number of vertices, and the
{\it size} is its number of edges. We denote by $K_s$ and $K_{s,\, t}$ the complete graph of order $s$ and
 the complete bipartite graph whose partite sets have cardinalities $s$ and $t$, respectively.

For a positive integer $p$, a graph is said to contain \emph{cycles of $p$ consecutive
even lengths} if, for some integer $m\ge2$, it contains a cycle of each length
\[
                    2m,\ 2m+2,\ \ldots,\ 2m+2(p-1).
\]
The cycles may share vertices and edges. For $k\ge3$ we denote by $EC(k)$
the property of containing cycles of $k-1$ consecutive even lengths.

Recall that a \emph{block} is a maximal 2-connected subgraph or a cut-edge.
Each edge belongs to exactly one block and each cycle lies in a single block.

Let $k\ge3$ be an integer. Liu and Ma~\cite{LM} proved that every graph of minimum degree at least
$k$ contains cycles of $\lfloor(k-1)/2\rfloor$ consecutive even lengths.
For bipartite graphs they proved the stronger bound $k-1$. The examples
$K_{k+1}$ and $K_{k,k}$ show that both bounds are best possible.

Increasing the order alone cannot close this gap. Take any number of disjoint
copies of $K_{k+1}$. Choose one vertex in each copy and identify all the chosen vertices.
The resulting connected graph has minimum degree $k$ and can have arbitrarily
large order. Yet all its cycles lie in individual copies of $K_{k+1}$, so
it has only $\lfloor(k-1)/2\rfloor$ distinct even cycle lengths.
This example suggests excluding cut vertices.

The following is the main result of this paper.

\refstepcounter{thm}\label{thm:main}%
{\bf Theorem 1.1} {\it
For any integer $k\ge 3$, every $2$-connected graph of minimum degree $k$ and order at least $2k$ contains cycles
of $k-1$ consecutive even lengths.}

All three bounds in Theorem~\ref{thm:main} are sharp. (1) An odd cycle of order at least
five excludes $k=2$. (2) Clearly any graph of order less than $2k$ cannot contain cycles of $k-1$ consecutive even lengths.
(3) The bound \(k-1\) is sharp even for nonbipartite graphs of arbitrarily large order. For any integer \(s\ge3\), let \(G\)
be the union of \(s\) copies of \(K_{k+1}\) sharing an edge \(xy\) and otherwise vertex-disjoint. Then \(G\) is \(2\)-connected and nonbipartite,
with order \(s(k-1)+2\) and minimum degree \(k\). For any cycle \(C\) of \(G\), the graph \(C-\{x,y\}\) has at most two components,
each of order at most \(k-1\). Hence \(|C|\le 2(k-1)+2=2k\). Conversely, for each \(2\le i\le k\), two \((x,y)\)-paths of length \(i\)
in distinct copies form a \(2i\)-cycle. Thus \(G\) has exactly \(k-1\) distinct even cycle lengths, namely \(4,6,\ldots,2k\).

A related extremal problem asks how many edges a graph can have if it
contains no cycles of $t$ consecutive even lengths. Verstra\"{e}te
formulated the following conjecture in his survey~\cite[Conjecture X]{ver}.

\begin{samepage}
\refstepcounter{thm}%
{\bf Conjecture 1.2} [Verstra\"{e}te]\label{conj:verstraete} {\it
Let $t$ be a positive integer. If a graph $F$ of order $n$ contains
no cycles of $t$ consecutive even lengths, then
\[
                         e(F)\le\frac{(2t+1)(n-1)}2.
\]
Equality holds if and only if $F$ is connected and every block of $F$
is a complete graph of order $2t+1$.
}
\end{samepage}

Gao, Li, Ma and Xie~\cite{GLMX} proved Conjecture~\ref{conj:verstraete} for $t=2$.
Li, Pan and Shi~\cite{LPS} subsequently determined, for every $n$,
the maximum size of a graph of order $n$ containing no two cycles
of consecutive even lengths. Chen, Liu, Wang, Wei and
Yang~\cite{clwwy} proved the edge bound in Conjecture~\ref{conj:verstraete}
for all sufficiently large $t$.

Theorem~\ref{thm:main} yields the following corollary.

\refstepcounter{thm}\label{cor:main}%
{\bf Corollary 1.3} {\it
Conjecture~\ref{conj:verstraete} holds for every positive integer $t$.
}

We prove Theorem~\ref{thm:main} in Section~\ref{sec:proofs}.
Subsection~\ref{sec:finish} concludes the proof and derives
Corollary~\ref{cor:main} using the block decomposition.

\section{Proofs}\label{sec:proofs}

\subsection{Paths between prescribed vertices}\label{pre}
Write $|G|$ and $e(G)$ for the order and size of $G$. We identify
subgraphs with their vertex sets when convenient. Write $G[S]$ for
the subgraph induced by $S$, $G-S=G[V(G)\setminus S]$, and abbreviate
$G-\{v\},S\setminus\{v\},S\cup\{v\}$ to $G-v,S-v,S+v$.
Let $N_G(v)$ and $d_G(v)$ denote the neighborhood and degree of $v$.
Put $N_G(U)=\bigcup_{u\in U}N_G(u)$, so $N_G(U)\setminus U$ is
the external neighborhood of $U$. Subscripts restrict neighborhoods
and degrees to a set, as in $N_S(U)=N_G(U)\cap S$,
$N_S(v)=N_G(v)\cap S$ and $d_S(v)=|N_S(v)|$. We often omit $G$ or $v$, as in
$\max_U d_S=\max_{v\in U}d_S(v)$. Two vertices or sets see each
other if joined by an edge and miss each other otherwise.

Paths may be trivial. Disjoint paths are vertex-disjoint.
We list path vertices in order. For distinct roots $x,y$ of $G$,
the other vertices are nonroots and $\mathcal L_G(x,y)$ is the set
of $(x,y)$-path lengths. Paths off $xy$ lie in $G-xy$. We take
$G+xy=G$ if $xy\in E(G)$. Links between $A,B$ are disjoint paths
from $A$ to $B$ internally disjoint from $A\cup B$.
A theta consists of three internally disjoint paths with common ends.
An end block $B$ with cut vertex $c$ has interior $B-c$ and is
away from $y$ if $y\notin B-c$. For a single block we specify $c$.
A diamond is $K_4$ minus an edge, with the degree-two vertices
called tips. Let $W_5$ denote the wheel of order five.

Write $[a,b]$ for the integers from $a$ to $b$ and
$A+B=\{a+b:a\in A,b\in B\}$. For a finite nonempty set of integers,
its width is its maximum minus its minimum and its gaps are successive
differences in increasing order. Let $w_g(A)$ be the maximum width
of a nonempty subset of $A$ with gaps at most $g$, with
$w_g(\emptyset)=-1$. If such a subset has minimum at most $a$ and
maximum at least $b$, we say $A$ covers $[a,b]$. Paths cover an interval
if their lengths do, and give width $w$ if their length set $A$
satisfies $w_g(A)\ge w$. Unless specified, $g=3$.
If $a_1<\cdots<a_s$ have gaps at most $g+w$ and each $B_i$ covers
$[b,b+w]$ with gaps at most $g$, then
$w_g(\bigcup_i(a_i+B_i))\ge a_s-a_1+w$ since successive translated
intervals overlap or are at most $g$ apart. In particular, adding
$h$ consecutive integers to $A\ne\emptyset$ gives at least
$w_h(A)+h$ consecutive sums.

The following lemma extends the result of Gao, Huo, Liu and
Ma~\cite[Theorem 3.1]{GHLM} by allowing one exceptional vertex.

\begin{lem}[Chiba, Ota and Yamashita {\cite[Theorem 3]{coy}}]\label{apaths}
Let $G+xy$ be $2$-connected. Suppose at least one nonroot
has degree at least $d\ge2$ in $G$ and at most one has degree
less than $d$. Then $\mathcal L_{G-xy}(x,y)$ contains $d-1$ terms
in arithmetic progression with common difference one or two.
\end{lem}

\begin{lem}\label{t5}
Let $xy$ be an edge of a $3$-connected graph $G$ of order $n$,
$H=G-xy$, $G_0=G-\{x,y\}$ and $\mathcal L=\mathcal L_H(x,y)$.
Suppose $d_G(v)\ge d\ge3$ for every $v\in V(G_0)$.
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item Either $w_3(\mathcal L)\ge2d-5$, or $n\le2d-1$,
$\min \mathcal L\le4$, $\max \mathcal L=n-1$ and the gaps in $\mathcal L$ are at most three.
\item $w_3(\mathcal L)\ge d-1$ unless $G=K_{d+1}$, or
$G_0=K_d$ and $N_H(x),N_H(y)$ partition $V(G_0)$.
\item If $G\ne K_4$ and no two elements of $\mathcal L$ differ by two,
then two differ by three and $H$ contains two even cycles
differing in length by two.
\end{enumerate}
\end{lem}

Lemma~\ref{t5}(i) gives $w_3(\mathcal L)\ge\min\{2d-5,n-5\}$.
In (ii) call $G_0$ an exceptional clique in the two cases,
the complete type with $\mathcal L=[2,d]$ and the partition type with
$\mathcal L=[3,d+1]$. In the latter case each root sees at least two vertices of $G_0$.

\begin{lem}[Gao, Li, Ma and Xie {\cite[Theorems 5 and 13]{GLMX}}]\label{lem:sum}
Let $G+xy$ be $2$-connected and $d_G(v)\ge d\ge3$ for every
nonroot $v$. If $d_G(u)+d_G(v)\ge2d+1$ for each edge $uv$ of
$G-\{x,y\}$, then $\mathcal L_{G-xy}(x,y)$ contains $d$ consecutive
integers or $d-1$ terms in arithmetic progression with common
difference two.
\end{lem}

If the degree-$d$ nonroots are independent, Lemma~\ref{lem:sum}
gives Lemma~\ref{t5}(ii) since $2d-4\ge d-1$. We prove (ii)
in general and use Lemma~\ref{lem:sum} for $d=3$ in Subsection~\ref{triroot}.

\begin{lem}[Menger's theorem and the fan lemma, see {\cite[Section 4.2]{West}}]\label{lem:menger}
Let $G$ be $k$-connected and $A,B\subseteq V(G)$. Then $G$ has
$\min\{k,|A|,|B|\}$ disjoint paths from $A$ to $B$ with all
internal vertices outside $A\cup B$. If $v\notin B$, there are
$\min\{k,|B|\}$ paths from $v$ to distinct vertices of $B$,
pairwise disjoint except at $v$ and meeting $B$ only at their ends.
\end{lem}

We use Lemma~\ref{lem:menger} for links given by connectivity.

\begin{lem}\label{minside}
Let $M+xy$ be $2$-connected of order at least four with nonroot
degrees at least three. If it has a $2$-cut, choose one, $\{p,q\}$, with
an inclusion-minimal component $U$ avoiding $x,y$.
Then $M[U\cup\{p,q\}]+pq$ is $3$-connected and its $(p,q)$-paths
off $pq$ extend to $(x,y)$-paths in $M-xy$ with fixed length increase.
\end{lem}
\begin{proof}
The edge $xy$ ensures existence and degree gives $|U|\ge2$.
Since $pq$ is present, any further $2$-cut would cut off a smaller
component in $U$. Links from $\{x,y\}$ to $\{p,q\}$ in $M+xy$
exist by Lemma~\ref{lem:menger} and avoid both $U$ and $xy$.
\end{proof}

The choice of $C$ below is similar to that in the proof of
Lemma~7 of Gao et al.~\cite{GLMX}.

\begin{lem}\label{nonsep}
Let $G$ be obtained from a $3$-connected graph by subdividing at
most one edge once. Let $Z$ be connected and contain an original
vertex. If $G-Z$ has an even cycle, it has one $C$ of length $2r$
such that the component $R$ of $G-C$ containing $Z$ contains
all original vertices off $C$. Unless $C$ induces $K_4$,
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item $C$ has at most one chord, which divides it into even arcs,
\item $T=N(R)\cap C$ has at least three members and misses at most
three positions. Joining members of $T$ at distance $r-1$ or $r-2$
on $C$ gives a connected graph.
\end{enumerate}
\end{lem}
\begin{proof}
Maximize $|R|$, then minimize $|C|$. Each component of $G-C$
containing an original vertex has at least three attachments by
$3$-connectivity. From any other such component take a subdivided
claw with leaves $i,j,k$ on $C$. If $R$ sees another vertex $v$
of $C$, the claw and $C-v$ contain a theta, hence an even cycle.
Otherwise $R$ sees all three leaves and the three arcs closed
through the claw have even total length. Either way an even
cycle omits a neighbor of $R$, enlarging $R$.

A chord spans even arcs by minimality. Two noncrossing chords
shorten internally disjoint arcs by odd amounts. Crossing chords with opposite
arcs give even cycles totaling $2r+4$. Thus only $K_4$ permits two.
By degree, four positions outside $T$ require $r\ge4$, a chord
and a two-edge path through the isolated subdivision vertex with
four distinct ends. This path spans odd arcs by minimality, each
of length at least three since its ends are nonadjacent. The same
argument applies, with crossing total $2r+6$.

For $r\le3$ use $|T|\ge3$. Otherwise renumber along the odd step,
coprime to $2r$, obtaining steps $1,h$ with $2\le h<r$. At most
three deletions leave at most three intervals, so disconnection
gives a component consisting of one interval $A$. Each component
has size at least two by degree. The complementary interval has
at least four positions including its two deleted ends. If
$h\le |A|+1$, its second position from either end also sees $A$.
Otherwise $A+h$ lies strictly inside it. Both give four external
neighbors of $A$.
\end{proof}

Let $xy$ be an edge between original vertices and suppose the
original graph is not $K_4$. For at least one of the roots,
deleting it from the original graph leaves a graph containing a
theta. Otherwise both deletions leave cycles, and their common path
has an internal vertex of degree two in the original graph.
The theta survives subdivision and contains
an even cycle. By symmetry take $Z=\{x\}$ above. If $C$ induces
$K_4$, link $x,y$ to it and use lengths one and three. Otherwise
for $y\in C$ reach a neighbor of $y$ in (ii) from $x$ through $R$.
For $y\in R$, link $x,y$ to $C$, extend their portions in $R$ to
a spanning forest of two trees and attach $T$ as leaves, retaining
the links. Some edge in (ii) joins the trees. The two arcs give
$(x,y)$-lengths off $xy$ differing by two or four.

For the next lemma apply Geelen's result to the bridge of the given cycle containing $Z$.

\begin{lem}[Geelen {\cite[Lemma 3.1]{Geelen}}]\label{lem:geelen}
Let $G$ be $3$-connected and let $G[Z]$ be connected, where
$\emptyset\ne Z\subseteq V(G)$. If an edge $e$ lies on a cycle of
$G-Z$, then it lies on an induced cycle $C$ of $G$ disjoint from
$Z$ such that $G-C$ is connected.
\end{lem}

\begin{lem}\label{source}
Let $F$ be 2-connected, $a\in Z\subseteq F-c$ and $U$ the
degree-two vertices other than $a,c$. Then for some $z\in Z$
two $(z,c)$-paths differ in length by
\begin{enumerate}[label=\textnormal{(\roman*)}]
\item one to three if no two members of $U-Z$ share a neighbor
other than $c$ (for $Z=\{a\}$ we may interchange $a,c$),
\item one or two if members of $U-Z$ are pairwise at distance at
least three.
\end{enumerate}
We take $Z=\{a\}$ unless specified.
\end{lem}
\begin{proof}
Suppress $U$. For parallel edges, link $a,c$ to their ends $x,y$
respectively and expand two such edges to a cycle $C$.
Otherwise join $a,c$ and use Lemma~\ref{minside}, taking the
whole graph if $3$-connected. Denote the boundary reached from
$a,c$ by $x,y$ respectively. Deleting $x$ from this $3$-connected
graph leaves a cycle through $y$. By Lemma~\ref{lem:geelen}
we can take it induced with connected complement, so every cycle
vertex sees the component of $x$. Restore subdivisions to get $C$.
In either case we can link $a,c$ disjointly to any vertex of
$C-(U\cup\{y\})$ and to $y$, respectively, meeting $C$ only there.

The two positions giving arc lengths to $y$ differing by one
on an odd cycle or two on an even cycle are at distance at most
two. Either works if outside $U-Z$, starting there if in $Z$.
If both lie in $U-Z$, only (i) remains. On an even cycle they
share the antipode of $y$, distinct from $c$. On an odd cycle
they are consecutive. A triangle would exhaust $F$ by $2$-connectivity,
leaving no room for $a,c$. The next position gives difference three
and lies outside $U-Z$ since it shares a neighbor other than $c$
with one of the two.
\end{proof}

\begin{lem}\label{terminalblock}
Assume Lemma~\ref{t5}(ii) for $d\ge3$. Let $B$ be $2$-connected
with degrees at least $d$ off $c$. For $h\ne c$ we have
$w_3(\mathcal L_B(h,c))\ge d-1$ unless a $2$-cut of $B+hc$ bounds
an exceptional clique off $h,c$. Each clique vertex has degree $d$
in $B$ and can replace $h$ to give this width.
\end{lem}
\begin{proof}
Apply Lemma~\ref{t5}(ii) to $B+hc$ or the side in Lemma~\ref{minside}.
If $B+hc$ is exceptional, $d_B(h)\ge d$ forces the complete type
with $hc\in E(B)$, giving $[1,d]$. Otherwise reach the nearer
exit $p$ from $c$. From any clique vertex to $p$ use $[1,d]$
if adjacent, $[2,d+1]$ otherwise, ending via another neighbor of $p$ for lengths at least two.
For the maximum insert the other exit between clique vertices
in the complete type or after a nonadjacent start in the partition type.
\end{proof}

\begin{lem}\label{swap}
Assume Lemma~\ref{t5}(ii) holds for $d=s$. Let $B$ be $2$-connected, $W=B-c$ and $p,q$ outside $B$,
at least one seeing $W$. Assume vertices in $W$ have degree
at least $s+1\ge4$ counting neighbors in $B$ and $p,q$.
From $c$ to one of $p,q$ through $W$ we have
width $s-1$ unless $W=K_{s-1}$ complete to $c,p,q$.
\end{lem}
\begin{proof}
Take $p$ seeing $W$. Adjoining $p$ and joining $pc$ gives
$2$-connectivity. Lemmas~\ref{minside} and~\ref{t5}(ii) at degree
$s$ leave only an exceptional clique $F$ with exits $u,v$ linked
to $c,p$ respectively. Each member sees $q$ by degree. From $u$
through $F$ to $q$ we have $[2,|F|+1]$, enough unless $|F|=s-1$.
Then insert $v$ between clique vertices unless $v=p$. In that
case $F$ attaches in $B$ only at $u$, forcing $u=c$ and $F=W$.
\end{proof}

\begin{lem}\label{arm}
Let $U$ be connected, $z,p,q$ outside it, $z$ seeing $U$.
In $B$ formed by adjoining $z$, assume degrees on $U$ at
least $s+1\ge4$ counting also $p,q$, and each end interior
away from $z$ sees $p$ or $q$. Assume Lemma~\ref{t5}(ii) holds for $d=s$. Then
\begin{enumerate}
\item from $z$ through $U$ to one exit $p,q$ we have
width $s-1$, or
\item to each exit, allowing also the other, we have
$2s-1$ consecutive lengths, or
\item $U=K_{s-1}$ complete to $z,p,q$.
\end{enumerate}
\end{lem}
\begin{proof}
If (1) fails, every end block away from $z$ is $2$-connected by
degree and has the clique form by Lemma~\ref{swap}. For two such
blocks, from the first attachment reached off both interiors
use $[2,s]$ to $p$ or $[4,2s]$ via $q$ and the other clique.
Otherwise $B$ is a chain since $B-z$ is connected. One block
gives (3). A penultimate cut-edge forces the last attachment
to see an exit, giving $[1,s]$. In a $2$-connected penultimate
block vary the traversal by one to three and append $[2,s]$.
Failing this, Lemma~\ref{source}(i) gives two internal degree-two
vertices sharing a neighbor $v$ other than the entry. Thus $s=3$
and both see $p,q$. Avoiding $v$, reach the first and go to $p$
directly or via $v$ and the other.
\end{proof}

We use the notation of Lemma~\ref{t5} through Subsection~\ref{startsec}.
We prove (iii) directly and (i), (ii) by induction on $(d,n)$
in lexicographic order.

\begin{proof}[Proof of Lemma~\ref{t5}\textup{(iii)}]
Assume $G\ne K_4$ and no two lengths differ by two. Choose
$C,R,T$ as after Lemma~\ref{nonsep}, with $|C|=2r$. Then $R=G-C$,
$C$ does not induce $K_4$ and only chord ends can be missing
from $T$. On $T$ join positions at distance $r-1$ to form $Q$.
Add pairs admitting two paths in $G[C]$ differing by three to form $Q'$.
If $y\in C$, an edge incident with $y$ realizes its difference
by reaching the other end from $x$ through $R$. Otherwise let
$M$ be the block of $R$ containing $xy$. For $z\in M$ let $R_z$
consist of $z$ and the components of $R-M$ seeing $z$. Label
each member of $T$ by all $z$ for which it sees $R_z$. At least
two labels occur by $3$-connectivity. An edge with distinct labels
at its ends realizes its difference by linking $x,y$ to these
labels in $M$ and continuing through their parts. Thus $Q$ is
disconnected, $r\ge3$, and connectivity of $Q'$ suffices for
difference three.

First obtain the even cycles. For odd $r$, a whole parity class
lies in $T$ and induces an odd cycle in $Q$. Attach its vertices
as leaves to a spanning tree of $R$. Some edge of this odd cycle
joins vertices of the same tree color. Close their tree path
by either arc. For even $r$, the step $r-1$ is coprime to $2r$,
so both chord ends are missing. Number them $0,2s$ with $2s\le r$.
Join $s,s+r+1$ through $R$. Their arcs have lengths $r-1,r+1$
and the paths using the chord have lengths $r,r+2$. Close with
the appropriate parity. In both cases the common path avoids $xy$,
whose deletion would otherwise give the forbidden difference.
For a chord cutting off an arc $0,\ldots,2e$ with $e\ge2$,
position $e-1$ reaches $0$ directly or via $2e$ in $e-1,e+2$
steps. Thus in $Q'$ it joins every internal vertex of the other
arc. By symmetry this connects both interiors unless $e=r-1$.
Then steps $e,e-1$ inside the long arc give differences two and
three, the latter via the chord. These connect its interior since
$i,i+1$ both join $i+e$ for $1\le i<e$. The short arc midpoint
joins $e-1$. Each chord end in $T$ has an interior neighbor in
$Q$, proving connectivity of $Q'$.

Without a chord, $r$ is odd and $Q$ consists of the two cycles
on the parity classes $A,B$. Thus $y\in R$ and each class has
one label, say $w,z$ respectively. Fix the links in $M$. Distinct
$b,b'\in B$ cut off even arcs. One midpoint lies in $A$, giving
equal lengths from $b,b'$. Moving one step from the other midpoint
gives lengths to $A$ differing by two. Hence no vertex of $R_z$
sees both. Adjoin to $R_z$ a vertex $c$ seeing $z$ and all vertices
seeing $B$. Degrees off $z,c$ remain at least three, and any
component cut off from $z,c$ by one vertex would be cut off in $G$.
By Lemma~\ref{apaths} take two $(z,c)$-paths off $zc$ differing
by one or two and redirect their last edges to $B$. For difference
two continue equally to $A$. For difference one extend the longer path by two
more steps than the shorter or, for coincident ends, by four fewer
using the arcs to a vertex at distance $r-2$. Finish through $R_w$.
\end{proof}

Adding a vertex adjacent only to $x,y$ gives the following form
of the closure theorem.

\begin{lem}[Bondy and Chv\'atal {\cite{BC}}]\label{lem:bc}
Let $x,y$ be distinct vertices of a graph $G$ of order $n$.
If $u,v$ are nonadjacent and $d_G(u)+d_G(v)\ge n+1$, then $G$
has a Hamiltonian $(x,y)$-path if and only if $G+uv$ does.
\end{lem}

For $d=3$, Lemma~\ref{apaths} gives Lemma~\ref{t5}(i), and (iii)
gives (ii). Let $d\ge4$. If $n\le d+3$, then $2d\ge n+1$, so
completing $G_0$ by Lemma~\ref{lem:bc} gives $n-1\in\mathcal L$.
Lemma~\ref{apaths} leaves at most two missing lengths in $[2,n-1]$.
Order $d+1$ forces the complete type. At $d+2$ either
$2\in\mathcal L$ or we have the partition type. At $d+3$ a neighbor
of $x$ missing $y$ misses at most one other vertex, so
$\min\mathcal L\le3$. This proves both assertions since $n\le2d-1$.
For $n\ge d+4$, (i) implies (ii) since $n-5\ge d-1$.

Let $(d,n)$ be the lexicographically least pair for which (i)
fails. Thus $d\ge4$, $n\ge d+4$ and $w_3(\mathcal L)<w=2d-5$.
Both (i) and (ii) hold for smaller pairs. Put $X=N_H(x)$ and
$Y=N_H(y)$.

\emph{The graph $G_0$ is $2$-connected.}
Otherwise each end block is $2$-connected since $\delta(G_0)\ge2$,
and its interior sees both roots by $3$-connectivity. From either
root to the attachment, ignoring the other, Lemma~\ref{apaths} gives
width $d-3$. Two ends suffice if either gains one. Thus by
Lemma~\ref{swap} at $s=d-1$ each interior is $K_{d-2}$ complete
to its attachment and both roots. Joining two attachments by a path
of length $\ell$ gives $[4+\ell,2d-2+\ell]$ besides $[2,d]$ via
one clique. Hence $\ell\ge d$ and cannot vary by one to three.

In any intervening $2$-connected block take one cut vertex $c$
as target and the others as starts. Any variation by one to three
extends to the attachments of end blocks beyond the two cuts.
Thus Lemma~\ref{source}(i) forces two noncut vertices of degree
two sharing a neighbor $v\ne c$. Hence $d=4$ and both see $x,y$.
From $c$ avoiding $v$, reach the first of them and go to $x$
directly or via $v$ and the other. This difference of two and
width one to $y$ through an end clique beyond $c$ give width three.
Deleting all end interiors therefore leaves a tree whose leaves
are attachments. The neighbor of a leaf
has no end clique since $\ell\ge d$. If it has degree two, then
$d=4$ and it sees both roots, giving length five via both vertices
of the leaf clique besides two via one. Thus it has degree at least three. On a longest path
the second vertex then has two leaf neighbors, contradicting $\ell\ge d$.

\begin{proof}[Exclusion of $d=4$ in Lemma~\ref{t5}]
Here $n\ge8$ and $w=3$. Let $x\in R\subseteq V(H)-\{y\}$ with
$|R|\ge2$, and let $C$ be the component of $y$ in $H-R$.
If $|C|>1$, take any end block $B$ away from $y$ with attachment
$c$ and interior $W$. Then $|N_R(W)|\ge2$. Indeed, if
$N_R(W)\subseteq\{r\}$ for some $r\in R$, deleting $c,r$ separates
$W$ from the nonempty set $R-\{r\}$, contrary to $3$-connectivity.
Use prefixes from $x$ into $W$ internally in $R$ and a fixed
$(c,y)$-path off $W$.
Suppose $d_R\le2$ on $W$ and the set $Z$ of vertices admitting
prefixes differing by two contains all those with $d_R=2$.
Then $B$ is $2$-connected and every degree-two vertex except
possibly $c$ lies in $Z$. If $Z\ne\emptyset$, Lemma~\ref{source}(ii)
gives a difference of one or two to $c$ from some $z\in Z$, yielding
width three with its prefixes. Hence $Z=\emptyset$ and $d_R\le1$.

Suppose distinct $a,b\in X$ have two common neighbors $u,v$ in $G_0$.
Take $R=\{x,a,b,u,v\}$. We reach $a,b$ in $1,3$ steps and $u,v$
in $2,4$. Seeing $x$ and another vertex gives $1,4$ or $1,3,5$,
and seeing both pairs gives $2,5$. Thus $W$ cannot exist since it
would give $Z\ne\emptyset$ with all vertices of $R$-degree two.
Hence $Y$ lies in $R$ and is one pair, since seeing both
pairs gives lengths two and five. Interchange the roots to obtain
the same conclusion for $X$.
Thus $X=\{a,b\}$ and $Y=\{u,v\}$ by $3$-connectivity.
Each remaining component sees both pairs. If a vertex $z$ sees
both pairs, say $a,u$, then $xbvazuy$ and $xauy$ give six and
three. Otherwise identify each pair to a root
on one component, retaining degree at least three. Joining the roots gives
$2$-connectivity here and below since each piece after a vertex
deletion still sees a root. Extend the paths of Lemma~\ref{apaths}
by two or four edges via the unused members.

Henceforth neither root admits such a pair. If $d_R\le1$ on $W$
and each vertex seeing $R-x$ admits consecutive prefixes, apply
Lemma~\ref{terminalblock} at degree three from one of them.
Width two suffices, so there must be an exceptional pair. Both
vertices see $x$ by degree and the replacement assertion. Neither
exit can be $y$ since the other would cut $G_0$. Thus the exits
are two common neighbors in $G_0$, already excluded.

If a root lies on a triangle avoiding the other, choose such a
root $x$ of minimum degree, with triangle $xab$. Take $R=\{x,a,b\}$.
Then $|C|>1$, else $Y=\{a,b\}$ and $x$ sees outside. Some $z\in W$
sees $a,b$, else two neighbors in $R$ give $1,3$, leaving
$d_R\le1$ and consecutive prefixes via $R-x$, already excluded.
Add $z$ to $R$. Still $|C|>1$, else the old $C$ was the edge $zy$
since $z$ was not a cut vertex. Then $xz$ is present by degree
and $|X|>|Y|$ as before. Now we reach $a,b$ in $1,2,3$ steps and
$z$ in $2,3$. Seeing $x$ and another gives $1,4$, and no outside
nonroot sees $a,b$. Again the two prefix arguments apply.

Thus $X,Y$ are independent. Let $|X|\le|Y|$. Suppose
$T=N_X(s)$ has size at least two for some $s\in G_0$. Take
$R=\{x,s\}\cup T$. Each outside nonroot sees at most one vertex
of each part. Thus $W$ misses $T$ by prefixes $2,4$.
If $C=\{y\}$ then $X=Y=T$ with $|T|\ge3$ by $3$-connectivity.
Remove $t\in T$ from $R$. Now $y$ is a leaf at $t$, which sees
outside $R+y$ by degree. Hence $t\notin W$ and $W$ misses $x$,
so it sees $T-t$, again impossible since $|T-t|\ge2$.

Thus $N_R(W)=\{x,s\}$. From a vertex seeing $s$,
Lemma~\ref{terminalblock} gives width two to $c$ since $X$
is independent. It suffices to vary the approach to $s$ by one
to three. For a second such interior adjoin $x,s$ and join them,
giving $2$-connectivity at degree three by $3$-connectivity
after omitting its attachment. In another component of $H-R$,
two neighbors in $R$ at one vertex give three besides two.
Otherwise split its attachments into two nonempty groups, isolating
$x$ or $s$ if seen, and identify each group to a root.
Apply Lemma~\ref{apaths} at degree four.
Extension to $x,s$ via $T$ adds zero or one edge if either is
seen and two otherwise, so the three lengths still give the variation.

Thus $H-R=C$ is a chain of blocks. Adjoin $h$ seeing $y$ and all
vertices seeing $T$. The block on $hy$ contains all neighbors of $h$,
at least three by degree at $T$ since only $y$ can see two of $T$.
Off $h$ it is a terminal segment of the chain. Except at its entry,
degrees off $h,y$ remain at least three. Apply Lemma~\ref{apaths},
restoring first edges via $T$ with one or three extra steps.

Now each vertex of $G_0-X$ sees at most one of $X$. Take
$R=X+x$. If $y$ is isolated in $H-R$, then $X=Y$ and we remove
any $z\in X$ from $R$, making $y$ a leaf at $z$, which sees $G_0-X$
by degree. Write $b,U$ for the attachment and interior of the chosen
end block, $2$-connected by degree. Adjoin a root seeing $b$
and all vertices of $U$ seeing $S=N_X(U)-b$. Any pair cutting
off vertices from the new root also separates them in $G$, giving
$3$-connectivity. Degrees on $U$ remain at least four. Induct to
$b$, restoring first edges via $S$ and continuing off $U$.
Thus $U$ is exceptional. Via each of at least two members of $S$
we reach $b$ in $[3,5]$ or $[4,6]$ in the two types. Each sees
just one clique vertex, else insert it on a longest traversal
from another attachment. Take $R=\{x,b\}\cup U\cup S$. Here
$b\ne y$ by independence of $Y$. Each $s\in S$ admits $4,5,6$
via another member and the $4$-clique on $U+b$ or $U$. Thus $y$
misses $S$ to avoid two and five, so $|C|>1$. In $R$, vertices of $W$ see only
$b$ and at most one of $\{x\}\cup S$. Hence $W$ sees $b$. All its
neighbors in $W$ admit prefixes differing by two, a contradiction.
\end{proof}

Henceforth $d\ge5$. By symmetry assume $|X|\le|Y|$.

\begin{lem}\label{cut}
No $3$-cut of $G$ containing $x$ or $y$ separates two nonroots.
\end{lem}
\begin{proof}
By symmetry suppose two components of $G-\{x,p,q\}$ meet $G_0$.
Since $G_0$ is $2$-connected, $p,q\ne y$. Any component $U$ off
$y$ sees $x,p,q$ and satisfies Lemma~\ref{arm} for $z=x,s=d-1$
by $3$-connectivity. From $x$ through $U$ to either exit, say $p$,
we also have width $d-2$ by Lemma~\ref{apaths}, excepting $q$
or, if it sees $U$ just once, omitting it and excepting its neighbor.
Joining $xp$ gives $2$-connectivity since each piece after a
deletion in $U$ sees two of $x,p,q$.

If $y$ is isolated it sees both exits. Apply Lemma~\ref{arm}
to two other components. In (1) traverse the second with width
$d-3$ ignoring $x$, then append the edge to $y$. In (2) go directly
to $y$. Two cliques give $[5,2d-1]$ via both and $[3,d]$ via one.
Otherwise take an end block away from $y$ in its component, with
attachment $c$ and interior $W$. It is $2$-connected by degree and
$W$ sees $p$ or $q$. Width $d-3$ through $W$ to $c$ suffices with
the traversal of width $d-2$ and a fixed tail. Thus Lemma~\ref{swap}
at $d-2$ gives $W=K_{d-3}$ complete to $c,p,q$ and by degree to
$x$. In (1) allow the unused exit to get $[2,d-1]$ to $c$.
In (2) avoid that exit. In (3) use $[4,2d-2]$ via both cliques,
inserting $q$ in $U$, and $[2,d-2]$ via $W$ alone.
\end{proof}

Thus $G-x$ is $3$-connected up to suppressing $y$ if of degree
two, merging parallel edges. Any cut after suppression would
still separate nonroots before suppression.

\begin{lem}\label{dense}
We have $n\ge2d+u_0$, where $u_0=\lceil2d/3\rceil+1\ge5$.
\end{lem}
\begin{proof}
Suppose $3n\le8d+2$, so $n\le3d-1$. Put $p=\min\mathcal L$,
$Q=\max\mathcal L$. If $Q=n-1$ and $p\ge5$, the first and last
internal vertices of a shortest path have disjoint closed neighborhoods
meeting it in six vertices altogether. Hence
$n\ge2(d+1)+p-5$ and $Q-p\ge2d-4$.

If $Q<n-1$, take a component $A$ off a longest path $P$, with
attachments $z_1,\ldots,z_r$ in order, $r\ge3$. Put $S_i=N_A(z_i)$,
$\ell=\operatorname{dist}_A(S_1,S_r)$ and let $M_i$ be the maximum
length between $S_i,S_{i+1}$ in $A$, allowing zero. Each intervening
segment has length at least $M_i+2$, while $z_1,z_r$ can be joined
through $A$ in $\ell+2$ steps. Hence
$Q-p\ge2r-4+\sum M_i-\ell$. We show $\sum M_i\ge2h+\ell$ for
$h=d-r$. Assume $h>0$ since otherwise the triangle inequality
suffices. If $A$ has a leaf, it sees all attachments, so $h=1,\ell=0$. At least two also see another vertex
by $3$-connectivity, giving at least two terms $M_i\ge1$.

Otherwise take an end block $B$ with interior $U$ or $B=U=A$
for one block. Put $t=\max_U d_P$, $f=d-t$. Project $s_i\in S_i$
to the nearest $a_i\in B$ at distance $\lambda_i$, choosing three
distinct projections by three disjoint links from $B$ to $P$.
If $a_i=a_{i+1}$ then $M_i\ge|\lambda_i-\lambda_{i+1}|$.
At each change, at most one access path is nontrivial, so
\[
 M_i\ge\lambda_i+\lambda_{i+1}+
 \max\{f,\operatorname{dist}_B(a_i,a_{i+1})+f-2\}
\]
by Lemma~\ref{apaths} excepting the attachment of $B$ (direct for
$f\le2$). Summing over $j\ge2$ changes and the intervening terms
gives $\sum M_i\ge\max\{jf,\ell+j(f-2)\}$ by the triangle inequality.
This suffices if $t\le r-2$ or a maximizer sees both extremes.
Otherwise it misses only $z_1$, say. Using it in $S_2\cap S_r$
gives $M_1\ge\ell+f-2$. Some $S_i$ with $i\ge2$ allows a different
projection, giving another term at least $f$, as required.

Thus if all gaps are at most three, (i) holds. Choose consecutive
elements $a<q$ of $\mathcal L$ with $q-a\ge4$, and let
$P=v_0\ldots v_q$ be an $(x,y)$-path in $H$. Shortening $P$ by
one, two or three edges would give a length strictly between $a$
and $q$. Hence every chord $(i,j)$ satisfies $j-i\ge5$.
No two chords differ by $(h,t)$ with
$h,t>0$ and $3\le h+t\le5$, since reversing the middle saves
one to three edges.
Suppose $q\ge9$. Set $s=\min\{1,q-9\}$ and count degrees at
$v_{s+1},\ldots,v_{s+8}$. Among eight consecutive positions,
forbidding differences $3,4,5$ allows at most three choices,
the first and at most one offset in each of $\{1,6\},\{2,7\}$.
This bounds the neighbors of each vertex off $P$ in the count.

Put $\Delta_r=\{(u,v):1\le u\le v\le r,\ u\le8\}$. Mark the
counted ends $v_j,v_i$ of each chord $(i,j)$ respectively by
$(i+1,j-4)\in\Delta_{4+s}$ and $(i-s,j-5-s)\in\Delta_{q-5-s}$.
Interlace the first two diagonals as $11,12,22,23,\ldots$,
writing $uv$ for $(u,v)$. The chord condition forbids index
differences $3,4,5$, so at most three marks occur per eight
positions. Removing these diagonals leaves $\Delta_{r-2}$ after
subtracting two from the second coordinate.
Thus $\Delta_4$ has at most $3+3=6$ marks. Equality requires
$13,14,24$, excluding $11,12,34,44$ and forcing $22$.
In $\Delta_3$ the incompatible pairs $(11,23),(12,33)$ leave
at most four marks, so $\Delta_5$ has at most $4+4=8$.
Each removed pair of diagonals contributes at most six marks
in at most sixteen positions. Induction gives at most $3r-6$
for $r\ge4$. For $q=9$ both arrays cannot attain six since
$(1,6)$ corresponds to $22$ and $11$. For $q\ge10$ one array
is $\Delta_5$. Either way there are at most $3q-16$ marks, giving
$8d\le16+(3q-16)+3(n-q-1)=3n-3$, a contradiction.

Hence $a\le4$. In the $2$-connected graph $G_0$,
no path between distinct members of $X,Y$ has length $a-1,a,a+1$.
For $a=2$ choose a common neighbor and one further member of
each set, distinct by $3$-connectivity. Their closed neighborhoods
are disjoint and pairwise nonadjacent, so $n\ge2+3(d-1)+1$.

For $a=3$ take adjacent $u\in X,v\in Y$. By symmetry some
$z\in X-\{u,v\}$ misses $v$. Otherwise extra choices on both
sides give length two if coincident and three if distinct.
If $Y=\{u,v\}$, an extra choice in $X$ reaches $u$ via $v$.
Thus $z$ is at distance at least five from $v$ and four from $u$.
The closed neighborhoods of $u,v$ together have size at least
$2d-4$ since they have no common neighbor. Two disjoint links
to the closed neighborhood of $z$ require two more vertices.
Thus $n\ge2+(2d-4)+(d-1)+2=3d-1$. Equality forces $z\in Y$,
hence distance at least five also from $u$, requiring more vertices.

For $a=4$ take $uzv$ between $X,Y$ in $G_0$, with respective
nonempty neighborhoods $A,C,B$ in $F=G_0-\{u,z,v\}$. In $F$,
$C$ is at distance at least three from $A\cup B$, and distinct
choices from $A,B$ at least four apart, else $u,v$ have a path
of length three to five. Extending $uzv$ shows $A$ misses $x$
and $B$ misses $y$. Hence degrees in $F$ are at least $d-2$ on
$A\cup B$ and $d-3$ on $C$. Distinct choices from $A,B$ and one
from $C$ give $n\ge5+2(d-1)+(d-2)$ by disjoint closed neighborhoods.
Otherwise $A=B=\{p\}$, forcing $d=5$, $uv$ present and $u,v$
adjacent to both roots. Neither $z$ nor any $q\in C$ sees a root
by $zupv,qzuv$ and symmetry. The disjoint closed neighborhoods
of $p,q$ in $F$ have sizes at least four and five, so cover $F$
since $n\le14$. Extending $puzv$ or $qzu$ at its first vertex
excludes root neighbors there. This leaves $X=Y=\{u,v\}$,
a contradiction.
\end{proof}

\subsection{Paths through two disjoint subgraphs}\label{pairs}\label{prefixsec}

\begin{lem}\label{tripod}
Let $V(G)=Z\cup U$ with $Z=\{a,c,t\}$ disjoint from the nonempty
connected set $U$. Suppose each nonempty subset of $U$ has at
least three external neighbors. For each pair in $Z$, consider
the paths joining the pair with at least one internal vertex
and all internal vertices in $U$. Suppose no two of these paths
differ in length by $2,3,4$ or $5$. Then $G[U]$ is a tree or has just one cycle, a triangle. Unless a leaf of $G[U]$ sees $a$, there is such an
$(a,t)$-path of length at most six.
\end{lem}
\begin{proof}
Completing $Z$ gives $3$-connectivity. For an even cycle in $U$,
choose $C,R$ by Lemma~\ref{nonsep} and link $Z$ to $C$ three times.
A $K_4$ on $C$ gives traversals of lengths one and three. Otherwise
extend the links in $R$ to a spanning forest rooted at $Z$, attaching
$N_C(R)$ as leaves. A step in Lemma~\ref{nonsep}(ii) joins different
trees, giving difference two or four.

Thus every block in $U$ is an edge or an odd cycle, since a theta
contains an even cycle. On a $(2r+1)$-cycle, $r\ge2$, each vertex
with its branches sees $Z$ by hypothesis. The nonzero steps
$r-1,r-2$ connect the cycle, so some step joins branches seeing
distinct terminals, giving difference three or five. For two triangles
take a shortest joining path, possibly trivial. At each end the other
two vertices with their branches see at least two terminals. Extend
to distinct terminals, varying each triangle traversal by one.

A singleton or bare triangle suffices. If no leaf sees $a$, all see
$c,t$, so no two are at distance two to five. Take a longest path
from a leaf to the triangle, stopping on first contact, or a diameter
in a tree. If its length is at most two or three, respectively, every
vertex is within four steps of a leaf, giving the desired path.
Otherwise the vertex two steps from the initial leaf has no side
branch, since one would end in another leaf within two further steps.
It sees a terminal, necessarily $a$ since $c,t$ would give
$(c,t)$-lengths two and four.
\end{proof}

\begin{lem}\label{smallarm}
Let $F+pq$ be $3$-connected, $pq\notin E(F)$, and let
$U=F-\{p,q\}$ have order $t\le2d_1-1$. Suppose $d_F(u)\ge d_1+1$
for each $u\in U$, where $d_1\ge3$. For $z\in U$ the $(z,p)$-lengths
in $F$ have maximum $t+1$, minimum at most three and gaps at most
$\max\{2,t-d_1\}$. If $t\le d_1+2$ the minimum is at most two.
Thus their width is at least $d_1$, and at least $d_1+1$ if $t\ge d_1+2$.
\end{lem}
\begin{proof}
Degree gives $t\ge d_1$. For a Hamiltonian path complete $U$ by
Lemma~\ref{lem:bc} since $2d_1+2\ge t+3$. Order $U$ from $z$ to a
neighbor of $p$ with two neighbors of $q$ consecutive and insert $q$.
This is possible since the two neighborhoods each have size at least
two and their union has size at least three.
In $U$, $\delta(U)\ge d_1-1$ gives diameter at most two. Thus some
$(z,p)$-length lies in $[2,3]$. If $zp$ is absent and $t\le d_1+2$,
then $d_U(z)\ge d_1$ forces a common neighbor. Lemma~\ref{apaths}
excepting $q$ gives $d_1$ lengths of step one or two in $[2,t+1]$.
At most $t-d_1$ positions lie outside their span, giving the stated
gaps on adjoining the extremes.
\end{proof}

For the next three lemmas let $x\in S\subset V(G)$, $m=|S|$ unless
specified, and $b\in R=G-S$, where $R$ is $2$-connected and
$d_R+d_S\ge d$ on $R-b$. A prefix joins $x$ to $R$ with interior
in $S$. Let $U,V\subseteq R$ be disjoint sets of size at least two
with respective external neighborhoods $T_1,T_2$ in $R$, each a pair
outside $U\cup V$. Their members are the \emph{exits}. Form
$H_1,H_2$ on $U\cup T_1,V\cup T_2$, respectively, taking all induced
edges except the edge on each pair (the boundary edge).
Assume that each $H_i$ is $2$-connected and becomes $3$-connected
on adding its boundary edge, with the following alternative for
$H_2$ when $b\in V$. In this case $H_2$ may be obtained from a
graph $J$ on $(V-\{b\})\cup T_2$ by replacing an edge $uv$ of $J$
by $ub,bv$, possibly retaining $uv$. For the boundary edge $e_2$
on $T_2$, we require that $e_2\notin E(J)$ and that $J+e_2$ be
$3$-connected. A linkage matches
the pairs by disjoint paths, trivial at common vertices. A vertex
is avoidable if some linkage misses it.

\begin{lem}\label{difficult}
Let $d\ge5$, $1\le a<g$, $d_1=d-a$, $d_2=d-g\ge2$, $\lambda=a+g-3$, $\ell=m-\lambda\ge1$.
Suppose $b\in V$ and
\begin{enumerate}
\item On $U$, $d_S\le a$, and a nonempty $A\subseteq U$ admits prefix coverage
$[\ell,m]$ at each member. For $a>1$ include every vertex with $d_S=a$.
\item On $V-b$, $d_S\le g$, with coverage $[m-2g+2,m]$ or its translate by one for
$d_S=g$ and $[\ell,m]$ for $d_S=g-1$.
\item In $F_0=R-(U\cup V)$ with boundary edges deleted, each nonempty set of
avoidable vertices has at least three external neighbors. Off the pairs, vertices
of degree at most three admit prefix length $m-1$ or $m$, and avoidable vertices
of degree at most four admit coverage $[\ell,m]$.
\end{enumerate}
For $a>1$ assume $\max_{V-b}d_S=g$. For $a=1$ take $g=2$, $|U|\le2d_2-1$, $\ell=m=3$ ($m$
is only an interval endpoint here). Replace the requirement in (2) at $d_S=g-1$ by the
following condition on both sides. Every vertex of $(U\cup V)-b$
with $d_S=1$ admits a prefix of length one or prefixes covering
$[3,3]$. Each member of $A$ admits a prefix of length three. In (3) it
suffices then to impose the degree-four condition at degree at most three.
Assume that Lemma~\ref{t5}(i) holds at degree $d_1$ and,
if $d_2\ge3$, that Lemma~\ref{t5}(ii) holds at degree $d_2$.
Then $w_3(\mathcal L_G(x,b))\ge w$,
where $w=2d-5=\lambda+d_1+d_2-2$.
\end{lem}
\begin{proof}
If $t=|U|\ge2d_2$ or $d_2=2$, then $a>1$. Link $b$ and a
maximizer of $d_S$ in $V-b$ disjointly to $T_1$. Its prefixes
leave width $2d_2-3$ through $U$, supplied by Lemma~\ref{t5}(i)
since $d_1>d_2$ and $|H_1|=t+2$, or by Lemma~\ref{apaths} for
$d_2=2$. Hence $d_2\ge3$ and $t\le2d_2-1\le2d_1-3$.
By Lemma~\ref{smallarm} at $d_1-1$, from any $z\in A$ to either
exit we have maximum $t+1$ and gaps at most $d_1-2$.

\noindent\emph{Distinct pairs.}
Take a shortest linkage in $F_0$ from $p,q$ to $r,s$ respectively,
with $p=r$ if the pairs meet. From either second exit to $b$,
Lemma~\ref{apaths} gives width $d_2-2$ excepting the other exit
or $d_2-3$ deleting it. Deletion preserves $2$-connectivity after
moving a possible leaf $b$ to its neighbor.
Thus width $d_1$ from $z$ to $p$ suffices, as
$3+\lambda+d_2-2\ge d_1-2$. Hence $t=d_1-1$ or $d_1$.
Enlarge $A$ to include all vertices with coverage $[\ell,m]$.
If $t=d_1-1$, every vertex of $U$ sees $p$. If $t=d_1$, every
member of $A$ misses $p$ but reaches it in two steps. Every degree-$d_1$
vertex belongs to $A$. Otherwise $a=1$ and entry in one step
reaches $p$ in two or three, lowering the current minimum bound
$4$ or $5$ by one to three, enough with the same suffixes.
Thus for $t=d_1$ all neighbors of $p$ have degree $d_1+1$ and
all nonneighbors see $q$ and the rest of $U$. This case requires
$p=r$, by interchanging links.

Consequently $U$ is a clique. Put $\varepsilon=t-d_1+1$.
Starting in $A$, use $1+\varepsilon,\ldots,t$ vertices of $U$
to reach $p$ and $1,\ldots,t$ to reach $q$. For the maximum
length insert the spare exit between two of its neighbors.
Thus the prefix lengths extended to $p$ and $q$, respectively, cover
\[
 [\ell+1+\varepsilon,m+t+1],\qquad [\ell+1,m+t+1].
\]
Decrease the upper endpoints by one when reserving the spare exit.
We claim both links have length at most $h=\lambda+1$.
Two routes between the same first and second exits with no internal
exits cannot differ by $2$ to $M=\max\{6,h+1\}$. The ends give width
$w-1$, losing at most one to reserve a common exit, and $M\le w+1$
allows the translates to join. For disjoint pairs we may vary the
first exit, and even difference one suffices, or reserve one extra
exit on the same side for both routes if the difference is at least two.
Also, at internal step $i$ from $q$ toward $s$ the interval begins
at $\ell+1+i$, even reserving $p$, and has width at least $w-2$
after continuation. Hence at $i=h$ direct entry in $m-1$ or $m$
steps gains two or three. At any $i\le h+1$ coverage $[\ell,m]$
suffices since $2\le1+i\le\lambda+3$.

\noindent\emph{Disjoint pairs.}
Write the links $p_0\ldots p_n,q_0\ldots q_j$ from $T_1$. Label their
vertices distinctly except for one label per boundary pair.
A detour between unlike labels replaces a segment or switches links
without internal exits in some orientation. Complete the linkage
vertices to obtain $3$-connectivity by (3). A cycle off them gives
an induced one with connected complement by Lemma~\ref{lem:geelen}.
Link it three times to the linkage and extend to a forest as in
Lemma~\ref{tripod}. At least two labels occur. Step $r$ on a
$(2r+1)$-cycle and nonzero steps $r-1,r-2$ on a $2r$-cycle connect
the cycle, giving difference one, two or four across labels.

Thus any component $D$ off the linkage is a tree. Two distinct
attachments on one link of vertices at distance $i\le2$ in $D$
(including $i=0$) are $i+2$ steps apart, since the detour cannot
shorten the link or lengthen it by one to three.
For paths of lengths $c_1,c_2$ through $D$ from $p_\alpha,p_\beta$
to $q_f$, switching links in the two directions gives differences
\[
 |c_2-c_1\pm(\beta-\alpha)|.
\]
These cannot both lie in $[2,M]$. Indeed, for $\alpha\le\beta$,
reserving an exit at each end requires $\beta=n,f=0$ toward $q_j$
and $\alpha=0,f=j$ toward $p_n$, incompatible since $j>0$.

No vertex sees three positions on one link, as they would be
pairwise two apart. If $D$ sees both links, two positions seen
by one vertex give both differences two by continuing to the
other link. Thus (3) excludes a singleton. Take an end $v$ of
a longest path in $D$. Its neighbor sees the linkage or has another
leaf neighbor by (3), so some $u$ at distance $i=1,2$ from $v$
sees, say, $p_\alpha$. The leaf $v$ has at least two attachments.
It cannot have two on the first link, since indices two apart
cannot both differ from $\alpha$ by $0$ or $i+2$. Hence $v$ sees
both links. From its second attachment reach the first link via
$v$ or via $v,u$. Distinct first attachments give differences
$2,2i+2$, coincident ones give $i,i$. Only coincidence with
$i=1$ remains. By (3) approach $\{u,v\}$ through $D$ from an
attachment labeled differently from $p_\alpha$. Finish there
directly or via the other vertex, giving difference one.
Thus the links span $F_0$. If $n>h$, the direct entry test at
$p_h$ forces a cross edge $p_hq_i$ since the links are induced.
For $i\le h$ switching adds $h+1-i$ to the second length
(reserving $q_0$ if $i=0$). For $i=h+1$ switching back adds two
to the first. Thus $i>h+1$ and symmetrically $q_h$ sees $p_a$
with $a>h+1$. Switching along both edges shortens the linkage.

\noindent\emph{One common exit $p=r$.}
A $(q,p)$-path in $F_0-s$ of length $2\le j\le\lambda+7$
raises the upper bound at $p$ by $j-1$ via $q$ with the same
suffixes, leaving gap at most $j+1-w\le3$.
By (3) the blocks of $F_0-p$ form a chain from $q$ to $s$,
since any offshoot has at most two external neighbors.
If the link exceeds $h$, direct entry at step $h$ excludes
$h+1$ initial cut-edges. Let $a',c'$ be the entry and exit of
the first $2$-connected block. Each component in it off $a',c'$
consists of avoidable vertices. Apply Lemma~\ref{tripod} with
terminals $a',c',p$. Differences two to five extend to $qs,qp$
or $ps$, and an $(a',p)$-path of length at most six suffices
as above. Otherwise a leaf seeing $a'$ misses $p$, hence has
degree at most three. It can occur by step $h+1$ since deleting
$a'$ leaves the block connected, so direct entry again suffices.

\noindent\emph{Finishing through $V$.}
We now have links of length at most $h$, trivial for identical
pairs. Take an end block $B$ of $R[V]$ away from $b$, with
attachment $c$ (possibly $b$), interior $W$ and fixed continuation
to $b$. To $v\in W$ seeing an exit the route through $U$ and
the corresponding link has minimum at most $m+3$ and maximum
at least $m+d_1+1$ by the displayed intervals. For identical
pairs use Lemma~\ref{smallarm}, adding prefixes and the final
edge. Since $\ell+4\le m+3$ for $a>1$, the minimum bound rises
to $m+4$ only for $a=1,t\ge d_1+2$, when the maximum is at least
$m+d_1+2$.
If such a $v$ has $d_S=g$, its direct prefixes cover $[\ell-1,m]$.
In $B$ the degree bound $d_2-2$ adds $\sigma=\max\{0,d_2-4\}$
to $c$ by Lemma~\ref{apaths}, taking any path for zero.
Since $3+\lambda+\sigma\ge d_1-2$, the gaps are absorbed and
the two routes give width $\lambda+d_1+2+\sigma\ge w$.
Only $a=1,d_2=4,t=7$ may leave a gap from three to seven.
One extra unit suffices, so some maximizer sees both exits,
else degrees in $B$ are at least three. Use it as $v$. If $z$
misses both exits it misses at most one vertex of $U-z$, hence
reaches an exit in two steps.

Otherwise adjoin an exit $r$ seeing $W$ with its edges to $W$
and add $rc$. Degrees on $W$ are at least $d_2$. Width $d_2-1$
off $rc$ suffices with $\lambda+d_1-1$ through $U$ since
$\lambda+d_2+2\ge d_1-2$. Lemmas~\ref{t5}(ii) and~\ref{minside}
leave an exceptional clique. For a proper side its boundary
misses $r$ by $2$-connectivity of $B$. Some member sees the
other exit, else the boundary separates the clique from both
exits even after suppressing $b$. Enter there via that exit and
gain $d_2-1$ to $c$ as in Lemma~\ref{terminalblock}.

In a whole exception two clique vertices seeing $r$ have degree
$d_2$ here, hence see both exits and have $d_S=g-1$. From either
to $c$ in $B$ we have $[\tau,\tau+d_2-2]$, with $\tau=1,2$ in
the complete and partition types respectively. Direct coverage
$[\ell,m]$ now suffices with the indirect route. Otherwise $a=1$
and both admit entry in one step. Enter one via the other and
$r$ in three steps. Avoiding both on continuation still allows
$\tau$ steps and, for $d_2\ge4$, $\tau+1$ since in the partition
type $c$ has two clique neighbors. This joins even an indirect
minimum of $7+\tau$.
\end{proof}
Lemmas~\ref{difficult}, \ref{oneunit} and~\ref{four} also allow
$V=\{v_0,b\}$, $T_2=\{r,s\}$ and $E(H_2)=\{rv_0,v_0b,v_0s,sb\}$
in place of the connectivity assumptions on $H_2$. Indeed
$rv_0b,rv_0sb$ and $sb,sv_0b$ give lengths $2,3$ and $1,2$,
respectively, the first in each pair avoiding the other exit.
Take $B=v_0b$, $W=\{v_0\}$ and $c=b$ in the end block arguments.
In Lemma~\ref{difficult}, $d_2\le d_R(v_0)=3$, with $d_S(v_0)=g$
if $d_2=3$.

Keep the two ends, allowing $b$ outside both if both become
$3$-connected on adding their boundary edges. Let $d_1\ge2$
and suppose $d_R\ge d_1$ on $(U\cup V)-b$.
On a side with at least one start, say $U$, adjoin a root $z$
adjacent to all the chosen starts there, including every vertex
of degree $d_1$ in $R$ on that side. To either exit Lemma~\ref{apaths}
gives width $d_1-1$ excepting the other and $d_1-2$ avoiding it.
Replace the first edge by a prefix.

\begin{lem}\label{oneunit}
Suppose $b\in V$ and put $\lambda=m-\ell\ge0$. If $d_1\ge3$, assume Lemma~\ref{t5}(ii)
at degree $d_1$. Let the nonempty set of starts in $U$ contain
every $u\in U$ with $d_R(u)=d_1$. Suppose the prefix lengths
at each start cover $[\ell,m]$. At each degree-$d_1$ vertex of $V-b$
assume prefixes with gaps at most three, minimum at most $\ell$
($\ell+1$ for $d_1=3$), maximum at least $\ell-1$. Then $w_3(\mathcal L_G(x,b))\ge\lambda+2d_1-3$.
\end{lem}
\begin{proof}
For distinct pairs a shortest connection frees both unused exits,
giving $d_1-1$ to the first exit and $d_1-2$ more to $b$.
For identical pairs with $d_1=2$ take width one on the first
side and avoid the spare exit on the second. Otherwise apply
Lemma~\ref{arm} at $s=d_1$ with $z$. In (1) take width $d_1-2$
opposite and in (2) any continuation avoiding the spare exit.

Thus $U=K_{d_1-1}$ complete to $z$ and both exits. Take an end
block $B$ of $R[V]$ away from $b$ with interior $W$ and attachment
$c$, possibly $b$. If every vertex in $W$ seeing an exit has
$d_R>d_1$, adjoining one exit seeing $W$ restores degree $d_1$.
Lemma~\ref{apaths} gives width $d_1-2$ to $c$ besides $[2,d_1+1]$
from $z$ to this exit. Otherwise reach a degree-$d_1$ attachment
directly or via $U$ and an exit. The latter covers
$[\ell+2,m+d_1+1]$, joining the direct prefixes for width
$\lambda+d_1+1$, or $\lambda+d_1$ if $d_1=3$. For $d_1\ge5$
Lemma~\ref{apaths} adds $d_1-4$ to $c$ by degree $d_1-2$ in $B$.
\end{proof}

\begin{lem}\label{twoordinary}
Let $b$ be outside both ends. Choose a nonempty set of starts
$D\subseteq U\cup V$ containing every vertex of $U\cup V$ of
degree $d_1$ in $R$. For some fixed $\lambda\ge0$, suppose the
prefix lengths at each $u\in D$ cover $[\ell_u,\ell_u+\lambda]$,
where $\max_{u\in D}\ell_u-\min_{u\in D}\ell_u\le1$.
If $d_1\ge3$, assume Lemma~\ref{t5}(ii) at degree $d_1$. Then
$w_3(\mathcal L_G(x,b))\ge\lambda+2d_1-3$
unless both ends are $(d_1-1)$-cliques complete to their exits
and $T_1\cap T_2=\{b\}$.
\end{lem}
\begin{proof}
Replace the ends by edges, allowing parallel edges. Connectivity
after one deletion gives a cycle through both, possibly a digon.
Link $b$ to it. Tracing backwards to either edge via the other
lets us start in either end, avoid its spare exit and traverse
the opposite end.

On a side with starts we obtain width $\lambda+d_1-2$ to the
required exit with gaps at most four. For $d_1=2$ use one route.
Otherwise omit the spare exit, join the roots and apply
Lemmas~\ref{minside} and~\ref{t5}(ii) at $d_1$. Width $d_1-1$
suffices since the left endpoints of the prefix intervals differ
by at most one. In an exception, fix the links to the clique
and its entry vertex $u$, keeping the first edge at $z$ fixed.
In the complete type go directly from $u$ to the second exit
or use $j=2,\ldots,d_1-1$ distinct clique vertices starting at
$u$ and ending at another vertex. In the partition type fix the
last vertex in the other part and use $j=2,\ldots,d_1$ clique
vertices. In both cases the clique supplies the intermediate
vertices in any order.
Width $d_1-1$ opposite thus suffices, absorbing gaps of four.
Lemma~\ref{apaths} gives the required width if there are no starts
on the opposite side or if $d_1=2$. Otherwise Lemma~\ref{t5}(ii)
leaves only the exceptional cliques. Interchanging
ends makes both exceptional with every vertex chosen. Starting
in a clique of size $d_1$ gains one by using one to $d_1$ vertices
from a fixed neighbor of the exit.

For distinct pairs unless $b$ is the common exit, choose the contact
outside the intersection by a $2$-fan from $b$ if necessary.
Start in an end missing the contact and insert its spare exit
to gain one. For identical pairs fix starts $u\in U$, $v\in V$
and put $\ell=\ell_u$, $\ell'=\ell_v$. To reach the last exit,
traverse both cliques from $u$ or just the second from $v$.
The resulting lengths cover $[\ell+3,\ell+\lambda+2d_1-1]$
and $[\ell'+1,\ell'+\lambda+d_1]$, respectively. This suffices
since $|\ell-\ell'|\le1$.
\end{proof}

Return to $H=G-xy$ in Lemma~\ref{t5}. Partition $H$ into a prefix
$H[S]$ with $x\in S$, a connected induced remainder $R$ with
endpoint $b$, and the vertices after $b$ on an induced $(b,y)$-path
(the tail), possibly trivial. The latter vertices miss $R-b$.
Omit the tail length and call vertices of $R-b$ nonendpoints.
We may move a leaf $b$ to the tail, making its neighbor the endpoint.
Thus $d_R+d_S\ge d$ on $R-b$. Apply the preceding lemmas to
$H[S\cup V(R)]$, using intervals for prefix coverage.
Let $m=|S|$. Label each $u\in S$ by $\rho(u)$, with $x$ alone
labeled zero. For $u\ne x$ require $(x,u)$-paths in $H[S]$ from
length $\rho(u)$ to $m-1$ with gaps at most three, including a
Hamiltonian path whose vertex at position $i$ has label at most
$i$, starting at zero.

Start with completely joined parts $A,T$, $x\in A$,
$|A|=r\ge2$, and a vertex $v$ seeing both. We allow extra
edges and distinguish two cases.
\[
 \text{(E)}\quad |T|=r-1,\ d_A(v)\ge2,\qquad
 \text{(O)}\quad |T|=r,\ d_T(v)\ge2.
\]
Use distances from $x$ as labels. All are at most two and at least
three are smaller. Let $Z=A$ in (E), $Z=T$ in (O). Alternating
Hamiltonian paths from $x$ in $K_{r,|T|}$ end in $Z$.
To finish at $v$ append it to such a path. To finish at
$u\in Z-x$ insert $v$ on a cross edge between its neighbors,
choosing the one in $Z$ different from $u$ and placing the edge
first if incident with $x$. For any other end alternate except
for two consecutive neighbors of $v$ in $Z$, first if one is
$x$, and insert $v$ between them. Shorter alternating paths,
extended to $v$ as needed, give lengths of step two from at most
three to at least $m-3$, enough with shortest and spanning paths.
Thus $K_{r,r}$ with an edge in $T$ gives (E), and $K_{r,r-1}$
with an edge in $A$ gives (O) for $r\ge3$, taking an end of the
edge other than $x$ as $v$. At $m=4$ this gives a diamond with
$x$ of degree two before extra edges.

For $v\notin S$ seeing $S-x$ let $p_+=1+\min_{u\in N_S(v)-x}\rho(u)$
and $p=p_+$ unless $xv$ is present and $p_+\le4$, when $p=1$.
Thus appending $v$ gives coverage $[p,m]$. Call $v$
\emph{addable} if $p$ is defined and
$m<2d_S(v)+\max\{p-2,2p-6\}$. A \emph{constructed prefix} starts
with (E) or (O) and grows by adjoining addable vertices, each labeled $p$.

\begin{lem}\label{ins}
Adding an addable vertex with label $p$ preserves the requirements.
The first label three needs six earlier vertices and the first
$i\ge4$ needs at least $4i-5$. Whenever defined,
$m-p\ge\lceil m/2\rceil-1$.
\end{lem}
\begin{proof}
Order the initial vertices by label. At least three precede label
two. The first vertex labeled $i\ge3$ misses all vertices preceding
label $i-1$, except possibly $x$ for $i\ge5$. Thus
$m<2(m-3)+1$ for $i=3$, then $m<2(m-6)+2$ for $i=4$, giving
$m\ge6,11$ respectively. Thereafter induction gives
$m<2(m-4i+10)+2i-6$. Hence $p\ge4$ implies $m\ge2p-1$,
giving the width bound.

On each spanning path mark the neighbors of $v$, omitting $x$
if $p\ge5$. Suppose no marks are consecutive. For $p\le4$ they
start at position $p-1$ or later, so $m\ge2d_S(v)+p-2$.
For $p\ge5$ the marks and their predecessors avoid all vertices
preceding label $p-2$. Each mark has label at least $p-1$, so
an earlier neighbor other than $x$ of label below $p-2$ would
have lowered its label, and the successor of $x$ has label one.
Thus $m\ge2(d_S(v)-1)+2(p-2)$, again impossible.
Insert $v$ between consecutive marks, keeping old lengths and
gaining the new maximum. To end at $v$ append it instead.
\end{proof}

Let $\emptyset\ne U\subseteq R-b$ have one or two external
neighbors in $R$, in the latter case leaving a nonendpoint
outside $U$ and its neighborhood. Then $U$ sees
$S-x$ by 3-connectivity and Lemma~\ref{cut}. If none in $U$
is addable, set $a=\max\{2,\max_U d_S\}$, $d_1=d-a$. Let $A$ consist
of the vertices attaining $a$ or, if none, one seeing $S-x$.
Nonaddability gives $a\le\lceil m/2\rceil$ and coverage at each
member of $A$ of
\begin{equation}\label{coverage}
 [m-\lambda,m],\qquad \lambda\ge\max\{2a-2,\lceil m/2\rceil+a-3\},
\end{equation}
except that $m=4,\max_U d_S=1$ gives only $\lambda\ge1$. Thus $d_1\ge2$
or we can already finish by a fixed path to $b$.
In a 2-connected block with entry $r$ and exit $s$ suppose all
other degree-two vertices are nonaddable of degree two in $R$.
Each has prefix width at least $w-1$. Lemma~\ref{source}(i)
varies the traversal by one to three unless two such vertices
share $u\ne s$. From $s$ in the block minus $u$ reach the first.
Reverse the path and optionally prepend the other and $u$.
Continue from $s$ to $b$ off the block, gaining two.

\begin{lem}\label{two}
If $R$ is 2-connected, every degree-two vertex $v\ne b$ is addable.
\end{lem}
\begin{proof}
Otherwise any addition off $b$ keeps the remainder connected
and extends the prefix width $w-1$ at $v$ by one. If none is
possible use Lemma~\ref{source}(ii) with all degree-two starts
other than $b$ and target $b$.
\end{proof}

A $2$-tree starts with an edge and adds vertices adjacent to
both ends of an existing edge. A partial $2$-tree is a spanning
subgraph of a $2$-tree. Include also the singleton. Any edge can
be first. Induct by removing the last vertex unless it lies on
the prescribed edge, when we build its triangle first and proceed
from the opposite edge. Thus at order at least two there are two
vertices of degree at most two, by restarting at an edge incident
with the last vertex in the generating $2$-tree.
Write $\mu(F)$ for the number of blocks of $F$ that are not
partial $2$-trees.

\begin{lem}\label{pendant}
If $\mu(R)\le1$, we can attain width $w$ or continue additions
and endpoint moves until the remainder is 2-connected or a singleton,
necessarily the latter if $\mu(R)=0$.
\end{lem}
\begin{proof}
Move a leaf endpoint to the tail. In any partial 2-tree end
block away from $b$ add an interior vertex of degree at most
two if possible. Only this block changes. Otherwise a leaf gives
width $2(d-1)-2>w$, and in a 2-connected block use the preceding
variation argument from such a vertex to the attachment.
For a single 2-connected partial 2-tree use Lemma~\ref{two}.
If cut vertices remain, the blocks form a chain from $M$ with
$\mu(M)=1$ to a partial $2$-tree $B$ containing $b$ internally.
Write $c',c$ for their attachments. Add any addable vertex of
$B-\{c,b\}$ and reconsider. Otherwise put $g=\max_{B-\{c,b\}}d_S$
and $d_2=d-g$. Thus $g\le\lceil m/2\rceil$ and $d_2\ge2$.
Order $B$ from an edge at $c$ avoiding $b$. Among the last two
vertices one lies off $b,c$ and has degree at most three, so $d_2\le3$.

For $d_2=2$ the variation argument gives width one from $c$ to
$b$ or finishes the proof. For $d_2=3$ the last vertex is $b$.
Its predecessor has degree three, seeing $b$ and both parents,
one being the other parent of $b$. Hence $b$ and likewise $c$
have degree two with adjacent neighbors, one of degree three.
The edge $bc$ is absent since the common neighbor would separate. Insert the
unused neighbors independently into a shortest $(c,b)$-path.
If they coincide, $b,c$ share both neighbors, so $B$ is a
diamond by $2$-connectivity and the degree-three common neighbor.

Except in this last case $B$ gives width $d_2-1$. Keep it fixed,
adding addable vertices in other end interiors until only $B$
remains or some other end interior has none. Apply
\eqref{coverage} there with $\lambda\ge a+g-3$, since $m$ has not
decreased. Adjoin a root $z$ seeing $A$. Lemma~\ref{apaths} to
the attachment gives width $d_1-1$ since adding the root raises
the degree bound to $d_1+1$. Replace the first edge by a prefix,
continue to $c$ and traverse $B$, giving
$\lambda+d_1-1+d_2-1\ge w$.

For the diamond both other vertices have $d_S=g=d-3$, since each
reaches $b$ in one to three steps. Thus we already cover
$[m-w+4,m+3]$ at $b$ and no vertex outside $B$ is addable,
as it would raise the maximum. Use \eqref{coverage} on $M-c'$
with $\lambda\ge\max\{2a-2,a+g-3\}$. Even for $m=4,\max d_S=1$ choose
a vertex seeing a degree-three vertex of the initial diamond,
else deleting its two tips and $c'$ separates
$M-c'$ from $B-c$. Adjoin $z$ seeing $A$ and prescribe $z,c'$.
Continuing to $c$ and using two or three steps gives width
$\lambda+d_1\ge w-1$. An intermediate 2-connected block gives the last
unit by the variation argument. With two or more cut-edges
enter the internal neighbor of $c$ in $m$ steps and finish in
four. Thus $c',c$ are at distance at most one and $\lambda=a+g-3$,
so $a<g$ and $d_1\ge4$.
By Lemmas~\ref{minside} and~\ref{t5}(ii) at $d_1+1$ only an
exceptional clique $F$ remains. If $|M-F|\le3$, including a whole
exception, the links to $F$ total at most two steps. A shortest
clique traversal takes at most three, so after replacing the first
edge we reach $c$ from a start in $j\in[1,5]$ steps. Appending the
diamond covers $[m-\lambda+j+2,m+j+3]$, joining the previous
interval and raising its maximum since $\lambda\ge2$.

Otherwise $z\notin\{r,s\}$ for the boundary $r,s$, since $M$ is $2$-connected. Thus $d_S=a-1$ on $F$. Some $f\in F$ sees $S-x$ by
Lemma~\ref{cut}, giving prefix width at least $\lambda-1$
by nonaddability. Choose $r\ne c'$. In the $2$-connected graph
$Q=(M-F)+rs$ all nonroots for $r,c'$ except possibly $s$ have
degree at least $d_1$. Lemma~\ref{apaths} gives width $d_1-2\ge2$.
Prepend a path from $f$ through $F$ to $r$, or replace an initial
$rs$ by one to $s$. In either case the increases include
$[1,d_1]$ for $|F|=d_1$ and $[2,d_1+1]$ otherwise. Use an end
neighbor distinct from $f$ for paths with at least two clique
vertices, inserting $r$ between two of its clique neighbors for
the maximum when replacing $rs$. Thus even before the diamond
we have width $(\lambda-1)+(d_1-1)+2=\lambda+d_1$.
\end{proof}

\begin{lem}\label{four}
With the two ends as in Lemmas~\ref{oneunit} and~\ref{twoordinary} let $d_1=d-2$.
Assume degrees in $U$ at least
$d_1+1$ and consecutive prefix lengths at some $v\in U$, also
at some vertex in $V$ if $b\notin V$. For $g=\max_{V-b}d_S\le1$ we attain
$w=2d_1-1$. For $b\in V$ this also holds when $g=2$, provided
$v$ admits $3,4$ and we cover $[2,4]$ at each maximizer in $V-b$.
\end{lem}
\begin{proof}
Add $z$ seeing only $v$. To either exit Lemma~\ref{apaths} gives
width $d_1-1$, or $d_1-2$ avoiding the other. For $b\in V,g\le1$
distinct pairs free both spare exits on a shortest connection,
giving $1+2(d_1-1)$. For identical pairs use Lemma~\ref{arm}
at $s=d_1$, avoiding the spare exit on the second side in (2).
Its clique exception is impossible since $d(z)=1$.
For $b$ outside use the cycle and link of Lemma~\ref{twoordinary},
starting in $U$ and avoiding its spare exit. Traversing $V$ gives
width $d_1$ by Lemma~\ref{t5}(ii) at $d_1+1$ unless exceptional.
Then start there instead, using one to $d_1$ or two to $d_1+1$
clique vertices. Traversing $U$ adds $d_1-1$.

Let $g=2$. Link a maximizer and $b$ disjointly to $T_1$.
If $|U|\ge2d_1$, Lemma~\ref{t5}(i) at $d_1+1$ through $U$
supplies $2d_1-3$, enough with $[2,4]$. Otherwise
Lemma~\ref{smallarm} gives width $d_1$ from $v$ to either exit
with gaps at most $d_1-1$. For distinct pairs a shortest
connection leaves width $d_1-2$ opposite, enough with the
consecutive prefixes.

For identical pairs take an end block of $R[V]$ away from $b$
with attachment $c$, possibly $b$. If each interior vertex seeing
an exit has $d_S\le1$, retaining one exit seeing the interior
restores degree $d_1$, again giving $d_1-2$ to $c$. Otherwise
reach a maximizer there via $v$ and an exit. The minimum is at
most seven and the maximum at least $d_1+6$. Add direct coverage
$[2,4]$ and continue to $c$. The degree bound $d_1-2$ adds at
least $d_1-4$ by Lemma~\ref{apaths} when positive, reducing the
gaps to at most three with the consecutive prefixes.
\end{proof}

Call $U\subset R-b$ an ordinary end if it has two external neighbors
(its exits) and with them and their edge is 3-connected. Ends are
compatible if disjoint and nonadjacent.

\begin{lem}\label{extract}
Suppose $R$ is 2-connected, $\mu(R)=1$ and $\mu(R-v)\ge2$
whenever $v\ne b$ has degree two. Then
\begin{enumerate}
\item $R$ is 3-connected up to suppressing $b$ if of degree two, or
\item there are compatible ends $U,V$, with $U$ ordinary and $V$
ordinary or containing $b$ as in Lemma~\ref{difficult}, allowing
also $V=\{v_0,b\}$ with exits $r,s$ and edges $rv_0,v_0b,v_0s,sb$.
\end{enumerate}
In (1) throughout $R-b$, in (2) throughout $(U\cup V)-b$,
deleting one vertex leaves 2-connectivity after removing $b$
if it becomes a leaf. The exception is $v_0$, for which
$R-\{v_0,b\}$ consists of a 2-connected block containing $r$
and possibly one cut-edge ending at $s$.
Moreover a connected part away from $b$ with two exits and
nonempty exterior beyond them contains an ordinary end unless
it is a partial 2-tree with its exits and their edge.
\end{lem}
\begin{proof}
For a component $P$ off a $2$-cut $p,q$ write
$P^+=R[P\cup\{p,q\}]+pq$ and call $P$ a side. Consider any
inclusion-minimal side $P$ with $P^+$ not a partial $2$-tree.
For $v\in P$ there is a $(p,q)$-path through $P-v$. Otherwise
each component there has exits $v,p$ or $v,q$ and placing $v$
on $pq$ and building the smaller sides produces a partial $2$-tree.
Hence $R-P$ lies in one block of $R-v$ since $(R-P)+pq$ is
$2$-connected. Each branch off that block at $c$ is a smaller
side with exits $c,v$, hence a partial $2$-tree. Thus $\mu(R-v)\le1$
and only $b$ can have degree two in $P$. If $b\notin P$ then
$P$ is ordinary. Indeed a $2$-cut in $P^+$ gives a smaller side
off $p,q$, hence a degree-two vertex by ordering from its exit
edge. This proves the last assertion.

Unless (1) holds there is an ordinary end $U$ with $|R-U|\ge4$.
If $v\ne b$ has degree two, the block chain of $R-v$ between its
neighbors has two blocks that are not partial $2$-trees. Choose
one avoiding $b$ internally. Some component $P$ off its entry
and exit has $P^+$ not a partial $2$-tree, else build the block
from the edge joining them. Minimize there to obtain $U$.
If no such $v$ exists, failure of (1) gives a $2$-cut with two
components other than $\{b\}$, as suppression removes cuts
isolating only $b$. Both have size at least two. One avoiding
$b$ contains $U$ by the last assertion, since a partial $2$-tree
ordered from the exit edge would give a degree-two vertex.

Fix \emph{any} such $U$. Beyond its exits choose a minimal side
$P$ as in the first paragraph if possible. Otherwise the whole
part beyond the exits with the exit edge added is a partial
$2$-tree. Deleting any vertex there off the exits leaves
$\mu\le1$ since $U$ with its exits remains $2$-connected.
Thus only $b$ can have degree two there. Ordering each component
from the exit edge shows there is just one, which we take as $P$.

Every proper side $D\subsetneq P$ has $D^+$ a partial $2$-tree.
Every side $D\subseteq P$ with this property contains
$b$. If none has size at least two, $P^+$ is $3$-connected after
possibly suppressing $b$, giving $V=P$. Otherwise order such
a $D$ of size at least two from its exit edge. The last vertex
is $b$ and the penultimate $v_0$ sees $b$ and both parents $r,s$,
one of which, say $s$, also sees $b$. Take $V=\{v_0,b\}$.
Since $b$ has adjacent neighbors, $R-b$ is $2$-connected.
Thus $R-V$ is a chain of blocks from $r$ to $s$. One block
contains $R-P$. Indeed, if $P^+$ is not a partial $2$-tree,
apply the first paragraph to $R-v_0$, in which $b$ is a leaf.
Otherwise $P$ is the sole component beyond the exits of $U$.
Then $R-P$ consists of $U$ and its two exits, with their edge
if present. Adding the exit edge gives a $3$-connected graph,
and deleting one edge of a $3$-connected graph preserves
$2$-connectivity. Hence $R-P$ is itself $2$-connected in this case.
A branch toward $r$ would be a smaller side with exits $v_0$
and the attachment, forcing degree two. On the $s$ side any
vertices between the attachment and $s$ likewise form smaller
sides, leaving at most one cut-edge.
Elsewhere delete in the corresponding $3$-connected graph and
restore the exterior and any subdivision, dropping a resulting
leaf. This preserves $2$-connectivity since two $2$-connected
graphs joined along an edge remain $2$-connected even on
deleting the common edge.
\end{proof}

\begin{lem}\label{avoid}
In Lemma~\ref{extract}(2) suppose every ordinary end compatible
with $U$ and disjoint from $V$ has exit $b$. Let $t\ne b$ be
outside the ends and their exits and missed by a linkage.
If $b\in V$, or $b$ is an exit and $R-\{b,t\}$ is connected,
then $\mu(R-t)\le1$. For $b\in V$ every nonempty set of such
vertices $t$ has at least three external neighbors.
\end{lem}
\begin{proof}
Close the linkage through $U,V$. Its block in $R-t$ contains
both ends by $2$-connectivity, using $rv_0bs$ and the triangle
$v_0bs$ in the exception. Any branch at $c$ has exits $c,t$
in $R$ with $c\ne b$ by hypothesis, hence is a partial $2$-tree
by Lemma~\ref{extract}. For $b\in V$ a set as stated with just
two external neighbors has a component with those exits.
Again its augmentation is partial, so ordering from the exit
edge gives a degree-two vertex $t$, contradicting $\mu(R-t)\le1$.
\end{proof}

\begin{lem}\label{chain}
Suppose $R$ satisfies Lemma~\ref{extract} and has two compatible
ordinary ends, both $h$-cliques complete to their exits $\{p,b\}$
and $\{q,b\}$, respectively, with $p\ne q$. Suppose every ordinary
end compatible with either has the same form, with $b$ an exit.
Each such clique admits entry covering $[\ell,\ell+\lambda]$, where $\ell$
varies by at most one. Let $h\ge2$, $s_0=\lambda+h\ge3$. Then the
$(x,b)$-paths give width $\lambda+2h-1$ under the following
conditions.
\begin{enumerate}
\item Fix $1\le k\le s_0-2$. Consider a path of length $j\ge s_0+2$ in
$R-b$ between the cut vertices of two such end blocks, with $\ell$
for the first clique. Each vertex of degree two in $R-b$ between
cut-edges at position $i\in[k,k+3]$ either sees $b$ or admits
prefixes of minimum at most $\ell+k$, maximum at least $\ell+k+2-h$
and gaps at most three.
\item Noncut vertices of degree two in $R-b$ outside the cliques
admit prefix coverage of width $s_0-2$ with minima differing by
at most one.
\end{enumerate}
\end{lem}
\begin{proof}
Every noncut vertex $v$ of $R-b$ outside the cliques satisfies
$\mu(R-v)\le1$ by Lemma~\ref{avoid}. Indeed $R-b-v$ contains
a $(p,q)$-path. In particular $d_R(v)\ge3$. Thus every end block
of $R-b$ consists of one of these cliques and its cut vertex.
Otherwise its interior has exits $b$ and the cut vertex. It
contains no ordinary end, since such an end would itself give
the entire block. Lemma~\ref{extract} gives a partial $2$-tree,
hence an interior vertex of degree two in $R$.

Suppose the width is insufficient. For a path of length $j$
between two such cut vertices, use both cliques or just the second,
covering $[\ell+3+j,\ell+\lambda+2h+1+j]$ and $[\ell'+1,\ell'+s_0+1]$.
Taking $\ell\le \ell'$ gives $j\ge s_0+2$. No internal position $i\le s_0+1$
from either end sees $b$, since from the opposite end this gives
$[\ell'+2+j-i,\ell'+s_0+1+j-i]$, enough with the reverse traversal.
Nor can a vertex as in (1) occur. Entering there and continuing
through the second clique gives minimum at most $\ell+j+2$ and
maximum at least $\ell+j$, enough with the first interval.

In an intervening $2$-connected block apply Lemma~\ref{source}(i)
from the other cut vertices to one cut vertex. A difference of
one to three extends to two end cliques and suffices. Thus two
noncut vertices of degree two share a neighbor $u$. Avoiding $u$,
go from the one with smaller prefix minimum to a cut vertex
other than $u$, optionally prepending the other vertex and $u$.
This is possible since that other vertex is a leaf after deleting $u$.
Ending through a clique gives width $(s_0-2)+2+(h-1)=\lambda+2h-1$ by (2).
Thus only cut-edges intervene. Replace each clique by a leaf,
root the tree at a leaf and take two leaves below a deepest
branch, or both ends of a path. Between their cut vertices all
but at most one internal vertex have degree two, contradicting (1).
\end{proof}

Choose a longest constructed prefix leaving $R$ $2$-connected
or a singleton, allowing endpoint moves. If $R$ is $2$-connected,
no $v\ne b$ with $\mu(R-v)\le1$ is addable by Lemma~\ref{pendant}.
Thus Lemma~\ref{two} gives the hypotheses of Lemma~\ref{extract}.

\begin{lem}\label{fork}
Two compatible ordinary ends give width $w$ for a maximal prefix.
\end{lem}
\begin{proof}
Let $f=\max_U d_S\ge g=\max_V d_S$. Use \eqref{coverage} on $U$,
with $m=4,f=1$ handled by Lemma~\ref{four}. Apply
Lemma~\ref{twoordinary} at $d_1=d-a$, $\lambda=2a-2$, choosing $A$ and
also the maximizers in $V$ if $g=a$. Its exception forces
$f=g=a$, $d_1\ge3$, $d_S=a$ throughout both cliques, likewise for
every compatible pair.
Apply Lemma~\ref{chain} with $h=d_1-1,\ell=m-\lambda,k=\lambda$. For (1) use
entry in $m$ steps since $d_S\ge d-3\ge2$. In (2) we have
$\mu(R-v)\le1$ and $d_R(v)=3$ by the proof of that lemma, giving
width $2d-8\ge \lambda+h-2$ ending at $m$.
\end{proof}

\begin{lem}\label{built}
No constructed prefix leaves a 2-connected or singleton remainder.
\end{lem}
\begin{proof}
Suppose otherwise and maximize the prefix, allowing a tail.
For $R\ne\{b\}$, Lemmas~\ref{extract} and~\ref{pendant} give
nonaddability off $b$ throughout $R$ in (1) and on both ends
in (2), including $v_0$.

In (2), Lemma~\ref{fork} forces $b\in V$. For $V=\{v_0,b\}$
we have $d-3\le d_S(v_0)\le d-2$. Equality on the right suffices
via $v_0b,v_0sb$. Write $f=\max_U d_S$, $g=\max_{V-b}d_S$.
For $m=4,f=1$ use Lemma~\ref{four}. Otherwise take $a,A,d_1,\lambda$
by \eqref{coverage} and put $d_2=d-g$. 
Suppose $a>g$. Then $\lambda\ge a+g-1$.
If $V=\{v_0,b\}$, then $a>g\ge d-3$ and hence
$\lambda\ge 2a-2\ge 2d-6=w-1$ by \eqref{coverage}.
Let $P$ be a shortest path in $R$ from $A$ to $T_2$.
If $P$ ends at $r$, extend it by $rv_0b$ or $rv_0sb$.
If $P$ ends at $s$, extend it by $sb$ or $sv_0b$.
In either case we obtain width at least $\lambda+1\ge w$.
Otherwise a shortest connection gives width at least
$\lambda+(d_1-2)+(d_2-2)\ge w$ by Lemma~\ref{apaths}, reserving
a spare exit initially if the pairs coincide.
For $a=g$ use Lemma~\ref{oneunit}.
If $a<g$ then $\lambda\ge a+g-3$ since $g\le\lceil m/2\rceil$.
Vertices with $d_S=g,g-1$ give widths $2g-2,2g-4$, respectively,
both at least $a+g-3$. For $d_2=2$ the first paragraph of
the proof of Lemma~\ref{difficult} suffices, using only (1) and (2).
For $d_2\ge3$ apply Lemma~\ref{avoid} by Lemma~\ref{fork}.
Avoidable internal vertices of degree at most four have
$d_S\ge d-4\ge g-1\ge2$, hence width at least $2g-4$. Even
unavoidable vertices of degree at most three admit length $m$.
Thus Lemma~\ref{difficult} applies.

Only (1) or a singleton remains. Let $h$ be the tail length and
$p_0=\max\{3,1+\max_S\rho\}$. Some remainder vertex sees $S-x$,
so assume $m-p_0<w$. Then $p_0<u_0$, since for $p_0\ge5$
Lemma~\ref{ins} gives $4p_0-8\le m\le2d-6+p_0$, hence
$3p_0\le2d+2$. Every tail vertex after $b$ sees $S-x$ by degree
and chordlessness. Entering each in $m$ steps and $y$ also by
shorter prefixes covers $[p_0,m+h-1]$ if $h>0$. For $R=\{b\}$
include entry at $b$ to cover $[p_0,n-1]$ even for $h=0$.

Choose $a,A,\lambda$ on $R-b$ by \eqref{coverage}. For
$m=4,\max d_S=1$ choose a vertex seeing a degree-three vertex
of the initial diamond, else its tips and $b$ separate the
other two from $R-b$. Thus $\lambda\ge\max\{2a-2,m-p_0\}$.
If $b$ subdivides $pq$ and $A\subseteq\{p,q\}$, suppress $b$
and prescribe $p,q$ with $p\in A$. Otherwise for $A=\{v\}$
add $vb$ and prescribe $v,b$, and for $|A|\ge2$ adjoin $z$
seeing $A\cup\{b\}$ and prescribe $z,b$. The resulting $G'$
is $3$-connected. For a retained subdivision $pbq$, deleting
$b$ and another vertex leaves the suppressed graph minus at
most one vertex and one edge, and deleting $z$ and another
leaves $R$ minus one vertex. Otherwise only $b$ could be
isolated by deleting $p,q$, and it reconnects via $A-\{p,q\}$.

Nonroots have degree at least $d'=d-a+1\in[3,d-1]$. Delete the
root edge and prepend a prefix, appending $qb$ after suppression
or replacing the first edge at $z$. Since $\lambda+2d'-5\ge w$,
induction in (i) leaves $n'=|G'|\le2d'-1$ with a spanning path,
a path of length at most four and gaps at most three.
After suppression use $pq$ if originally present. Otherwise
$d_{G'-pq}(p)\ge d'-2$, so distance four would force a neighbor
of $q$ to miss $p$ and its neighbors, giving degree at most
$n'-d'<d'$. Thus reaching $b$ takes at most four steps.
Restoring gives coverage $[m-\lambda+4+h,n-1]$. For $h>0$ this
joins the direct tail routes since $\lambda\ge2$. For $h=0$
the width is at least $n-1-p_0-4>w$.
\end{proof}

\subsection{Completion of the proof of Lemma~\ref{t5}}\label{startsec}

As in Chiba, Ota and Yamashita~\cite[Section 2.3]{coy}, let $A,T$
be disjoint sets in $G-y$ with $x\in A$ and all edges between them.
We allow extra edges in $A\cup T$. Unless specified, $R$ is
$2$-connected and the tail has length at most one. Write
$S=A\cup T$. For $v\in V(R)$ let $i(v)=d_A(v)$ and $j(v)=d_T(v)$,
so $d_S(v)=i(v)+j(v)$. We omit $v$ when it is clear.

\begin{lem}\label{cold1}
Let $A=\{x,z\}$, $|T|\ge2$ and $d_1=d-2$. Let an ordinary end $U$ with
exits $p,q$ miss $T$, see $z$ and have $d_S\le1$. If some nonendpoint
sees $T$, then $d_1\le|U|\le2d_1-1$. Through $U$ to $p$ we have
width $d_1$, or $d_1-1$ if $q$ is avoided, with gaps at most $d_1$.
\end{lem}
\begin{proof}
Degree gives $|U|\ge d_1$. If $|U|\ge2d_1$, link the indicated
nonendpoint and $b$ disjointly to $p,q$. Prefixes of lengths $2,4$
and Lemma~\ref{t5}(i) through $U$ at degree $d-1$ give width
$2+(2d-7)=w$. Otherwise enter a neighbor of $z$ in three steps
and use Lemma~\ref{smallarm}. Deleting $q$ leaves a $2$-connected
side of degrees at least $d_1$ off $p$. Apply Lemma~\ref{terminalblock},
since every replacement has degree $d_1$ there and so sees $x$ or $z$.
\end{proof}

By Lemmas~\ref{pendant} and~\ref{built}, (E) or (O) cannot leave
a connected graph with $\mu\le1$. If at most one block is
$2$-connected, this bound persists on restoring one vertex,
since a forest with a vertex added is a partial $2$-tree.
Here we include the tail.

\begin{lem}\label{bal2}
Let $|A|=|T|=r\ge2$ and $d-r\ge3$. Then $R$ satisfies the
hypotheses of Lemma~\ref{extract}. In case (1) of that lemma,
for every $v\in R-b$, and in case (2), for every $v\in(U\cup V)-b$,
we have $i(v)j(v)\le1$ and hence $d_S(v)\le r$. The same bounds
hold at every vertex of any ordinary end compatible with another end.
\end{lem}
\begin{proof}
By (E), $T$ is independent. Suppose $v\ne b$ has degree two in $R$
and $\mu(R-v)\le1$. Since $d_S(v)\ge d-2\ge r+1$, (O) forces
$d=r+3$, $i(v)=r$, $j(v)=1$. The blocks of $R_0=R-v$ form a chain
between the neighbors of $v$. Restore a nonneighbor $t\in T$ of $v$,
giving (E). All new edges at $t$ lie in one block, including $ty$
if present, since $t$ sees at least $d-r-1$ vertices of $R_0$.
Hence $R_0$ must already have a block $M$ that is not a partial $2$-tree.

Put $T'=T+v$. At a vertex seeing $T'$, alternation gives prefix
lengths $2,4,\ldots,2r$. At a vertex seeing all of $A$ it gives
$1,3,\ldots,2r-1$. Using the edge in $T'$ once gives the additional
lengths $2r+1$ and $2r$, respectively. Thus the prefix lengths
cover $[2,2r+1]$ and $[1,2r]$, respectively, with gaps at most two.
Both intervals have width $w-2$.
Consider an end block $B$ of $R_0$ away from $b$, with attachment
$c$ (possibly $b$). Its interior sees $v$. For a leaf $u$,
$\mu(R-u)\le1$ since $v$ becomes a leaf. Thus $u$ also sees all
of $A$ and both intervals apply, giving width $w-1$ at $c$.
Otherwise adjoin a root adjacent to $c$ and the interior vertices
seeing $T'$. This restores degree three. Lemmas~\ref{minside}
and~\ref{t5}(ii) give the required two units on replacing first
edges by prefixes, except for an exceptional pair. A proper pair
misses the root by $2$-connectivity of $B$, hence sees all of $A$.
From a member take one to three steps to the nearer exit.
A whole exception leaves a triangle, giving width $w-1$ at $c$
by the two routes from a neighbor of $v$.

Hence $M$ cannot be an end block away from $b$. From each
end beyond $M$ as viewed from $b$, extend the paths to their
entry into $M$, preserving width $w-1$. Use these entries as
starts and the exit toward $b$ (possibly $b$) as target. Every remaining degree-two vertex of $M$ sees $T'$.
Two sharing a neighbor other than the target give the missing two
units by the shift before Lemma~\ref{two}. Otherwise
Lemma~\ref{source}(i) supplies the last unit from a start.
This excludes $v$, and hence a partial $2$-tree $R$.
By Lemma~\ref{extract}, deleting any indicated nonendpoint leaves
at most one $2$-connected block, even for $v_0$. Thus $i\ge1,j\ge2$
gives (O), and $i\ge2,j=1$ gives (E) on restoring a nonneighbor in $T$.
\end{proof}

\begin{lem}\label{balpair}
Let $|A|=r\ge2$, $d-r\ge3$ and let $R$ satisfy the hypotheses
of Lemma~\ref{extract}. Assume $d_S\le r$ in every ordinary end
compatible with another ordinary end. Suppose either $|T|=r$ or
$r=2$, $|T|>2$, $d_S\le3$ on $R-b$ and every ordinary end sees $T$.
If two ordinary ends are compatible, then $r=2$, both miss $T$
and both have $d_S\le1$.
\end{lem}
\begin{proof}
Suppose $U,V$ violate the conclusion. Set
$a=\max\{2,r-1,\max_{U\cup V}d_S\}$, $d_1=d-a$, $\lambda=2a-2$.
For $a=r$ the alternating prefixes of lengths $2,4,\ldots,2r$
cover $[2,2r]$ at vertices seeing $T$, and those of lengths
$1,3,\ldots,2r-1$ cover $[1,2r-1]$ at vertices seeing all of $A$.
For $a=r-1$ the prefix lengths at vertices seeing $S-x$ cover
$[3,2r-1]$, using $2,4,\ldots,2r$ via $T$ or $3,5,\ldots,2r-1$
via $A-x$. These starts include all vertices with
$d_S=a$ and are nonempty by hypothesis and Lemma~\ref{cut}.
Lemma~\ref{twoordinary} leaves $(d_1-1)$-cliques complete to
their exits, with exit pairs meeting only at $b$. Degree forces
$d_S=a$ throughout, so repeating with any end compatible with
either gives the same $a$ and the same conclusion.

Apply Lemma~\ref{chain} with $h=d_1-1,k=1$. For (1),
$d_R\le3$ gives $d_S\ge d-3\ge r$, hence the stated coverage.
In (2), $d_R(v)=3$ and $\mu(R-v)\le1$ by that proof.
We need width $d+a-5$. For $|T|=r$, (O) gives
$d-3\le d_S(v)\le r+1$, with equality on the right only for
$i=r,j=1$. Thus $d=r+3$ gives width $2r-2$ as above and
$d=r+4$ gives $[1,2r]$, with minima differing by at most one.

For $r=2$, $|T|>2$, only $d=6$, $d_S(v)=3$ needs width three.
Use $[1,4]$ if $v$ sees $x$. Otherwise $v$ sees two members of $T$
and lies outside the cliques and their exits. Enter a clique
vertex seeing $T$ in $2,4,6$ steps. For six place $v$ between
two neighbors at step two or four, and the vertex of $A-x$ at
the other step, allowing any last member of $T$. Continue to
$b$ in one to four steps, using the other exit for four.
This gives width seven.
\end{proof}

\begin{lem}\label{balend}
In Lemma~\ref{bal2} let $U$ be an ordinary end with $|R|\ge|U|+4$.
Suppose no member of $U$ sees all of $T$. For $r=2$ assume also
that $U$ misses $T$ and some vertex of $U$ has $d_S=2$.
Then we have $w_3(\mathcal L)\ge w$.
\end{lem}
\begin{proof}
The construction in Lemma~\ref{extract} gives an end $V$ compatible
with $U$ as in (2). By Lemma~\ref{balpair}, $b\in V$.
Put $f=\max_U d_S$, $g=\max_{V-b}d_S$, $a=\max\{f,r-1\}$,
$d_1=d-a$. If $f=r$, every maximizer sees all of $A$, so the
prefix lengths $1,3,\ldots,2r-1$ cover $[1,2r-1]$. Otherwise
the prefix lengths cover $[3,2r-1]$ as before. For $g<a$
adjoin a root at the starts and use Lemma~\ref{apaths} on both
sides. Avoiding the unused first exit gives width
$(2a-2)+(d_1-2)+(d-g-2)\ge w$.
For $g=a$ use Lemma~\ref{oneunit}. Only if $a=r,d_1\ge4$
can a second maximizer seeing $T$ lack the required direct entry.
By that proof this matters only for a $(d_1-1)$-clique $U$
complete to both exits and $A$. Exchange two clique vertices for
two members of $T$ to obtain (E). A clique vertex still links
the exits and each restored vertex retains at least $d_1-1$
neighbors off the tail.

For $a=r-1,g=r$ apply Lemma~\ref{difficult} with $m=2r-1,\ell=3$.
Second maximizers cover $[1,2r-1]$ or $[2,2r]$. All vertices
with $d_S\ge r-1$ cover $[3,2r-1]$, including those of degree
at most four off the exit pairs. Degree at most three gives
$d_S\ge r$, hence length $m-1$ or $m$. Lemmas~\ref{avoid}
and~\ref{balpair} give the neighborhood condition.
\end{proof}

\begin{lem}\label{balanced}
For $d\ge6$ we cannot have $|A|=|T|=3$.
\end{lem}
\begin{proof}
Let $d_1=d-3$. By (E), $T$ is independent. Restore $t\in T$.
It has at least $d_1-1$ neighbors in $R$. If the tail is $by$
and $ty\in E(G)$, restore $y$ as well and set $b'=y$. Otherwise
set $b'=b$. Denote the resulting $2$-connected remainder by $R'$
and put $S'=S-t$. Use primes for the counts. By (O), $A$ is independent.
A degree-two nonendpoint has $d_{S'}\ge4$, giving (E) if deletion
leaves $\mu\le1$. Hence Lemma~\ref{extract} applies. At its
indicated vertices $d_{S'}\ge3$ forces $i'=3,j'=0$. Indeed
$i'\ge2,j'\ge1$ gives (E), while $i'=1,j'=2$ gives (O) on
restoring a nonneighbor in $A-x$. Thus at each maximizer attaining
three the prefix lengths $1,3,5$ cover $[1,5]$. Under (1) these
maximizers include $t$. The root
construction of Lemma~\ref{built} and Lemma~\ref{t5}(i) at degree
$d_1+1$ add $2d_1-3$, since $n-7\ge2(d_1+1)$.

In (2), if $U$ attains three and $b'\in V$, concatenate or use
Lemma~\ref{oneunit} as in Lemma~\ref{balend}. Thus, interchanging
ordinary ends if necessary, choose $U$ avoiding $t$. Neither
$t$ nor a restored $y$ can be an exit. Deleting either leaves
a $2$-connected graph with at most one leaf, so a further deletion
cannot separate the two ends. Hence $U$ persists in $R$, misses
$t$ and avoids $b$ (otherwise a restored $y$ would be an exit).
Lemma~\ref{balend} leaves at most one vertex of $R$ outside $U$
and its exits, necessarily $b$ by Lemma~\ref{bal2}. Thus $b'\in V$,
since otherwise $V$ has at most one vertex or is $\{t,b\}$ with
exit $y$. We may therefore assume $d_{S'}\le2$ on $U$. Link $t,b'$
disjointly to its exits. As $|U|\ge n-10\ge2d_1$, Lemma~\ref{t5}(i)
through $U$ at degree $d_1+1$ adds $2d_1-3$ to the width four at $t$.
\end{proof}

Let $A=\{x,z\}$, $T$ independent, $|T|\ge2$ and $d_1=d-2$.
A nonendpoint seeing $T$ admits prefixes of lengths $2,4$.
Those seeing $x,z$ but missing $T$ form $C$ and admit $1,3$.
We enlarge $T$ by moving vertices of $C$ into it.
If $v$ sees three prefix vertices, $j\ge1$ of them in $T$, retain
$A,v$ and these $j$ neighbors. For $j=1,2,3$ this gives (E), (O),
$K_{3,3}$, respectively. After restoring the discarded vertices
apply Lemma~\ref{built} or, for $j=3$ and $d\ge6$, Lemma~\ref{balanced}.
When $d_S(v)=3$ each discarded vertex has at least $d-2$
neighbors outside $S+v$.

We shall repeatedly shrink an ordinary end $U$ compatible with
$V\ni b$. Deleting $a\in U$ preserves $2$-connectivity. If degrees
on $U-a$ remain at least three, an inclusion-minimal subset with
two exits is an ordinary end by Lemma~\ref{minside}. It remains
compatible with $V$ and sees $a$ by the former $3$-connectivity
with the boundary edge.

\begin{lem}\label{nest}
Let an ordinary end $U$ seeing $T$ be compatible with $V\ni b$
as in Lemma~\ref{extract}. If $d_S\le2$ on $(U\cup V)-b$, then
we have $w_3(\mathcal L)\ge w$.
\end{lem}
\begin{proof}
Choose $U$ smallest over these configurations. If $U\cap C=\emptyset$,
apply Lemma~\ref{oneunit} with $[2,4]$ at vertices seeing $T$.
For $d=5$ use $[1,3]$ at $U\cap C$ unless some $v\in U$ seeing
$T$ has $d_S(v)=2$.

For $d=5$, we show that every neighbor in $U$ of $a\in U\cap C$
has $d_S\le1$. Reaching either exit while avoiding its mate
leaves width one to $b$ by a linkage. Thus $a$ cannot see such
a $v$, since entering $a$ directly or via $v$ gives $[1,5]$ and
we can continue avoiding $v$. Nor can two members of $U\cap C$
share a neighbor in $U$, by the two-step shift.

Still for $d=5$, suppose $a,a'\in U\cap C$ are adjacent. In the component $F$ of
$U-a'$ containing $a$, degrees off $a$ counting exits are at least
three by these restrictions. Entry at $a$ directly or via $a'$
gives $[1,4]$, so a variation of one or two to a fixed exit suffices.
In any $2$-connected block $B$ of $F$ take the entry $c$ from $a$
as target and vertices of $B-c$ reaching an exit off $B$ as starts.
Deleting $a',c$ cannot separate $B-c$ from the exits, and every
branch reaches an exit. Thus there are starts, including all
vertices of $B-c$ of degree two in $B$. Apply Lemma~\ref{source}(ii).
Hence $F$ is a tree. A deepest leaf other than $a$ sees both exits
and admits width two via $a'$ if adjacent to it, otherwise since
$d_S=2$. It cannot see $a$ by the restrictions above. Its parent
either sees an exit, allowing a detour via the leaf, or has two
leaf children. From one reach an exit directly or via the other.
Thus $F=\{a\}$ and symmetrically $U=\{a,a'\}$, contrary to $v\in U$.

Move $a\in U\cap C$ into $T$. Degrees on $U-a$ remain at least
three by the preceding argument for $d=5$, directly for $d\ge6$.
Shrink $U$ as above. Minimality forces $d_S=3$ somewhere in
the new end, so $d\ge6$. Delete that vertex and apply the
construction above, since each restored vertex retains at least
$d-3$ neighbors off the tail.
\end{proof}

For the next two lemmas suppose $R$ is $3$-connected after
suppressing $b$ if of degree two, and $d_S\le2$ off $b$.

\begin{lem}\label{crossfive}
For $d=5$ let $a\in C$ have a neighbor $v\in R-b$ seeing $T$
or belonging to $C$. If $Q=R-\{a,v\}$ is connected, we have
$w_3(\mathcal L)\ge w$.
\end{lem}
\begin{proof}
If $v\in C$, label $a,v$ so $d_{R-v}(b)\ge2$,
possible by connectivity of $Q$. Put $F=R-v$, moving $b$ to
the tail if it becomes a leaf. By the suppression hypothesis $F$ is
$2$-connected, with endpoint $c\ne a$ since $Q$ is connected.
Adjoin a root $h$ seeing $c$ and chosen starts including $a$
and every degree-two vertex off $c$. Each such vertex sees $v$
and two prefix vertices. With common prefix width three,
Lemmas~\ref{minside} and~\ref{t5}(ii) at degree three between
$h,c$ suffice unless there is an exceptional pair. A whole
exception leaves a triangle. A proper pair misses $h$, even
on its boundary, by $2$-connectivity of $F$.
If $v$ sees $T$, use $[2,5]$ directly or via $v$. In either
exception vary the $(a,c)$-length by one, linking $a,c$ to the
two exits for a proper pair. Prefixes $1,3,5$ at $a$ then suffice.

Let $v\in C$. No neighbor of $v$ in $F-c$ sees $T$ by the
preceding case, since its deletion leaves $F$ connected. Use
$[1,4]$ at all such neighbors seeing $x$, including the required
starts. Each $t\in T$ sees $Q-b$ by degree, so
$15\le n\le|Q|+|T|+5\le3|Q|+3$. Thus $|F|\ge5$, leaving only a
proper exceptional pair $u,w$ with exits $p,q$. One, say $u$,
sees $v$ by the original connectivity. It misses $T,x$ and sees
$z$ by degree. If $a$ is not an exit, reach the nearer exit $p$
from $c$ in $F-a$. Use $xvup,xtzvup,xtzavuqwp$ for $t\in T$.
If $a=q$, enter $a$ in $1,4,6$ steps directly or via $vuw$
and continue off $u,w$. Indeed $F-\{u,w\}$ is connected since
$|F|\ge5$ and every component off $p,q$ sees both.
\end{proof}

\begin{lem}\label{triadd}
Under the hypotheses preceding Lemma~\ref{crossfive}, we have $w_3(\mathcal L)\ge w$.
\end{lem}
\begin{proof}
Maximize $j=|T|$ and write $h$ for the tail length. If
$C=\emptyset$, the set $Z$ of nonendpoints seeing $T$ includes
all with $d_S=2$. Count edges from $T$ to obtain
$(d-3-h)j\le2|Z|\le2(|R|-1)$. Use $[2,4]$ on $Z$ in the root
construction of Lemma~\ref{built} at degree $d-1$. Induction
leaves order $|R|-1\le N\le2d-3$, hence $j\ge u_0-h\ge4$.
For $h=0$, $|Z|\ge3$ gives $N=|R|+1$, $j\ge u_0+2$ and
$7(d-3)\le4d-10$, impossible. Thus $h=1$, $|R|\ge2d-7$
by counting, and $y$ sees $T$ since $|Y|\ge j$. As in
Lemma~\ref{built}, lengths to $b$ run from at most four to a
spanning path with gaps at most three. Enter through $Z$ and
append $by$ to cover $[7,|R|+4]$, joining lengths $2,4$.

Move $a\in C$ into $T$, transferring a leaf $b$ to the tail.
The remainder stays $2$-connected by the suppression hypothesis.
If the new tail is $cby$, then $b$ sees at least $d-2$ prefix
vertices including $a$, and $y$ sees some $u\in T-a$ since
$|Y|\ge|X|\ge|T|\ge3$. For $d\ge6$ choose three prefix neighbors
of $b$ including $a$ but avoiding $u$. Apply the construction
before Lemma~\ref{nest}, restoring the others with at least
$d-4$ neighbors each, then restoring $y$ or leaving it a leaf.
For $d=5$ do likewise with $x,z,a$ if $b$ misses $T-a$.
Otherwise $d=5$ and $b$ sees $t\in T-a$. In the old remainder
with $b$ suppressed, Lemma~\ref{t5}(ii) at degree three gives
width two from $a$ to $c$ off $ac$ unless the graph is $K_4$.
Prepend $xa$ and append $cby$. Gain three with $cbtzuy$ if
$t\ne u$, otherwise with $xt'za,cbty$ for $t'\in T-\{a,t\}$.
Even $K_4$ gives $5,6,8,9$ besides length two.

Thus the tail still has length at most one. Now $d_S\le3$ on
$R-b$, with equality only at neighbors of $a$ seeing two old
prefix vertices. For $d=5$ Lemma~\ref{crossfive} excludes equality,
since isolating the old endpoint would make its other neighbor
the new endpoint. Hence $d_R\ge3$ off $b$ and Lemma~\ref{extract}
applies.

Suppose $d_S(v)=3$, $d\ge6$, and deleting $v$ leaves
$2$-connectivity after moving any leaf endpoint. Apply the
construction before Lemma~\ref{nest}. Each discarded vertex
retains at least $d-4$ neighbors off even a two-edge tail.
Restore them and absorb tail vertices whenever possible.
Only $K_{3,3}$ with tail $cby$ remains. Write $T_0=N_T(v)$.
Then $b$ sees $v$ and at least three of $\{x,z\}\cup T_0$.
The restored vertices miss $b,y$, so again $y$ sees $T_0$.
If $b$ sees $x$ or $z$, reserve $t\in T_0\cap Y$ leaving a
neighbor of $b$ in $T_0-t$, possible since seeing both gives
$|Y|\ge4$. Use (E) on $\{x,z,v\},T_0-t$ with $b$. Restore $t$
with at least $d-5$ remaining neighbors, leaving $t,y$ on the
tail if needed. Otherwise $b$ sees all of $T_0$. For
$t\in T_0\cap Y$ use (O) on $\{x,b,v\},T_0-t$ with edge $bv$.
Restore $z,t$, adjacent and each seeing the $2$-connected part.
A shared sole neighbor leaves only a pendant triangle, still a
partial $2$-tree with $y$ restored. Apply Lemmas~\ref{pendant}
and~\ref{built}.

Maximality of $j$ now excludes Lemma~\ref{extract}(1).
Every ordinary end sees $a$, else its exits separated the old
remainder. The preceding deletion argument gives $d_S\le2$
on the selected ends off $b,v_0$ and in every ordinary end
compatible with another. Thus Lemma~\ref{balpair} forces
$b\in V$. Apply Lemma~\ref{nest} unless $V=\{v_0,b\}$,
$d_S(v_0)=3$, $d=6$.

Write $r,s$ for the exits with edges $rv_0,v_0s,v_0b,sb$.
By Lemma~\ref{extract}, $R-V$ is a $2$-connected block $M$
with possibly a cut-edge $cs$, $c\in M$. If $v_0$ sees only
one of $T$, use the initial diamond. Each discarded vertex
sees at least four vertices in $M\cup\{s,b,y\}$. If each
retains two in $M$, restore them, leaving at most a tail.
Otherwise the cut-edge occurs and $s$ sees both a restored
vertex and $a$ since $d_R(s)=3$.
Thus $z'=v_0$ or, with the cut-edge, $z'=s$ sees two members
of $T$. Shrink $U$ as in Lemma~\ref{nest} until $U\cap C=\emptyset$
but $U$ still sees $T$. For $d=6$ this uses no bound on the second side.
As in Lemma~\ref{balpair}, $z'$ gives lengths $2,4,6$ to
vertices seeing $T$. For $z'=v_0$ link to $s$ and take $sb$.
For $z'=s$ link to $r$ and take $rv_0b$ (then $s$ has just one
neighbor outside $V$ and cannot be a first exit). Adjoin a root
at the vertices of $U$ seeing $T$. Lemma~\ref{apaths} at degree
five adds three, excepting the unused first exit.
\end{proof}

\begin{lem}\label{square}
Let $C$ be a $4$-cycle through $x$ in $G-y$. Remove $y$ if it
is a leaf of $G-C$. The remaining graph off $C$ is not $2$-connected.
\end{lem}
\begin{proof}
Write $C=xazux$, $A=\{x,z\}$ and $T=\{a,u\}$.
Apply Lemmas~\ref{bal2} and~\ref{extract}, using Lemma~\ref{triadd}
in (1). Some nonendpoint sees $T$ by degree.

Two compatible ordinary ends miss $T$ and have $d_S\le1$ by
Lemma~\ref{balpair}. Each sees $z$ by Lemma~\ref{cut}.
As in Lemma~\ref{twoordinary}, start in either end and traverse
the other. Lemma~\ref{cold1} gives width $d_1-1$ avoiding the
unused exit. The other traversal adds $d_1-1$ with gaps at most
two. One more unit suffices, so Lemma~\ref{t5}(ii) at degree
$d_1+1$ leaves two exceptional cliques. A clique of size $d_1+1$
used first gives one to $d_1+1$ steps from a fixed neighbor of
the exit, since every vertex sees $x$ or $z$. Thus both have
size $d_1$, complete to both exits and to $z$, as entry in
both one and three steps suffices. The spare exit gains one
and coincident pairs allow direct entry into the second clique.
Hence the exit pairs meet only at $b$.
Apply Lemma~\ref{chain} with $h=d_1,\ell=3,\lambda=0,k=1$.
Degree at most three gives $d_S\ge d_1-1\ge2$, hence $[1,3]$
or $[2,4]$. This verifies (1) and, for $d_1\le4$, also (2).
Otherwise a noncut vertex as in (2) sees all four prefix
vertices, giving (O) since deletion leaves $\mu\le1$.

Now $b\in V$. If $U$ sees $T$ use Lemma~\ref{nest}. If it
misses $T$ but attains two use Lemma~\ref{balend}. Otherwise
apply Lemma~\ref{difficult} with $a=1$, entering at a neighbor
of $z$. Lemmas~\ref{cold1} and~\ref{avoid} give the size and
neighborhood conditions. Vertices with $d_S=2$ admit $1,3$
or $2,4$, and $d_S=1$ gives one, three or both two and four.
\end{proof}

\begin{proof}[Completion of the proof of Lemma~\ref{t5}]
Recall $|X|\le|Y|$. We delete $S=\{x\}\cup T$, $T\subseteq X$,
leaving a $2$-connected $R$ with at most a tail $by$ ($b=y$
otherwise). An edge $au$ in $X$ is \emph{admissible} if
$T=\{a,u\}$ leaves such a remainder.

\emph{Extending Lemma~\ref{square}.}
We also exclude a cycle $xazux$ leaving a $2$-connected block
$M$ with tail $cby$ or $csby$, $c\in M$, provided $bz$ or $xz$
is present and for $csby$ also $|X|\le3$. By (E) and Lemma~\ref{pendant}, $au$ is absent.
If $bz$ is present, $b,y$ have a common neighbor $p$ in
$\{a,u,z\}$, since $b$ sees at least three cycle vertices and
$|Y|\ge|X|$. Choose $q$ there seeing $b,p$ with $z\in\{p,q\}$.
Use (E) on $y,b,p,q$ with the roots reversed. The remaining
$t\in\{a,u\}$ sees $x$ and a vertex outside $x,z,b,y$, so the
remainder is connected. A second block that is not a partial
$2$-tree requires a complete graph on $x,t,s$ and one vertex
of $M$, impossible since $|X|\le3$ in this case.

Otherwise $b$ sees $x,a,u$, $xz$ is present, $d=5$ and the tail
is $cby$. Hence $X=Y=\{a,u,b,z\}$ induces a $4$-cycle. Each
member sees $M$ exactly once, since otherwise deleting $x$ and
the other three contradicts Lemma~\ref{square}. The four edges
reach at least three vertices by $3$-connectivity. Choose two,
$p,q$, including any repeated one. In $M+pq$ nonroots have degree
at least four, at most two attaining four. Lemmas~\ref{minside}
and~\ref{t5}(ii) at degree four give width three. Extend to $x,y$
via the corresponding cycle vertices, matching them to the other
two on the cycle and inserting the latter independently next to
the roots.

\emph{Admissible edges.}
For admissible $au$, a degree-two nonendpoint sees all of
$x,a,u$, giving (E) if deletion leaves $\mu\le1$. Thus
Lemma~\ref{extract} applies. At its indicated nonendpoints $v$,
seeing $a,u$ gives (E), and seeing $x,a$ gives $xvaux$.
Deleting this cycle leaves a tail of length at most two, or
three for $v_0$ when $Y\subseteq\{a,u,b\}$. Lemma~\ref{square}
and its extension exclude both. Thus degrees there are at least
$d-1$, excluding the exceptional end. Each ordinary end sees
$a$ or $u$ by Lemma~\ref{cut}, giving lengths $2,3$.
Lemma~\ref{four} with $g\le1$ excludes (2). Consequently (1)
holds, and the only possible vertex outside $x,y,a,u$ seeing
two of $x,a,u$ is an endpoint $v$ with $Y-\{a,u\}=\{v\}$.

Let $T$ induce a matching of admissible pairs and isolated
vertices. Call a nonendpoint \emph{removable} if deleting it
preserves $2$-connectivity after setting aside a possible leaf
endpoint, or if it is $v_0$ in Lemma~\ref{extract}. Denote the
remaining block by $M$ and the start of its tail by $c$.
A longer tail is $cby$ or $csby$, with $b$ now the predecessor
of $y$. The deleted vertex sees $b$ and, for $csby$, sees $s$
but misses $y$. In this case two prefix neighbors force $d=5$
since $d_R(v_0)=3$.

\emph{Tails after enlarging $T$.}
Allow one new pair $t,v$ of unknown admissibility. For a tail
$cby$, $b$ sees at least two members of $T$, three if it misses
$x$. Write $r=|T|$. For $r\ge4$ choose two such neighbors $a,u$,
preferring a matched pair. Only the new pair can qualify by the
preceding endpoint restriction and $|Y|\ge r$. Each other member
of $T$ sees $M$. If just once, it sees $b,y$ and has a mate
missing $b$ by preference. Restore such mates first, each seeing
$M$ twice, then the others and $y$. As $|Y|\ge4$, $y$ has at
least one remaining neighbor, contradicting Lemma~\ref{square}
for $xabux$. For $r=3$ choose $a,u$ leaving a neighbor of $y$,
possible since $bx$ forces all of $T$ to see $y$. If this neighbor
sees $M$ only once, it sees $b$, so use the extension instead.

For $r=2$, $d=5$ and $X=Y=\{a,u,b\}$. If $u$ sees $M$ twice,
$ab$ is admissible. Use the root construction of Lemma~\ref{built}
on $M+u$ with endpoint $u$ and starts the neighbors of $a,b$ in
$M$. None sees both, so nonroot degrees remain at least five.
Entry in two or three steps and the edge $uy$ suffice by minimality,
since the new order lies between $n-5\ge10$ and $n-3$.
If both see $M$ just once, $au$ is present and their neighbors
and $c$ are distinct by $3$-connectivity. Adjoin a root adjacent
to these three in $M$ and prescribe it and $c$. This restores
$3$-connectivity since $M$ is $2$-connected and every component
after two deletions sees the new root. Apply minimality at degree
five and order $n-4$, entering via $a,u$ and appending $cby$.

For $csby$ we need only $d=5$, $v$ seeing $s,b$ but missing $y$,
and $s$ seeing at most one of $T-\{t,v\}$. Then $X=T$ and
$Y=(T-v)\cup\{b\}$. Each of $s,b$ sees at least two of $T-v$,
so $s$ sees $t$ and some $p\in T-\{t,v\}$. If $b$ sees
$q\in T-\{t,v,p\}$ use $xty,xtvby,xpstvbqy$. Otherwise both
see just $t,p$ in $T-v$. Use (E) on $x,t,v,s$. Put
$W=T-\{t,v,p\}$ and restore $W$ to $M$. Each vertex of $W$
misses $s,b,t,v$ and has at most three neighbors outside $M$,
namely $x,y$ and its possible mate. Hence each has at least two
neighbors in $M$, so the resulting graph $M'$ is $2$-connected.
The matching condition implies that $p$ misses $t,v$. Its only
possible neighbors outside $M'$ are $x,s,b,y$, so $d_G(p)\ge5$
forces $p$ to have a neighbor in $M'$.

In the remainder $b$ sees only $p,y$. If $W=\emptyset$, the
triangle $pyb$ attaches to $M'$ only through $p$. Otherwise
$y$ sees every vertex of $W$. If $p,y$ have distinct neighbors
$p',y'$ in $M'$, add the ear $p'pyy'$ and then $b$ adjacent to
$p,y$, preserving $2$-connectivity. If no such choice is possible,
$p,y$ have just one common neighbor in $M'$ and no others there.
The extra block is then a diamond, a partial $2$-tree.
Thus $\mu\le1$ in every case.
For a tail of length at most one, restoring $T-\{t,v\}$ proves
$tv$ admissible, since each restored vertex misses $t,v$ and has
two neighbors in the block besides $x,y$ and its possible mate.

\emph{Removable vertices.}
Suppose a removable $z$ misses $x$ and sees exactly two members
$a,u$ of $T$. Delete $z$ and restore $T-\{a,u\}$, each seeing
at least three vertices of $M$ and its tail together. Enlarge $M$
to the block containing it, absorbing an initial tail segment,
and update $c$. A restored vertex still outside $M$ sees only
$c$ and later tail vertices among the old block and tail.
Without such a vertex, Lemma~\ref{square} or its extension applies
to $xazux$, since length three forces $|X|\le|Y|\le3$ as $z$ misses
$y$. Thus the tail has length at least two. Besides $xazby$ we
seek lengths two and seven.

Fix a restored vertex $p$ outside $M$. For $cby$ it sees $c,b,y$,
has a mate outside $M$ and forces $d=5$. Use $xpy$ and either $xuzapcby$ for
mate $a$ up to symmetry, or $xazbcpqy$ for mate $q$ outside
$\{a,u\}$. For $csby$ again $d=5$. At most one member of $T$
misses $y$, so assume $ay$ present. Use $xay$ and, if $p$ sees
$c$, $xpcsbzay$. Otherwise $p$ sees $s,b,y$. Each of $s,b$
sees at least two of $\{x\}\cup T$, and at most one sees $x$.
Thus some $q\in T-p$ sees one of them. Order them as $i,j$
with $qi$ present. For $q\notin\{a,u\}$ use $xqipjzay$.
Otherwise relabel $q=a$ and use $xuzaijpy$.

\emph{Enlarging the matching.}
Choose $T$ largest with $d_S\le2$ off $b$ and $d_S\le1$ at
removable vertices, initially possible with $T=\emptyset$ by
Lemma~\ref{cut}. Since $d_R\ge3$ off $b$, Lemma~\ref{extract}
applies.

Two compatible ordinary ends give the exception in
Lemma~\ref{twoordinary} with $d_1=d-1$, $\lambda=0$, using
lengths one or two wherever $d_S=1$. Both see $T$ by
Lemma~\ref{cut}. Apply Lemma~\ref{chain} with
$h=d-2,\ell=2,\lambda=0,k=1$. Every degree-two vertex of $R-b$
sees $b$. A noncut one outside the cliques would be removable.
Indeed any branch after its deletion off the block containing the
cliques would have two exits other than $b$, hence an ordinary
end by Lemma~\ref{extract} and degree, contradicting the form
of compatible ends. But $d_R=3$ forces $d_S\ge2$.
In Lemma~\ref{extract}(1) set $D=R-b$. In (2) we have $b\in V$. Keep $V$ fixed
and set $D=U$, allowing further shrinking as before
Lemma~\ref{nest}. In both cases $d_S\le1$ on $D$. In (2) it
suffices to maintain this bound on $U$ and $V-b$. If $U$ sees
a paired member of $T$, lengths $2,3$ suffice by Lemma~\ref{four}.
If $U\cap X=\emptyset$, use Lemma~\ref{oneunit} with $d_1=d-1,\ell=m=2$.

Whenever possible move $t\in D\cap X$ into $T$, which it misses.
Take the new set $D$ of nonendpoints in (1), or shrink $U$ in (2).
Indeed $d_S\le2$ on the remaining vertices of the old $D$, and
a longer tail was excluded above. If a removable $v$ in the new
$D$ has $d_S=2$, it sees $t$ by the old bound and $x$ since it
cannot see exactly two members of $T$ while missing $x$. Move it too. Only $v_0$ could leave $csby$. Then $s$
was a nonendpoint before moving $t$, so saw at most one old
member of $T$, and the preceding tail argument applies.
Thus $tv$ is admissible.
After this second move no remaining nonendpoint sees two of
$x,t,v$, since $Y-\{t,v\}=\{u\}$ would make $u$ the endpoint.
Together with the original bound this gives $d_S\le2$ on what
remains of $D$. Equality at a removable vertex would force it
to miss $x$ and see exactly two members of $T$.
In (2) shrink again after moving $v$ if needed. Every new ordinary
end consists of removable vertices, and no moved vertex sees $V$.
Thus $d_S\le1$ persists on $U$ and $V-b$.
This gives an impossible strict descent in (2), while in (1)
maximality precludes the first move.

Consequently $X\subseteq T\cup\{b\}$. Write $r=|T|$, $h$ for the
tail length. If $b\in X-T$, then $h=1$, $X=Y=T\cup\{b\}$
by $|X|\le|Y|$. Thus $r\ge2$ since two common neighbors alone
form a cut. Each member of $T$ contributes at least $d-4$
distinct neighbors in $R-b$ without overlap. Join a new root
to their union $A$ and to $b$. If $d_R(b)=2$, then $A\not\subseteq N_R(b)$.
Otherwise deleting $N_R(b)$ separates $x,y$ from
$R-(\{b\}\cup N_R(b))$, nonempty since $d_R\ge d-1$ off $b$.
Thus the new graph is $3$-connected of order $N=n-r-h<n$ with
degrees at least $d$ off the roots. Replace the first edge by
two steps and append the tail. Minimality gives $N<2d$, whence
$r+h>u_0$ and $r\ge u_0\ge5$ by Lemma~\ref{dense}. Each
member of $T$ loses at most
$x,y$ and either its mate or $b$, with at most one extra loss per pair.
Indeed for $h=1$ both members $t,v$ see $b$ only if
$Y\subseteq\{b,t,v\}$, whereas $|Y|\ge r$. Hence the contradiction
\[
 N\ge |A|+2\ge r(d-3)-\lfloor r/2\rfloor+2
 \ge5(d-3)\ge2d.\qedhere
\]
\end{proof}

\subsection{Separating pairs and dense subgraphs}\label{cuts}
\begin{lem}[Liu and Ma {\cite{LM}}]\label{lem:lm}
If $G$ is bipartite and $\delta(G)\ge k\ge3$, then $G$ has $EC(k)$.
\end{lem}

\begin{lem}[Dirac {\cite{Dirac}}]\label{lem:dirac}
A $2$-connected graph $G$ of order $n$ contains a cycle of length
at least $\min\{n,2\delta(G)\}$.
\end{lem}

\begin{lem}[Brandt, Faudree and Goddard {\cite[Theorem 1.7]{BFG}}]\label{lem:bfg}
Let $G$ be a nonbipartite graph of order $n$ with $\delta(G)\ge(n+2)/3$.
Then $G$ has girth at most four and contains a cycle of every
length from its girth to its circumference.
\end{lem}

Call a $2$-connected graph $G$ of order $n\ge2k$ with
$\delta(G)\ge k\ge3$ and without $EC(k)$ a \emph{counterexample}.
By Lemma~\ref{lem:lm}, $G$ is nonbipartite. Also $n\ge3k-1$.
Otherwise $\delta(G)\ge(n+2)/3$ and Lemmas~\ref{lem:dirac}
and~\ref{lem:bfg} give all cycle lengths from $4$ to $2k$.

Assigning a negative sign to every edge in the theorem of DeVos
and Nurse yields the following statement for simple graphs.

\begin{lem}[DeVos and Nurse {\cite[Theorem 1.1]{DN}}]\label{lem:dn}
Let $e,f$ be distinct edges of a $3$-connected graph $G$.
If all cycles through $e,f$ have the same parity, then
$G-\{e,f\}$ is bipartite if $e,f$ are disjoint, and $G-v$ is
bipartite if they meet at $v$.
\end{lem}

\begin{lem}[Gao, Li, Ma and Xie {\cite[Theorem 6]{GLMX}}]\label{lem:glmx}
Every $3$-connected graph of order at least six contains two
cycles of consecutive even lengths.
\end{lem}

For similar arguments using separating pairs see Liu and
Ma~\cite{LM} and the proofs of Lemmas~2.3 and~2.4 in~\cite{BGLP}.

\begin{lem}\label{cutall}
Every counterexample is $3$-connected and has $k\ge4$.
\end{lem}
\begin{proof}
Call each component left by a $2$-cut a \emph{side}. Adjoin the
two cut vertices to a side and omit their edge. The blocks form a chain
between them by $2$-connectivity, and degree forces a $2$-connected
block. In such a block a bipartition would give $k-1$ odd lengths
of step two from the entry to a neighbor by Lemma~\ref{apaths},
excepting the exit. The joining edge would close them to give
$EC(k)$. Thus linking entry and exit to an odd cycle gives both
parities. Now apply Lemma~\ref{apaths} between entry and exit.
Step two would suffice with the appropriate parity on the opposite
side. Hence each $2$-connected block gives $k-1$ consecutive
lengths. The opposite side, even with the boundary edge, cannot
give width $k-1$ with gaps at most $k-1$.

Three disjoint sides with boundaries outside their union are
impossible. Contract them, preserving $2$-connectivity since
deleting any side leaves a connected graph. A cycle through all
three gives $3k-5$ consecutive lengths. Otherwise a cycle through
two and an ear through the third give a theta. Two branches have
intervals of like initial parity, yielding $2k-3$ consecutive
lengths starting even.

Suppose a $2$-cut exists. A minimal side of order $d$ becomes
$3$-connected on adding its boundary and boundary edge.
For $k\ge4$ apply Lemma~\ref{t5}(ii), since $3\le k-1$.
For $k=3$ a difference of two suffices, so (iii) forces $K_4$.
Thus we have an exceptional clique, $d=k-1$ or $k$, giving cycles $[4,d+2]$
with its boundary (insert both ends on disjoint edges in the
partition type). The opposite chain has just one $2$-connected
block $B$ since each gives $k-1$ consecutive lengths. By degree
at most one cut-edge precedes or follows it. In $H=B+uv$ with
entry $u$ and exit $v$, $e=uv$ represents the exterior side $W$
giving $[a,a+k-2]$, $a=|W|-k+3\le d-k+5$.
Indeed $uv\notin E(G)$, since length one violates the width bound
for $a\le k$ and otherwise gives $[a+1,a+k]$, completing the
even lengths through $2k$. If $H$ is $3$-connected the other side
is exceptional too. The sum interval ends at $n$. Its lower
endpoint is at most eight, and at most six if both cliques are
of the complete type. This suffices.

Otherwise choose a $2$-cut $s,t$ of $H$ minimizing the component
$X$ meeting $e$. Indeed $u,v$ do not separate $H$ since three sides are impossible.
The other component $Y$ gives $[b,b+k-2]$ for $f=st$. Now $H'=H[X\cup\{s,t\}]+f$ is $3$-connected.
Indeed it is $2$-connected with $|X|\ge2$ by $\delta(H)\ge3$.
Neither endpoint pair separates it. Separating the surviving ends
of $e,f$ contradicts minimality, and a component missing both
would give three sides with $W,Y$.
Replacing $e,f$ in any cycle through both gives $2k-3$ consecutive
lengths starting odd. Thus these cycles have the same parity.
By Lemma~\ref{lem:dn}, deleting their common end if adjacent,
or both edges otherwise, leaves a bipartite graph.
If the edges meet, say $s=v$, apply Lemma~\ref{source}(ii) in $H'-v$ toward $t$ from
$u$ or any degree-two vertex other than $t$. The difference is
two. From $u$ close via $W,Y$. Any other start $z$ sees $v$ and
has degree three in $G$, so $k=3$. Close by $zv$ and the two
lengths through $Y$.

Let $e,f$ be disjoint. For $H'=K_4$, comparing $sut$ and $suvt$
with $e$ replaced forces $a\ge k$ by the width bound opposite $Y$.
Then $usv$ closed through $W$ gives $[a+2,a+k]$, completing the
even lengths through $2k$ since $a\le d-k+5$.
Let $|H'|\ge5$, $F=H'-e-f$. For $k\ge4$ let $i,j$ be the endpoint
color sums of $e,f$ modulo two. Exactly one of $a+i,b+j$ is even,
say $a+i$. In $F-t$ Lemma~\ref{apaths} from $u$ to $v$ excepting
$s$ gives $k-2$ lengths of step two. Closing through $W$ gives
$3k-7$ consecutive lengths starting even.
For $k=3$, two $(s,t)$-lengths differing by two in $F$ suffice with
$Y$. Since $F+st$ is $2$-connected and $\delta(F)\ge2$, applying
Lemma~\ref{source}(i) across a $2$-connected block forces $u,v$
to share a neighbor, hence a color. In $H'-f$ even cycles avoid
$e$, and two $(s,t)$-paths differing by two both use $e$ or both
avoid it. Thus Lemma~\ref{t5}(iii) suffices after replacement.
Hence $G$ is $3$-connected. Since $n\ge2k\ge6$,
Lemma~\ref{lem:glmx} excludes $k=3$.
\end{proof}

Following~\cite[Section 4]{clwwy} and~\cite[Section 3]{LMZ}, we
close paths through a dense subgraph with ends in prescribed sets.
Write $\mathbf1_Q$ for the indicator of $Q$. Let $D_t$ be
$K_{4,t}$ with a perfect matching on the four vertices, and
$D_3^-$ be $D_3$ minus a cross edge.
A \emph{core} of order $m\ge4$ has cycles $[4,m]$, contains $W_5$
if $m=5$, and has paths of all positive lengths
$m-h\le \ell<m$, $h=h(a,b)=\max\{3,a+b-\mathbf1_{a=b}\}$, between
any nonempty sets $A,B$ of sizes $a,b$ with $|A\cup B|\ge2$,
except possibly length two for $m=7,\{a,b\}=\{1,4\}$.
Internal vertices may lie in $A\cup B$. Thus cores are
Hamiltonian-connected and hence $3$-connected.

\begin{lem}\label{corethm}
No counterexample contains a core. In particular, $K_4$, $W_5$,
the triangular prism and $D_3^-$ are excluded.
\end{lem}
\begin{proof}
First consider a Hamiltonian-connected graph on $V$ of order
$m\ge6$. We show that it gives lengths one and two when required.
Put $u(X)=|N(X)|-|X|$. If $\emptyset\ne X\subseteq V$ and
$N(X)\ne V$, then $u(X)\ge2$ unless $X$ is independent of size
$(m-1)/2$. For $X\subseteq N(X)$ use $3$-connectivity. Otherwise
each vertex of $X-N(X)$ has all its neighbors in $N(X)-X$.
On a Hamiltonian path with both ends in $N(X)-X$, each such
vertex fills a distinct gap between successive members of $N(X)-X$.
If $u(X)\le1$ all gaps are filled, so the path alternates between
the two differences, giving the exception.

If no edge joins $A,B$, then $B\subseteq V-N(A)$, so $a+b\le m-2$
unless $A=B$ is exceptional. In either case $h\le m-2$.
If length two is missing, the neighborhoods of $A-B$,
$B-A$ and the singletons of $A\cap B$ are pairwise disjoint.
Each singleton contributes at least three. Hence $h\ge m-2$ gives
$|A\cap B|+u(A-B)+u(B-A)+\mathbf1_{a=b}\le2$.
If both differences were nonempty, each would contribute at
least one. Thus both would be exceptional and hence equal in
size, giving $\mathbf1_{a=b}=1$, a contradiction. If both were
empty, then $A=B$ and $u(\emptyset)=0$, so the left side would
be $|A|+1\ge3$. Thus exactly one difference is nonempty.
Since $A,B$ are nonempty, $|A\cap B|\ge1$. The inequality now
forces $|A\cap B|=1$ and $u(D)=1$ for the nonempty difference
$D$, so $D$ is exceptional.
Now $m-2\le (m-1)/2+2$, forcing $m=7$ and sizes one and four.

Obtain $G_i$ from the complete bipartite graph with parts
$\{0,1,2\},\{3,4,5\}$ by adding $01,02$ and a vertex $6$ with
neighborhood $\{3,4,5\}$, $\{0,3,4\}$ or $\{1,3,4\}$ for
$i=1,2,3$, respectively. These and the four
graphs in the statement are cores by Appendix~\ref{ap:cores}.
If $u$ sees more than half of a core of order $m$, adding
$u$ gives a core unless $m=2t-1$ and its neighborhood $U$ there has size $t$
with independent complement $I$.
Indeed insert $u$ on a Hamiltonian cycle and on Hamiltonian paths.
Only on a path with $U$ occupying exactly the odd positions can
insertion fail. Given an edge in $I$, cut after its ends, join
their successors through $u$ and reverse the intervening segment.
This gives the three longest lengths between old vertices.
For an end $u$ extend old paths. At $m=4$ we obtain a wheel.

In the exception we can add $u,v$ together if either
(i) $v$ has a different old neighborhood $V$ of size $t$ with
independent complement $J$, or (ii) $v$ sees $u$ and at least
$t-1$ old vertices including $t-2$ in $I$. For $t=3$ use
$G_1,G_2,G_3$ with hub $0$ and $I\cup\{u\}=\{3,4,5\}$. Let $t\ge4$.
In (i), $I\cap J$ sees only $U\cap V$ of size $|I\cap J|+1$,
so $I\cap J=\emptyset$ by the neighborhood bound above. Thus $I,J$ omit just
one old vertex. On any Hamiltonian path or cycle at least
$2t-4$ edges join $I,J$. Cut two directed alike, join like ends
through $u,v$ and reverse the middle. To gain one insert $u$ or
$v$ since $U,V$ cannot both occupy the odd positions.
For an end $u$ prepend it to old paths starting in $J$, inserting
$v$ on a Hamiltonian path since $V$ misses the start.
Similarly for $v$. In (ii) insert $vu$ on an edge from
$I\cap N(v)$ to $U$ on any Hamiltonian path or cycle, even a
path missing one vertex. Insert $u$ alone for the shorter cycle.
For one new end append both new vertices.

For two new ends extend old paths between their neighborhoods,
of total size at least $m$, giving $[3,m+1]$. Thus after $q=1,2$
additions Hamiltonian-connectedness gives lengths one and two
as above or by $W_5$.
Suppose a required length $\ell\ge3$ is missing. Let $c=m-\ell\ge4-q$
and let $x,y$ count old members of $A,B$. If at most $q$ new
memberships occur, counted with multiplicity, $x+y\ge c$.
Old paths suffice unless one count vanishes or $x=y=c/2$ and
one set alone contains all additions. In either case a new member
of old degree $r$ has $r+w\ge c+2$ for the opposite old count $w$,
using $r>m/2$ in the tie. With more memberships only $q=1$
remains. Take $w=\max(x,y)$ and use $x+y\ge c-1$ and $r>m/2$.
In both cases prepend to length $\ell-1$ since $w\ge2$ if $m=7,\ell=3$.

Choose a largest core $S_0$ in a counterexample, of order
$m\le2k-1$. Let $Z$ consist of the outside vertices seeing more
than half of $S_0$. If $Z\ne\emptyset$, then $m=2t-1$ and
all have the same neighborhood $U$ there by (i). Any $t-1$
members of $T=I\cup Z$ with $U$ retain a copy of $S_0$. Thus
$T$ is independent by maximality. Let $S=S_0\cup Z$.
Then $d_S(w)\le\lfloor m/2\rfloor$ outside $S$. Otherwise
if $w$ sees at least two of $U$, choose a copy retaining $t$
neighbors. The missed independent set meets the chosen $t-1$
vertices of $T$, hence equals them by the same bound on intersections, forcing
$w\in Z$. Otherwise $w$ sees some $u\in Z$. Retain as many
neighbors as possible among $t-1$ members of $T-u$ and apply (ii)
to $u,w$.

The path condition holds in $G[S]$ for $a,b\le\lfloor m/2\rfloor$
with $m=|S_0|$, so the required lengths are $m-h(a,b),\ldots,m-1$.
Assume no copy contains $A\cup B$. Distinct ends in $Z$ give
length two via $U$ and all longer lengths by shifting along an
old Hamiltonian cycle since $2t>m$. Otherwise take $z\in A\cap Z$,
$B-z\subset S_0$, with $a\le b$ if $z\in B$. Prepend from $z$
since $t+|B-z|\ge h+1$. Only length three for $m=7,a=3,b=1$
remains. Then $B\subset I$ and its vertex sees at least three of
$U$, meeting an edge in $U$ by nonbipartiteness.

Let $F$ be a component of $G-S$ of order $p$. Then
$\delta(F)\ge k-\lfloor m/2\rfloor\ge1$. The $\min\{3,p\}$
links from $F$ to $S$ in Lemma~\ref{lem:menger} are independent
edges since $F$ is a component of $G-S$. Closing an $F$-path of length $\ell$ whose end
neighborhoods in $S$ are $A,B$ as above gives cycle lengths
\begin{equation}\label{join}
 [m+2+\ell-h,m+1+\ell].
\end{equation}
Allow $\ell=0$ for $d_S\ge2$. Thus if each pair of ends has $h\ge h_0$, width $2k-2-h_0$
with gaps at most $h_0$ suffices.

Suppose $F$ has cut vertices. Take two end blocks with attachments
$c,c'$ and interior maxima $f,g$ of $d_S$, positive by $3$-connectivity.
Let $d_1=k-f$. From maximizers to $c$ we have width $d_1-1$ with gaps at most two
by adjoining a root $z$ adjacent to them and applying
Lemma~\ref{apaths} at $d_1+1$ (immediate for a cut-edge).
Thus $f=g$, else joining through $c,c'$ gives $(d_1-1)+(k-g-1)+f+g=2k-2$
terms. For $f=1$ Lemma~\ref{terminalblock} gives width $d_1-1$
with gaps at most three from a fixed start seeing $S$, since
each replacement sees $S$. Choose the opposite start seeing a
different member of $S$ by $3$-connectivity. Its width $d_1-2$
by Lemma~\ref{apaths} suffices with $h=3$.
Let $f\ge2$. Width $d_1$ with gaps at most three from starts with
$d_S\ge f-1$ suffices since $h\ge2f-1$. For a $2$-connected end
block with $d_1=1$ apply Lemma~\ref{source}(ii) from these starts,
including all interior degree-two vertices. For $d_1\ge2$ apply
Lemma~\ref{t5}(ii) at degree $d_1+1$ from $z$ to $c$ and Lemma~\ref{minside}.
Any proper exceptional clique avoids $z$ even on its boundary by
$2$-connectivity before adding $z$, so has $d_S=f-1$ and gives
width $d_1$ as in Lemma~\ref{terminalblock}. A whole partition
type gives $[1,d_1+1]$ from its clique to $c$.
Thus every end interior is a $d_1$-clique complete to its cut vertex
with $d_S=f$. For cut-edges this follows by degree.
Each path of length $j$ between two such cut vertices gives
$[m+5-2f+j,m+1+2d_1+j]$ by \eqref{join}. These $2k-3$ terms
must start odd, and $j\ge d_1+2f-3\ge3$ since one clique extends
$[4,m]$ through $m+d_1$.
Hence each intervening $2$-connected block is bipartite.
Apply Lemma~\ref{source}(ii) toward one cut vertex from the others
and all remaining degree-two vertices. Difference two suffices
after extending to terminal cliques, even from a noncut vertex
since $2+(d_1-1)+(k-2)+f-1=2k-2$. Thus deleting the end interiors
leaves a tree. The second vertex of a diameter has degree two in
$F$, else two terminal cut vertices are within distance two.
Starting there toward the opposite clique retains $h\ge2f-1$
and extends the preceding interval downwards.

Suppose $p+m\ge2k$. For $p\le3$ the graph $F$ is complete,
$d_S\ge k-p+1$ and \eqref{join} suffices. Let $p\ge4$ and let
$f\ge g$ be the two largest values of $d_S$. Write
$a=\max\{1,g-\mathbf1_{f=g}\}$ and $R=\{v\in F:d_S(v)\ge a\}$.
Call a minimal side in $F$ an end and its boundary vertices exits.

Every end meets $R$. Otherwise take an end $U$ with exits $s,t$
and maximum $b<a$. Then $1\le b\le f-2$, $d_2=k-b\ge3$, and $U$
with its exits and their edge is $3$-connected by minimality.
If $f\ge k-2$, link vertices attaining $f,g$ disjointly to $s,t$.
Since $2k-2-h(f,g)\le d_2-1$, strictly for $f=k-1$,
Lemma~\ref{t5}(ii) at degree $d_2$ leaves $f=k-2$, $m\ge2k-4$, $d_2\ge4$ and an
exceptional clique $U$ with $d_S=b$ throughout. From a maximizer
of $f$ approach either exit, then add $[1,d_2]$ steps through $U$,
inserting the unused exit if needed. This gives $d_2-1+f+b=2k-3$
terms, so all approaches have the same parity and length at least
two by \eqref{join}. On the component of this maximizer off $s,t$
restore $s,t$ as one vertex $r$. This graph is $2$-connected
since $F$ is, and bipartite by parity of the approaches. Apply
Lemma~\ref{source}(ii) to $r$ from the maximizer or any other
degree-two vertex off $r$. Difference two suffices since
$d_S\ge k-3>b$ at either start costs at most one closing length.

Thus $f\le k-3$. Take an end $V$ in another component off $s,t$
with maximum $c$ and let $d_1=k-c\ge3$. Adding a root at the
maximizers in $U$ gives width $d_2-1$ toward either exit, excepting
the other, or $d_2-2$ deleting it, by Lemma~\ref{apaths}. Similarly
for $V$. If $b=c$, replace the ends by edges. From a maximizer
of $f$ approach a cycle through both edges, possibly a digon.
Traverse one end and finish in the other avoiding its unused
exit, obtaining $2(d_2-2)+f+b\ge2k-2$ terms. For $b\ne c$ a shortest
path between distinct exit pairs gives $(d_1-1)+(d_2-1)+b+c$ terms.
For coincident pairs apply Lemma~\ref{arm} to either side with
its new root, using $3$-connectivity with the exit edge. Its first
alternative combines with full width opposite, its second with
the reduced width. Thus both ends are complete exceptions.
Via one exit we obtain $[2,d_1+d_2-2]$ and one more by inserting the
other, extending $[4,m]$ through $2k$.

For $f>g$ partition $R$ into the maximizer and the rest.
For $f=g=1$ partition $R$ by splitting its neighbors in $S$
into two groups. For $f=g\ge2$ take the maximizers and all of
$R$, splitting into singletons if $|R|=2$. Represent a singleton
by itself and a larger set by a new vertex adjacent to it.
Joining the representatives $x,y$ gives a $3$-connected graph
$H$. Indeed each new root sees at least two vertices of $F$.
After two deletions separating $F$, each component meets $R$
and thus contains or sees a surviving root.
Nonroot degrees are at least $d=k-a+1\ge3$.
Removing the $j$ new ends permits \eqref{join} with $h_0=h(f,g)$.
Since $2d-5+h_0\ge2k-2$, Lemma~\ref{t5}(i) leaves $|H|\le2d-1$,
gaps at most three, a Hamiltonian path and minimum length $\ell\le4$.
Thus we have $[m+2+\ell-j-h_0,m+p]$. To join $[4,m+\mathbf1_{f\ge2}]$
only $j+h_0+\mathbf1_{f\ge2}\le4$ needs $\ell\le3$.
In this case three independent edges force $f=g=1$ with one old
root $x$. Distance four in $H-xy$ forces a neighbor of $y$ to
miss $x$ and all its $k-1$ or more neighbors there, giving
degree below $d=k$.

Hence $p+m<2k$ for every component. Let $d_0=k-\lfloor m/2\rfloor$,
$\epsilon=m\bmod 2$. Then $d_0+1\le p\le2d_0-1-\epsilon$.
There are at least two components by order if $S=S_0$.
Otherwise $t=k$ forces $G=S$ containing $K_{k,k}$.
For $t<k$ at most one component gives
$|T|(k-t)\le2(k-t)(t-1)$ by counting edges from $T$ to $G-S$,
hence $n\le2k+t-2$, impossible.
Any two vertices of $F$ admit lengths two and $p-1$ by degree
and Lemma~\ref{lem:bc}, with gaps at most three. Indeed for $d_0\ge3$ deleting
two vertices leaves too few for two components of order at least
$d_0-1$. Apply Lemma~\ref{t5}(i), since width $2d_0-5\ge p-4$ leaves
at most one unit at the ends of $[2,p-1]$.
Thus \eqref{join} extends $[4,m]$ through $m+p$.

Take components $F_1,F_2$ and $p_0=\max_i|F_i|$. Use two independent
joining edges per component, with $d_i$ the larger degree in $F_i$
of their ends there. We seek two disjoint paths across $S$, each
linking attachments of different components, of total length
$2k-4-d_1-d_2\le \lambda\le m-2+\epsilon$.
Indeed $F_i$ gives a set $A_i$ of at least $d_i$ lengths by
shortcutting a Hamiltonian path from the higher-degree end to
each neighbor. For $m+p_0<\ell\le2k$ let $r=\ell-4-\lambda$.
Then $p_0-1-\epsilon\le r\le d_1+d_2$. Since $d_1+d_2\ge p_0+1+\epsilon$,
$A_1,r-A_2$ lie in $p_0-1+|r-p_0|<d_1+d_2$ consecutive positions
and intersect.

On a Hamiltonian path between the attachments of $F_1$ in a
copy of $S_0$, remove a segment of length $j>0$ between
attachments of the chosen ends of $F_2$, retaining its ends.
Then $\lambda=m-1-j$ suffices for $j\le m+3-2k+d_1+d_2$, a bound
at least $3+\epsilon$.
For $S=S_0$ minimize $j$. Mark the two
neighborhoods of total size $s\ge2k-d_1-d_2$. With $c$ common
marks and $j\ge2$, at least $\max\{1,c-1\}$ successive gaps
have length at least $j$ (every gap incident with a common mark
does). Thus $m\ge s-c+\max\{1,c-1\}(j-1)\ge s+j-3$ as required.
Otherwise choose $F_2$ seeing $x\in Z$. Use $x,y$ for $F_2$ and
$u,v\ne x$ for $F_1$, possible by three independent edges.
For $t\ge4$ take a copy avoiding $x$ containing $y,u,v$.
Substitute $x$ for an internal $T$-vertex one to four steps from
$y$, giving $j\le4$. Indeed $t-1$ independent positions need
$t-2$ separators, leaving only two extra. If none is available,
$t=4$ and $x,y,u,v$ lie in $T$. Join pairs via distinct common
neighbors in $U$, giving $\lambda=4$. For $t=3$ all cross edges exist.
Pair coincident attachments first, then across parts when possible,
using spare opposite vertices for same-part pairs. Thus $0\le \lambda\le4$.
\end{proof}

\begin{lem}\label{gend:root}
Let $H+xy$ be $2$-connected, $xy\notin E(H)$, with nonroot degrees
at least $d\ge3$ and $H-\{x,y\}$ in a counterexample $G$.
Then $w_3(\mathcal L_H(x,y))\ge2d-5$ unless $d=4$ and a
component off the roots is a triangle complete to both.
\end{lem}
\begin{proof}
Every nonempty subgraph $F$ of $G$ with $\delta(F)\ge r\ge3$ has
order at least $2r$. Otherwise every edge lies in a triangle.
Fix one, $abc$. The set $U$ of outside vertices seeing two of
$a,b,c$ is independent by exclusion of $K_4,W_5$. Counting edges
out of the triangle and then bounding the degree of a member of
$U$ gives
$r-2\le3(r-2)-(|F|-3)\le|U|\le|F|-1-r\le r-2$.
Hence the remaining $r-2$ vertices see all of $U$ and one
triangle vertex each. Let $u\in U$ see $a,b$. Some remaining $v$
sees $c$ by degree. If $w\in U$ sees $b,c$, then $abu,cwv$ form
a prism. Thus by symmetry all of $U$ see $a,b$. The remaining
vertices all see $c$ and contain an edge by degree. Its ends
with $a,b$ form the matched part of a $D_3$ opposite $c$ and two
members of $U$.

Use Lemma~\ref{apaths} for $d=3$. Otherwise reduce to $3$-connectivity
by Lemma~\ref{minside}. For $d=4$ apply Lemma~\ref{t5}(ii).
Since $K_4$ is forbidden off the roots, only $x,y$ can bound an
exceptional triangle. For $d\ge5$ assume $|H|<2d$ by Lemma~\ref{t5}(i).
The observation off the roots gives $|H|\ge2d-2$ and forces a
common neighbor by taking $r=d-1$ if none. Thus Lemma~\ref{t5}(i)
gives $w_3(\mathcal L_H(x,y))\ge\min\{2d-5,|H|-3\}=2d-5$.
\end{proof}
If all edges from one root to the interior belong to $G$, we call
it original. Then the exceptional triangle would give $K_4$.

\subsection{Paths in graphs without triangles or diamonds}\label{triroot}
Our choice of complete bipartite subgraphs and the contractions
below follow the proofs in~\cite{GHLM} and~\cite[Lemmas 4 and 5]{LZ}.
Write $\mathcal A_m$ for a set $\{a,a+2,\ldots,a+2m-2\}$
and $\mathcal D_j$ for a pair $\{b,b+j\}$. The initial terms may
vary from one occurrence to another. Then $\mathcal A_m+\mathcal A_n$
is an $\mathcal A_{m+n-1}$ and $\mathcal A_m+\mathcal D_4$ is an
$\mathcal A_{m+2}$ if $m\ge2$.

\begin{lem}\label{ra:ex}
If $H+xy$ is 2-connected of order at least four, nonroots have degree at least three
except possibly one $p$ of degree two with nonadjacent neighbors, and $H-y$ is
triangle-free or $H$ diamond-free, the $(x,y)$-lengths off $xy$ give $\mathcal D_2$ or $\mathcal D_4$.
\end{lem}
\begin{proof}
Suppress $p$ if present, join the roots and use Lemma~\ref{minside},
restoring a subdivision on a link or inside the side. For $K_4$,
deleting the boundary edge gives a diamond with a triangle missing
$y$, and subdividing any remaining edge gives lengths two and four.
Otherwise use the argument after Lemma~\ref{nonsep} at the boundary edge.
\end{proof}

\begin{lem}[Li and Zhan {\cite[Lemma 4]{LZ}}]\label{lem:lz}
Let $H+xy$ be $2$-connected and $H-x$ be triangle-free.
If $d_H(v)\ge3$ for every $v\in V(H)\setminus\{x,y\}$, then
$H-xy$ contains two $(x,y)$-paths whose lengths differ by two.
\end{lem}

\begin{lem}\label{ra:main}
Let $H+xy$ be $2$-connected with $xy\notin E(H)$.
Let $H-x$ be a subgraph of a counterexample and let
$d_H(v)\ge d$ for $v\ne x,y$.
\begin{enumerate}[label=\textnormal{(\Alph*)}]
\item If $d\ge3$ and $H-x$ is triangle-free, then $\mathcal L_H(x,y)$
contains an $\mathcal A_{d-1}$.
\item If $d\ge4$ and $H-x$ is diamond-free, then
$w_2(\mathcal L_H(x,y))\ge2d-4$.
\end{enumerate}
\end{lem}
\begin{proof}
We induct on $(d,|H|)$. Lemma~\ref{minside} reduces us to
$H^+=H+xy$ $3$-connected, retaining $x$ as first root if present.
At $d=3$ use Lemma~\ref{lem:lz} for (A). For later use in (B),
unless the reduced graph is $K_4$, Lemmas~\ref{t5}(iii)
and~\ref{apaths} give $\mathcal D_2$ or both $\mathcal D_1$
and $\mathcal D_3$. The exception is impossible if $H$ itself
is diamond-free. Two such length sets add to give width at least
four with gaps at most two, by using $\mathcal D_1+\mathcal D_3$
or $\mathcal D_2+\mathcal D_j$ with $j=2,3$. The latter also
works for $j=4$.

For $d\ge4$ put $H_0=H-\{x,y\}$, $X=N_H(x)$ and $Y=N_H(y)$.
If $X=V(H_0)$, take a longest path $P$ from $y$ in $H-x$,
ending at $z$. A length of at least $2d-3$ suffices by appending
$x$ to all nontrivial initial segments. Otherwise the $d-1$ or
more neighbors of $z$ lie among at most $2d-4$ preceding vertices,
so include successive vertices $u,w$. Rotate at $u$ to end at
$w$. Both end neighborhoods lie on $P$ and meet only at $u$ by
diamond-freeness. Their union has size at least $2d-3$, hence
covers $P$. Thus $u=y$, since its predecessor would complete a
diamond on $u,w,z$. Every longest path from $y$ therefore ends at
a common neighbor of its first two vertices. Rotating at a third
neighbor of $z$ other than $y$ and its predecessor keeps the first
edge but changes the end, again giving a diamond.

Choose disjoint $S,T\subseteq H_0$ with all edges between them,
$T\subseteq X$, $1\le s=|S|\le t=|T|$, $t\ge2$, $Y\not\subseteq S\cup T$,
and $S\cap X\ne\emptyset$ if $s=t$.
If this is impossible, take a shortest path in $H-x$ from $y$ to $H_0-X$, ending in
component $A$ there, with penultimate vertex $z$. Take an end block
of $A+z$ away from $z$, with cut vertex $b$ (possibly $z$) and interior $W$.
No $v\in W$ sees two of $X-z$. Otherwise they and $v$ contain $Y$.
For $z=y$, $v$ then uniquely attaches $y$ to $A$, a cut vertex
(a singleton $A$ sees three of $X$, allowing a different pair).
Otherwise $Y\subseteq X$ equals that pair, forcing $z\in Y$.
Adjoin a root representing $X-z$ opposite $b$, preserving degrees.
Joining gives 2-connectivity since $W$ sees $X-z$ by 3-connectivity.
Induct, enter via $X-z$ in two steps and continue to $z$ off $W$,
then back along the chosen path, whose earlier vertices miss $A$.

Maximize $s$. If $t>s$ is possible, choose such an $S$ and
maximize $t$ for this $S$. Otherwise maximize $|S\cap X|$.
Let $R=\{x\}\cup S\cup T$, and let $C$ be the component of $H-R$ containing $y$.
For $v\in H_0-R$ with $Y\not\subseteq R\cup\{v\}$,
$d_{S+x}(v)\le s$, $d_{T+x}(v)\le s+1$.
Otherwise enlarge $T$, or add $v$ to $S$, retaining $s+1$ neighbors
in $T$ if $v\in X$, $s+2$ otherwise. When $s=t$ a vertex seeing
$x,T$ in full replaces a member of $S-X$ or gives $(T,S+v)$.
In (A) no vertex sees both parts. In (B) such a vertex sees just one in each.

Let $|C|\ge3$. Take an end block away from $y$ with attachment
$c$ (possibly $y$). Its interior $W$ satisfies the bounds and sees
at least two vertices of $R$. Take $A\subseteq W$ as in the
first applicable row. Alternation gives the listed lengths from
$x$ to each $v\in A$.
\[
\begin{array}{c|c|c|c}
 &v\in A\text{ if}&m&\text{lengths}\\ \hline
 s=t=2,\ \max_W d_R=3& d_R(v)=3&3&1,3,5\\
 s=t&v\text{ sees } S\cup T&s&3,5,\ldots,2m+1\\
 t>s,\ W\text{ sees }T&v\text{ sees }T&s+1&2,4,\ldots,2m\\
 t>s\ge2&v\text{ sees }S&s&3,5,\ldots,2m+1
\end{array}
\]
In each row $A\ne\emptyset$ and $d_R(v)\le m-1+\mathbf1_{v\in A}$
on $W$.
If $m\ge d-1$ continue to $c$, then to $y$ off $W$.
Otherwise adjoin a root seeing $A$ opposite $c$, giving degree
$d'=d-m+1\ge3$ and 2-connectivity on joining (the block cannot be an edge).
Induction with the first edge replaced by prefixes suffices since widths add.
In (B) at $d'=3$, adding $\mathcal D_2$ or $\mathcal D_3$
to the $m$ prefix lengths suffices. Only the whole $K_4$
remains, since the new root cannot bound a proper side of the
block, and such a side would contain a diamond off the root.

Then $W=A=\{u,v\}$ is an edge, both seeing $m$ vertices of $R$
with only $x$ possibly shared, since $uvc$ is a triangle.
Row one gives a prism on $u,v$ and their disjoint cross pairs,
excluded by Lemma~\ref{corethm}.
Rows two and four give $[4,2d-1]$ to $c$, plus two or three since
both neighborhoods cannot lie in $S$. Row three gives $[3,2d-2]$,
so assume both miss $x$. Each sees $T$, say $u$ twice
(a mixed neighborhood requires $s=1$ and only one uses $S$).
Thus $t\ge m+1$. Alternate via $T$ using $u$ first between
two neighbors, then all of $S$, ending at a neighbor of $v$.
Append $vc$ for $2d-1$.
Thus $S=\{a\}$ and every $W$ sees $x,a$, at most one per vertex,
missing $T$. From any $h\in W$ to $c$ apply induction at $d-1$
(for $d=4$ in (B) use the preceding case of degree three).
Choose $h$ seeing $a$. It suffices to have $\mathcal D_2$ from $x$ to $a$.

In another component $F$ of $H-R$, if $u$ sees $t,t'\in T$,
use $xta,xtut'a$.
Otherwise represent $T$ by a root opposite $a$ if $F$
sees $a$, or isolate one attachment in $T$ opposite the rest.
Alternatively use another such $W'$ with roots $x,a$, omitting
its cut vertex $c'$ and keeping the tail off $W'$.
Omitting only $x$ or $c'$ gives 2-connectivity on joining
by 3-connectivity. Extend $T$ ends to $x,a$.
Use induction in (A) and the degree-three argument in (B),
where $\mathcal D_3$ also suffices.
In a $K_4$ exception the two interior vertices $u,v$ are
adjacent and both see the omitted vertex. In $W'$ this gives a diamond with $c'$ and the boundary
vertex different from $x$. In $F$ neither boundary vertex represents
$a$ by the bounds above. Exactly one represents $T$ vertices by
diamond-freeness and the one-neighbor restriction. With $t_0\in T$
seeing $u$ and other boundary $q$, take $xuq,xt_0uvq$ then continue
along the fixed link to the other root and restore.

Thus $H-R=C$ is a block chain. Let $M=C-W$ and take $h$ seeing $x$.
Each member of $T$ sees at least $d-3$ of $M$ since $T$ induces
maximum degree one, collectively at least two lest an edge lie
in two triangles. Defer the case $d=4$, $H[T]=K_2$. Restore $T$ to $M+cy$
($2$-connected or an edge), including $a$ at $d=4$. This gives 2-connectivity since for $d\ge5$
each attaches twice, otherwise the star survives each deletion
with all pieces attached. Off $a,c,y$ degree three remains.
Off $cy$, Lemma~\ref{ra:ex} gives $\mathcal D_2$ or $\mathcal D_4$, enough with $\mathcal A_{d-2}$
or width $2d-6$ for $d\ge5$, supplemented in (B) at $d=4$ by
$\mathcal D_1$ or $\mathcal D_2$ from Lemma~\ref{apaths} excepting $a$.

Only $d=4$ in (B) with $T=\{t_1,t_2\}$ and $t_1t_2$ an edge remains.
If a noncut vertex $z\ne c,y$ of $M$ sees $x,t_i$, take
$xt_i a,xzt_i t_{3-i}a$ with a tail avoiding $z$.
Otherwise each such vertex loses at most one neighbor in $M$
by the bounds and diamond-freeness, so any 2-connected block
gives $\mathcal D_2$ or both $\mathcal D_1,\mathcal D_3$ between entry and exit.
If $M$ is a path, label neighbors of $t_i$ there by $i$.
Every internal vertex must be labeled except possibly a sole
neighbor of $y$ in $C$. Thus successive distinct labels occur
at distance one or two. Detour via $t_1,t_2$ or $t_1,a,t_2$ to gain two.

It remains that $V(C)=\{w,y\}$. Let $r=d-2\ge2$. Then $d_R(w)\ge r+1$.
If $w$ sees $S$ but misses $T$, then $s\ge r$ and
alternation followed by $wy$ gives $4,6,\ldots,2s+2$,
plus two if $s=r$. Seeing both parts requires (B),
$r=2$, $w\in X$, giving $2,4,6$ similarly if $s\ge2$.
For $S=\{a\}$ let $w$ see $t_0\in T$.
The triangle $awt_0$ forces any $b\in Y-w$ into $T-t_0$.
Exchanging $b,w$ preserves the choice, so $b$ misses the outside
or the preceding case applies. Degree then forces a neighbor
$t_1\in T-t_0$ of $b$, giving $xwy,xt_0awy,xt_0wat_1by$.
Thus $q=d_T(w)\ge r$, equality forcing $w\in X$.
Alternating through $T$ to $wy$ gives $\mathcal A_{\min(s+1,t)}$,
so assume $\min(s+1,t)\le r$.
Equality $s=t$ forces $s=t=q=r$ and starting via $S\cap X$
gives $4,6,\ldots,2r+2$ besides $xwy$.
Hence $t>s$, $U=S+w$, $h=|U|\le r$.
If $b\in T\cap Y$ and $t\ge s+2$, add $w$ to $S$ retaining
$s+1$ neighbors in $T-b$ for $w\in X$, $s+2$ otherwise,
unless $s=r-1$ and $w$ sees $b$. Extend $2,4,\ldots,2r$ via $b$ by
alternating through $r-1$ members of $T-\{a,b\}$ and all of $S$,
ending with $awby$ for $a\in N_T(w)-b$.

Let $Y\subseteq U$. For $z\in Y-w$ take $U-z$ and $N_T(w)$.
The latter set is maximal since $N_{H_0}(w)=N_T(w)$, and $q>s$.
If $q<t$ or $z$ sees $H_0-U-T$, the new component of $y$ has
order at least three. Thus $q=t$ and $Y$ misses $H_0-U-T$. In particular $Y\subseteq X$
if $t=r$. By diamond-freeness $U,T$ are independent. Each vertex
of $T$ needs a neighbor in some component $F$ of $H_0-U-T$.
Vertices there see at most $h-2$ of $U$. For $h<r$ they see
at most $h$ of $T+x$ by maximality of $s$. For $h=r$
assume they see at most one of $T$. Otherwise insert such a
vertex between two neighbors as an extra member of $U$.
For $t>r$ this extends $3,5,\ldots,2r+1$ via $w$ to $2r+3$.
For $t=r$ besides two alternate between distinct members of $Y$
for $4,6,\ldots,2r$, using also the insertion for $2r+2$.
First suppose the roots chosen below give $2$-connectivity on joining.
If $h=r$ and $F$ sees $x$, use $x$ and a root representing $T$.
Degree four remains. Add $2,4,\ldots,2h$ from $T$ to $y$.
Lemma~\ref{apaths} suffices in (B), and
Lemma~\ref{lem:sum} with $d=3$ gives $\mathcal D_2$ in (A),
since adjacent nonroots have degree sum at least eight and three
consecutive lengths include two differing by two.

Otherwise if $F$ sees two of $T$, isolate one opposite the rest.
The loss is at most $j=\min(h-1,r-2)$. For $h=r$ only
neighbors in $U-Y$ are lost. For $h<r$ use the bounds above,
observing that a mixed neighborhood costs at most two and requires
$h\ge3$. Induct at $d-j$ and add $3,5,\ldots,2j+3$
by entering directly from $x$ and alternating to $w,y$,
since $t\ge j+2$.
If joining fails, take an end block in $F$ whose interior misses
both groups, using its attachment opposite $U-Y$ with a fixed
connector to $T$. If neither choice applies take $F$ with its
sole attachment in $T$ opposite $U-Y$. In both cases $U-Y$ is seen
and joining gives 2-connectivity since only $x$ is ignored. Induct at
$d-h+2$. Add $4,6,\ldots,2h$ via $x$ at the $T$ end and by
alternating from $U-Y$ to $w,y$.

If $Y\not\subseteq U$, then $h=t=q=r$ and $w\in X$.
Now $Y=\{w,b\}$ with $b\in T$ since $H-x$ has no diamond.
Thus (B) applies. We have two besides
$3,5,\ldots,2r+1$. No outside vertex sees $x,T$, else enter
through it for $2r+2$. Enlarge $U$ to all of $H_0$ seeing all
of $T$. No outside vertex sees two of $U$, else order $r$
members with those neighbors consecutive, insert it between
them and fill all remaining gaps and ends with $T$, ending at $b$
for $2r+2$.

Some component $F$ outside $U,T$ sees $u\in U-w$ by degree.
It misses $w$. Each vertex has at most $r-1$ external neighbors, since one
seeing $U$ has at most one more. Indeed for $r=2$,
$T=\{b,e\}$, a vertex $z$ seeing $u$ and $x,b,e$ respectively
gives six by $xzuewby,xbzuewy,xezubwy$.
Identify the attachments other than $u$ to a root opposite $u$.
Joining gives 2-connectivity with degree four by 3-connectivity.
Induct and add $4,6,\ldots,2r$. For restored endpoint $x$
alternate from $u$ to $b,y$, starting at four.
For $z\in U$ prepend $xtz$, $t\in T-b$, avoiding $t,z$
in the alternation. For $z\in T$ prepend $xz$ and alternate
from $u$ to $w,y$ avoiding $z$.
\end{proof}

\begin{lem}\label{dia:cyc}
A counterexample containing a triangle contains a diamond.
\end{lem}
\begin{proof}
Otherwise each vertex off a triangle $T$ sees at most one vertex
of $T$. In the graph induced by $T$ and a component of $G-T$,
contract an edge of $T$ to $x$, let $y$ be the third vertex and
delete $xy$. Adding $xy$ gives $2$-connectivity since $G$ is
$3$-connected. Degrees off $x,y$ are unchanged. Close the paths
of Lemma~\ref{ra:main}(B) in $T$ by one or two edges for $2k-2$
consecutive lengths.
\end{proof}

In a triangle-free counterexample $G$, we have $k\ge4$ and
$3$-connectivity by Lemma~\ref{cutall}. Lemma~\ref{ra:main}(A)
gives $\mathcal A_{k-2}$ in a $2$-connected block with nonroot
degrees at least $k-1$. Two such progressions suffice with either
closing parity available, since $2k-5\ge k-1$. One suffices
with $\mathcal D_2$ or $\mathcal D_4$ of the required parity.

Let $H\subseteq G$ be nonbipartite and $2$-connected, $R=G-H$,
and suppose $d_H(v)\le2$ on $R$. A vertex of
$D_H=\{v\in R:d_H(v)=2\}$ represents the \emph{type} $N_H(v)$.
Lengths between types are those joining representatives through
$H$, independently of the representatives chosen. A set satisfies
$(*)$ if for each parity it contains a pair of that parity
differing by two or four.

\begin{lem}\label{outside}
Let $F$ be a component of $R$. Suppose each family of at least
two types in $F$ contains a pair giving $\mathcal A_3$ of both parities
or splits into two nonempty classes such that the types in one
class share a neighbor and the lengths common to all pairs
across the classes satisfy $(*)$. If $k=4$, $|F\cap D_H|>2$
and no pair in $F$ gives $\mathcal A_3$ of both parities, require
$\mathcal D_2$ of both parities across the classes. Then $F$ is $2$-connected
and contains at most one type.
\end{lem}
\begin{proof}
For $k=4$ no two types in $F$ give $\mathcal A_3$ of both parities,
since any path in $F$ joining their representatives would suffice.
If $F$ is 2-connected and contains at least two types, prescribe the
indicated pair at degree $k-2$ for $\mathcal A_{k-3}$, or adjoin roots
seeing the respective groups for $\mathcal A_{k-2}$. Joining gives
2-connectivity with the common neighbor representing one root.
Delete the added roots and join the ends of each resulting path through $H$.
If $F$ has a cut vertex, take two end blocks,
joining their attachments by a fixed path. Both are 2-connected
by $\delta(R)\ge k-2$. Each interior sees at least two vertices
of $H$. With at most one type it gives $\mathcal A_{k-2}$ to either of two
such vertices. If the interior misses $D_H$, use any attachment edge. Otherwise
adjoin a root adjacent to all vertices of $D_H$ in the interior and
replace it by either common neighbor.
If both interiors have at most one type, link distinct ends disjointly to an odd cycle
in $H$ for either parity.

Thus one interior has at least two types. For $k\ge5$ each block
gives $\mathcal A_{k-3}$. If the other interior misses $D_H$ it gives an
extra term, hence $2k-6\ge k-1$ terms as before. Otherwise choose
distinct types across the interiors. Their lengths satisfy $(*)$ by
the hypothesis for these two types.
Let $k=4$. For $|F\cap D_H|=2$ prescribe one of these vertices
and the cut vertex, excepting the other by Lemma~\ref{ra:ex}.
The opposite block gives $\mathcal D_2$ to either of two attachments.
Otherwise adjoin the two roots to the first block as before,
except its cut vertex in Lemma~\ref{ra:ex} and close with $\mathcal D_2$.
\end{proof}

Call two distinct vertices of $N_{V(H)}(F)$ pairable in $F$ if they can be
joined through $F$ by paths giving $\mathcal A_{k-2}$.
Suppose $F$ is $2$-connected and has at most one type.
If $F\cap D_H=\emptyset$, every two attachments pair. With type
$\{u,v\}$ either member pairs with each further attachment via
a root as above. If the type has at least two representatives,
then $u,v$ also pair. Prescribe one representative opposite the
other if there are just two, or opposite a root adjacent to all
the remaining representatives otherwise.

Suppose $r$ is the sole representative and $s\in F-r$ sees $u$.
Every vertex of $F-r$ has at most one neighbor in $H$, so every
nonroot of $(F,r,s)$ has degree at least $k-1$ in $F$.
Apply Lemma~\ref{ra:main}(A) to $F-rs$ with roots $r,s$ and
$d=k-1$. Adding $rs$ gives a $2$-connected graph, and $F-r$
is triangle-free. Appending $vr$ and $su$ gives an
$\mathcal A_{k-2}$ of $(v,u)$-path lengths. The same argument
applies if $s$ sees $v$. Thus if $u,v$ fail to pair, $r$ is
the sole neighbor in $F$ of each of $u,v$.

On an odd cycle $C$ numbered modulo $n\ge5$ consider types
$i=\{i-1,i+1\}$. For two types at cyclic distance $h\ge2$ we have
$h,h+2,n-h,n-h+2$. Replace the ends of either arc by the corresponding vertices of $D_C$,
optionally entering through the opposite neighbor and the original
end. This also works with only the first end replaced.
For $h\ge3$ combine both changes for $\mathcal A_3$ of each parity.
Adjacent labels give $n-1,n+1$ similarly and $3,5$ via
$1,0$ or $-1,0,1,2$ for labels $0,1$.
Thus Lemma~\ref{outside} applies to these types.
Indeed for $n=5$ all pairs give $3,5,4,6$ (use $4,0,1,2,3$
between labels $0,2$ for six). Otherwise labels pairwise within distance two lie in three
consecutive positions. For three labels isolate the middle one.

For related choices of induced odd cycles see~\cite{LM,GHLM}.
The use of two pairs of arcs below is similar to that in the proof
of Lemma~3.2 of Chu et al.~\cite{CKMP}.

\begin{lem}\label{co:main}
Every triangle-free $2$-connected graph $G$ with $\delta(G)\ge k\ge4$ has $EC(k)$.
\end{lem}
\begin{proof}
Since adjacent vertices have disjoint neighborhoods, $|G|\ge2k$.
Suppose $G$ is a counterexample. A shortest odd cycle $C$ is
induced and two neighbors on it of an outside vertex span a
two-edge arc, since replacing the even arc cannot shorten $C$.
Thus Lemma~\ref{outside} applies.

Pairable pairs from different components cannot alternate on $C$,
since the two ways of closing by disjoint arcs have opposite
parities. A component of type $i$ sees only $i-1,i,i+1$, since
we could prescribe a neighbor of a further attachment opposite
a root seeing all representatives, then close by $(*)$. All three positions occur
by $3$-connectivity. The extremes pair, since otherwise deleting
their sole representative and $i$ separates the rest of the
component from the remaining vertices of $C$. Delete the extremes.
A shortest
link from $i$ to the rest of $C$ uses another component. If it
has a type, its extremes are $i,i\pm2$, and otherwise all its
attachments pair. Either gives alternation. Thus $D_C=\emptyset$.
For several components delete successive attachments of one
bounding a nonempty gap. A shortest link between the open arcs
again gives alternation. If there is no gap every component sees
all of $C$, with the same contradiction.

Hence $G-C$ is $2$-connected. In what follows also allow $C$
two edges longer than a shortest odd cycle, with just one chord
spanning three edges, $G-C$ still $2$-connected and $D_C=\emptyset$.
Put $n=|C|$. Choose a shortest $C$-path $P=v_0\ldots v_\ell$
with nonempty interior $U$ outside $C$, minimizing next the
length $a$ of the arc between its ends of the same parity as
$\ell$. Number $C$ along this arc from $v_0=0$ to $v_\ell=a$.
Then $\ell\ge3$ and $n-a+\ell\ge n-2$, so $a\le\ell+2$.
Minimality excludes all extra edges incident with $U$ in
$H=G[C\cup U]$. Thus all vertices of $H$ except possibly $0,a$
see $R=G-H$ by degree.

We show that Lemma~\ref{outside} applies and that for each $v\in D_H$
there is a nonneighbor $u\in C-\{0,a\}$ such that the lengths of
the $(v,u)$-paths through $H$ satisfy $(*)$. Two neighbors of a vertex
of $R$ on $P$ must be two steps apart. A pair $v_i,j$, $j\in C-\{0,a\}$,
requires $i+2,\ell-i+2\ge \ell$ by minimality. This excludes triples.
For $\ell\ge5$ only types $\{v_{i-1},v_{i+1}\}$ remain.
Use the odd cycle through $P$ for the lemma. To the nearer
ear end, say zero, we have $i,i+2$ avoiding $a$.
Append either arc to any internal cycle position.
For $\ell=3,4$ see Appendix~\ref{ap:ears}.

Each component of $R$ is therefore $2$-connected with at most
one type. Suppose a component $F$ seeing all of $C-\{0,a\}$
has a type. Take the vertex $u$ provided above for this type.
Adjoin a root adjacent to all its representatives in $F$ and
choose a neighbor of $u$ in $F$ as the other root. This neighbor
is not a representative. Joining the roots gives $2$-connectivity,
and each nonroot now has degree at least $k-1$.
Lemma~\ref{ra:main}(A) at degree $k-1$ gives an $\mathcal A_{k-2}$.
Delete the added root from each path and close through $H$ using
$(*)$, a contradiction. Thus a component seeing all of
$C-\{0,a\}$ has no type.

Suppose $R$ has several components. Each sees at least two
vertices of $U$ by $2$-connectivity of $G-C$. In a component
seeing $C$, consider pairable pairs across $C,U$. They cover all
its attachments on $C$ and at least two on $U$. Indeed for a
mixed type $\{u,v\}$, $u\in C,v\in U$, each member pairs with
every other opposite attachment. If the only attachments are
$u,v,v'$ with $v'\in U$, then $u,v$ also pair. Indeed, if $u,v$
failed to pair, deleting their sole representative and $v'$ would
separate the rest of the component from $H-v'$, contrary to
$3$-connectivity.

Two disjoint such pairs from different components suffice, using
the subpath of $P$ and either arc of $C$. Thus if one component
gives pairs $(s,e),(t,f)$ with $s\ne t$ in $U$, every pair from
another component must meet both and hence end in $\{e,f\}$ on $C$.
If another component sees $C$, its two pairs likewise restrict
the first to $\{e,f\}$, although at least three cycle vertices attach.
Thus only one component sees $C$. Take an attachment $s\in U$ of
it and a pairable pair $u,v$ in another, which has at least three
attachments, all in $U$. On the cycle obtained from $P$ by
identifying its ends to $z$, link $s,z$ to $u,v$. Restore $z$
at the end $b$ used. The first component has no type, so $s$
pairs with a cycle attachment $e\ne b$. Close the two progressions
by either $(b,e)$-arc.

Thus $R$ is $2$-connected and $D_H=\emptyset$. Any two internal
arm vertices giving $(*)$ in $H$ now suffice. Denote the arm
lengths by $a,\ell,d=n-a$, interchanging the first two so
$a\le\ell$. At internal positions $i,j$ on these arms put
$p=a-2i$, $q=\ell-2j$. The routes via a single end differ by
$|p+q|$, those via the third arm by $|p-q|$, with opposite
parities for the two pairs. Use $(p,q)=(0,2)$ for even arms
and $(1,3)$ for odd arms with $a\ge3,\ell\ge5$.
For $a=\ell=3$ or $a=1,\ell\ge5$, take positions $i,1$ on the
last two arms with $\ell-2i=4-a$. The lengths are
$i+1,\ell-i+d-1,i+a+d-1,\ell-i+a+1$, giving differences four
and two within the parity classes.
Only $a=1,\ell=3$ remains. If $C$ is shortest, replace $01$
by $P$ and repeat, since $R$ is $2$-connected and $D_H=\emptyset$.
Otherwise write the chord as $h(h+3)$ modulo $n$. For $1\le h\le n-3$
join $v_1$ to $h+1$ via $v_2,1,\ldots,h$ then directly or
via $h+3,h+2$ for $h+2,h+4$, or backwards from zero
entered directly or via $v_2,1$ for $n-h,n-h+2$.
Otherwise reflect to $h=0,-1$. Enter zero as before and reach
$2$ backwards or in two steps using the chord for $n-1,n+1,3,5$.
\end{proof}

\subsection{Proofs of Theorem~\ref{thm:main} and Corollary~\ref{cor:main}}\label{sec:finish}\label{sec:edgeproof}

Let $G$ be a counterexample and choose $S\subseteq V(G)$ such
that $G[S]$ contains a $4$-cycle. Let $F$ be a component of $G-S$.
We use two ways of closing paths through $F$.

\noindent\emph{Contracting two sets.}
Choose disjoint subsets $S_1,S_2$ of $S$, each with a neighbor
in $F$. Adjoin two roots $r_1,r_2$ to $F$, joining $r_i$ to
precisely those vertices of $F$ that have a neighbor in $S_i$,
$i=1,2$. If at most one attachment is
omitted, joining the roots gives $2$-connectivity. Indeed after
deleting a vertex of $F$ each remaining component still sees a
root by $3$-connectivity, and deleting a root leaves $F$ connected.
Suppose each vertex of $F$ loses at most $\ell\le k-3$ neighbors
and all pairs across the sets admit lengths $[b,b+2\ell+2]$ in $G[S]$.
Lemma~\ref{gend:root} gives width $2k-2\ell-5$ with gaps at most
three, hence $2k-2$ consecutive cycle lengths, unless $k-\ell=4$
and $F$ is a triangle complete to both roots.
Then neither root is original and the lengths $2,3,4$ through
$F$ give $[b+2,b+2k-2]$. For $2\le b\le4$ this suffices with
the $4$-cycle.

\noindent\emph{Contracting one set.}
Let $A,Y$ partition $S$, with $F$ seeing both and $d_A\le2$ on $F$.
For $j\in Y$ put $\mathcal L_j=\bigcap_{a\in A}\mathcal L_{G[S]}(a,j)$
and for $v\in F$ put $m(v)=d_Y(v)+\max\{0,d_A(v)-1\}$.
Choose $b_m\in\{1,2,3\}$ for each $m>0$. Suppose that whenever
$m=m(v)>0$,
\begin{equation}\label{close}
 [b_m,b_m+2m]\subseteq\bigcup_{j\in N_Y(v)}\mathcal L_j .
\end{equation}
For $m=1$ this may be omitted if each $\mathcal L_j$ contains
five consecutive integers, allowing one exception when $|A|=1$.
Then $F$ is a triangle, each vertex sees both sets and
$m=k-3$ throughout, with $b_m=1$.

Indeed identify $A$ to $\alpha$ in $G[A\cup F]$ and simplify.
A vertex $v\in F$ loses exactly $m(v)$ neighbors. Take an end
block $B$ away from $\alpha$, with attachment $c$ and interior
$W$, using $c=\alpha$ for a single block. If $c=\alpha$, then
$W=F$ since $F$ is connected. Otherwise $W$ has no neighbors
outside $W+c$ except in $Y$. Thus $W$ sees $Y$, in at least two
vertices if $c\ne\alpha$ or $|A|=1$, by $3$-connectivity.
Put $M=\max_W m\ge1$. Extend paths from $v\in W$ to $c$ by a
fixed path of length $p$ from $c$ to $\alpha$ off $W$. Restoring
$\alpha$ and closing via $jv$ adds $p+1+\mathcal L_j$ to the
length for any $j\in N_Y(v)$. Thus under \eqref{close} we may add at each maximizer
$p+1+[b_M,b_M+2M]$, choosing $j$ separately for each term.

One path suffices if $M\ge k-1$. Otherwise $d_B\ge k-M\ge2$
on $W$, so $B$ is $2$-connected. If $M=1$ and \eqref{close}
was omitted, choose $j$ seen from $v\in W$ giving five consecutive
lengths. Lemma~\ref{gend:root} in $B-vc$ with original root $v$
gives $2(k-1)-5+5=2k-2$ consecutive cycle lengths.
Otherwise adjoin a root $z$ seeing precisely the maximizers.
Joining $zc$ gives $2$-connectivity and all nonroots have degree
at least $k-M+1$. Remove the first edge of each $(z,c)$-path
off $zc$. Lemma~\ref{gend:root} and \eqref{close} give
$2(k-M+1)-5+2M+1=2k-2$ consecutive lengths unless $M=k-3$
and $W=B-c$ is a triangle complete to $z,c$.
Then $c=\alpha$ by the exclusion of $K_4$, so $W=F$ and every
vertex sees $A$ and, by \eqref{close}, $Y$. The lengths
$[b_M+2,b_M+2k-2]$ again force $b_M=1$.

\begin{prop}\label{sh:qthree}
Let $xy$ be an edge, $X=\{x,y\}$ and let $G-X$ contain a $K_{p,q}$
with parts $Z,B$ of orders $p,q$, respectively. Let $T=B\cap N(x)\cap N(y)$
and $B_0=B-T$. Neither of the following holds.
\begin{enumerate}
\item $q\ge3$, $|T|\ge3$ and either $p\ge q-1$ or $p=q-2,T=B$.
\item $q\ge4$, $p\ge q-1$, $|T|\ge2$.
\end{enumerate}
\end{prop}
\begin{proof}
Consider (1) and then (2), maximizing $(q,|T|,p)$
lexicographically. Thus $|T|=2$ in (2). Alternation in $S=X\cup Z\cup B$
gives $4,6,\ldots,2q$ using $x$ and, for $p=q-2$, also $y$.
Hence $q\le k-1$. The set $Z$ misses $X$ since $W_5$ is forbidden. An edge in $Z$
gives $D_3$ in (1) and the first configuration in (2).
For $p=q-2$ enlarge $B=T$ to the set of all common neighbors
of $X\cup Z$, retaining $q$ for the original size of $B$.
For a vertex off $S$ write $(i,r,j,t)=(d_X,d_Z,d_B,d_T)$.
Then $r,j\le q-1$ by maximality and $\min(r,j)\le1$ since $W_5$
is forbidden. In (1) we have
\[
 i=2\ \Rightarrow\ t=0,\ r\le q-2,\qquad
 t\ge2\ \Rightarrow\ i=r=0,\qquad j>0\ \Rightarrow\ r\le1.
\]
For the first use the absence of $K_4$ and replace a member of $B_0$
to increase $|T|$, or enlarge $B$ if $B_0=\emptyset$. The second follows from $W_5,D_3^-$. For the last, a vertex seeing
two members of $Z$ and one of $T$ or $B_0$ gives $F_8$ or $F_{10}$
of Appendix~\ref{ap:cores}, respectively. Use $xy$, three members
of $T$ and two or three of $Z$, retaining the indicated neighbors.

In (2), $i=2$ forces $r=t=0$, and $rj>0$ forces
$\max(r,j)\le2$, else a $K_{3,3}$ with an edge in one part
contradicts (1). Thus in both cases for $A=X$, $Y=Z\cup B$ we
have $m\le q-1$. In (1) use $j\le q-3+t$ when $r\le1$.
For $p\ge q-1$ we have $[2,2q]$ to $T\cup Z$, $[3,2q]$ to $B_0$.
Start with $xa$ or $xya$, $a\in T$, then alternate in $B,Z$,
starting instead with $xayb$, $b\in T-a$, for $2q$ to $Z$.
Omit \eqref{close} for $m=1$ and take $b_m=3$ below $q-1$, $b_{q-1}=2$.
Failure requires (2) with a vertex $w$ seeing $X\cup B_0$.
Take such $w$ as singleton $A$ with $Y=S$, since its degree in $S$ is
$q$. Now $m=i+r+j\le q$, equality requiring $i>0$. We have
$[3,2q+1]$ to all and $1,2$ to $X$. Indeed prepend $wx$ to the
previous paths or prepend $wd$, $d\in B_0$, to reversed paths to $d$.
For three use $wyax$ and $wdzd'$ with $d'\in B_0-d,z\in Z$.
Use $b_q=1$, $b_m=3$ otherwise.
Thus $X$ misses the exterior, forcing $T=B,q=k-1$. Outside vertices
see at most one of $Z$, else insert one as a further member of $B$
to get $2k$. Take $F$ seeing $Z$ by degree. If it misses $B$ split
attachments without loss and close by $[4,6]$. Otherwise group
$Z,B$ for loss at most $q-2$. Odd paths close by $1,3,\ldots,2q-1$.
Thus Lemma~\ref{apaths} gives two even lengths differing by two,
closed by $4,6,\ldots,2q$ using $xy$.

Let $p=q-2$.
Here $d_S\le q-1$ outside $S$. Indeed $i+r\le q-1$ by enlargement,
and $j>0$ allows only $j$ neighbors or $j=1,i+r=1$. Seeing
$x$, $z\in Z$ and $a\in B$ gives the prism on $xyb$
and $uza$, with outside vertex $u$ and $b\in B-a$.
From $X$ we have $[1,2q-1]$ to $B$, $[2,2q-2]$ to $Z$.
Take $b_{q-1}=1$ since equality requires a neighbor in $B$,
and $b_m=2$ otherwise. An exceptional triangle needs $q$ neighbors
in $S$. For $q\ge4$ omit \eqref{close} for $m=1$.
Thus $X$ misses the exterior unless $q=3$ and some $t$ sees both $x,y$.
For $q\ge4$ take any two members of $B$ as $A$ and $Y=S-A$,
since $B$ has degree $q$ in $S$. Equality $m=q-1$ now requires
$q-1$ neighbors in $B-A$ as $X$ misses the exterior.
Use $b_{q-1}=2$, available since then $|B|\ge q+1$.
Otherwise use $b_m=3$, omitting \eqref{close} for $m=1$, by alternation.

Finally $q=3$, $Z=\{z\}$. No component sees both $X,B$. Group
them omitting $z$ for loss at most one and use $[1,5]$, since
a triangle would need three neighbors in $S$. Take $F$ seeing
$B$ by degree. Isolate one attachment there against the others,
omitting $z$ for the same loss. Close by $[2,6]$ if $|B|\ge4$
or $t$ exists (adjoin $t\notin F$ to $S$ and replace $xy$
by $xty$ for six).
Thus $|B|=3$ and $X$ misses the exterior, so $k=4$.
Choose $F$ seeing $z$, hence $B$. Odd external $z,B$-paths are
excluded as above. Thus $F$ is bipartite with all contacts in
one part (link $z,B$ disjointly to any odd cycle). Lemma~\ref{apaths} now gives two even lengths differing by two between
members of $B$, closed by two and four.
\end{proof}

For an edge $xy$ let $X=\{x,y\}$ and $Z_0=N_G(x)\cap N_G(y)$.
For distinct $a,b\in Z_0$ let $U=(N_G(a)\cap N_G(b))\setminus X$. Then $Z_0$ is independent, every vertex
outside $X\cup Z_0$ sees at most two members of $Z_0$ by Proposition~\ref{sh:qthree},
and $U$ misses $X$ by wheel exclusion.
Also, by Proposition~\ref{sh:qthree}(1), $K_{3,3}$ with an edge
added in one part is forbidden.

Let $H_0$ be the diamond with central edge $xy$ and tips $a,b$.
We define the following subgraphs by adding the listed edges
and their ends to the indicated base. Extra edges are allowed.
Each graph has cycles of lengths four and six. For six use
$xyazwbx,xazvwbx,xybzrcx,xyavzbx$ in $H_1,H_2,H_3,H_4$,
respectively. Thus for $k=4$ no $8$-cycle is possible in their
presence, excluding $J_2,\ldots,J_7$ by the last column.
\[
\begin{array}{c|c|l@{\qquad}c|c|l|l}
 &\text{base}&\text{edges}&&\text{base}&\text{edges}&8\text{-cycle}\\ \hline
 H_1&H_0&az,bz,aw,bw,zw &J_1&H_2&av&\\
 H_2&H_0&az,bz,aw,bw,zv,vw &J_2&H_2&uv,uz,uw&uwbyxazvu\\
 H_3&H_0&az,bz,xc,yc,rx,rc,rz &J_3&H_2&uv,ua,uz&uzvwbyxau\\
 H_4&H_0&az,bz,av,vz &J_4&H_2&uv,ux,uy&uvwbzayxu\\
 H_5&H_4&uv,uz &J_5&H_3&uc,ur&ucybzaxru\\
 &&&J_6&H_5&tb,tu,tz&tzbyxavut\\
 &&&J_7&H_5&tb,tu,tv&tvuzayxbt
\end{array}
\]
For each row below let $S=V(H)$, $Y=S-A$, writing strings
for sets. In addition to $K_4,W_5$, the prism and the augmented
$K_{3,3}$, exclude the graphs in $\mathcal F$, where $D$ denotes
an edge with three common neighbors. Here $d$ bounds $\min_A d_S$
from above and $\beta$ lists $b_1,b_2,\ldots$ in \eqref{close},
with $*$ for the allowed omission. If \eqref{close} fails at
$i\notin S$, then $N_S(i)$ contains one of the sets in the last
column. A dash precludes failure.
\[
\begin{array}{c|c|l|c|c|r|l}
 H&A&\mathcal F&d&\beta& (n_2,n_3,n_4)&\text{failures}\\ \hline
 H_1&a&\emptyset&4&*1&(15,0,0)&-\\
 J_1&xy&H_1&3&*2&(21,9,0)&-\\
 J_1&xy&C_8&3&*2&(3,0,0)&-\\
 J_2&u&H_1,J_1&4&*31&(28,24,1)&-\\
 J_3&u&H_1,J_1,J_2&3&*31&(28,25,1)&-\\
 J_4&u&H_1,J_1,J_2&3&*31&(28,31,10)&-\\
 J_5&u&H_1&3&*31&(28,25,4)&-\\
 H_3&cr&H_1,J_5&3&32&(20,8,0)&-\\
 H_3&cr&C_8&3&32&(3,0,0)&-\\
 H_2&xy&H_1,J_1,J_2,J_3,J_4&3&32&(21,11,0)&xy,\ abv\\
 H_2&xy&C_8&3&32&(4,1,0)&abv\\ \hline
 H_1&xy&D,H_2&3&31&(13,0,0)&-\\
 H_4&xy&D,H_1,H_2&3&31&(14,5,0)&vz\\
 H_5&xy&D,H_1,H_2&3&32&(19,12,0)&buz,\ buv\\
 J_6&xy&D,H_1,H_2&3&321&(24,14,0)&-\\
 J_7&xy&D,H_1,H_2&3&321&(25,17,2)&-
\end{array}
\]

To verify $d$, add
each missing edge at $A$ separately and discard graphs containing
an excluded subgraph. The only possibilities are $ux,uy$ in
$J_2,H_5,J_6,J_7$, $uz$ in $J_5$, and $vx,vy$ in $H_2$.
In each two-edge list the edges cannot occur together, by the
augmented $K_{3,3}$ with parts $\{x,y,z\},\{a,b,u\}$ in $J_2$
(replace $u$ by $v$ in $H_2$) and by $D$ in the last three rows.

For each induced subgraph $Q$ of $H$ let $L_Q(s,t)$ be the set
of $(s,t)$-path lengths. Partitioning by the first edge gives
$L_Q(s,s)=\{0\}$ and
$L_Q(s,t)=\bigcup_{w\in N_Q(s)}(1+L_{Q-s}(w,t))$ for $s\ne t$,
where adding an integer translates a set. Extra edges preserve
paths, so $\bigcap_{s\in A}L_H(s,t)\subseteq\mathcal L_t$.
In the starred rows all these intersections contain five
consecutive integers except possibly at $b$ in the first row and
$v,z,v$ in $J_2,J_3,J_4$, respectively.

Start with all singletons of $S$. At stage $j\ge2$ take each
$j$-set $N$ all of whose $(j-1)$-subsets survived. Retain it if adjoining a
vertex with neighborhood $N$ to $H$ creates no excluded graph. To test containment, assign
the vertices of the excluded graph in decreasing degree order,
at each step trying every unused vertex of at least the required
degree adjacent to the images of all previously assigned neighbors.
A complete assignment is exactly a copy. The counts $n_j$ of
retained sets are displayed for $2\le j\le4$ and $n_5=0$.
This suffices since exclusion is inherited by subsets.
For each retained $N$ including singletons put
$m=|N\cap Y|+\max\{0,|N\cap A|-1\}$. Skip zero and starred entries.
Mark $N$ if $m$ exceeds the length of $\beta$ or \eqref{close}
fails with $N_Y(i)=N\cap Y$ using the computed intersections.
The last column records the inclusion-minimal marks.
For example in $H_4$ the
lengths to $a,b$ are $[1,5]$ and to $v,z$ are $[2,5]$.
The set $xy$ is excluded by $D$ and $abz,abv$ by $H_1,H_2$.
Thus only $vz$ is minimally marked.

In the $H_2$ rows the only retained set containing $xy$ is $xy$
itself, possible only in the first of these rows. Below the line, a triangle
exception requires unmarked sets meeting both parts with $b_m=1$. The only possibilities are $avx,avy$ for $H_4$
and $atvx,atvy$ for $J_7$. In either case all three triangle
vertices would see $a$, giving $K_4$.

Whenever $d<k$, some component outside $S$ sees $A$ and hence also
$Y$ since $|A|\le2$. Apply the one-set argument to this component.
For $k\ge5$ the upper rows successively exclude $H_1,J_1,\ldots,J_5$
and $H_3$. Indeed a singleton $A$ precludes the triangle by $K_4$,
and otherwise no $b_m$ is one. For $k=4$ use the $C_8$ rows to
exclude $J_1,H_3$.

Suppose $H_2$ occurs. Enlarge $\{z,w\}$ to $Z=N_U(v)$ and
take $A=X$, $Y=\{a,b,v\}\cup Z$. An outside vertex $i$ sees at
most two of $Z$ by Proposition~\ref{sh:qthree}(2) with opposite
four $a,b,v,i$. Choose $z,w$ to include all these neighbors.
The $H_2$ rows apply without changing $m(i)$, and $abv$ is
impossible by the definition of $Z$. Also $Z$ misses $X$, so the
degree bound still applies. Thus a component seeing $X$ contains
a vertex $t$ seeing just $x,y$ in $S$, and $k\ge5$.
Group $X$ against $\{a,b\}\cup Z$, omitting $v$.
The loss is at most one by $m\le2$ and the restriction on common
neighbors of $x,y$. Close by $[2,6]$ across.
So this component attaches precisely at $x,y,v$. Delete $t$ and take a
remaining component seeing $v$. By $3$-connectivity it sees $X$. Group $X$ against $v$.
Omitting $t$ costs at most one by $K_4$ exclusion. The paths $xazv,xyazv,xbyazv,xybzawv,xtyazbwv$ and their reflections give $[3,7]$,
excluding $H_2$.

\begin{prop}\label{bka:order}
No counterexample contains a diamond.
\end{prop}
\begin{proof}
Suppose $|Z_0|\ge2$. If every pair has $U=\emptyset$, exterior
vertices see at most one of each of $X,Z_0$. Take a component seeing
$Z_0$ by degree. If it misses $X$ split its attachments and use
$[2,4]$. Otherwise group $X,Z_0$ and use $[1,3]$ without loss.
The exceptional triangle sees three distinct members of $Z_0$ by
$K_4$ and wheel exclusion. Join two in four steps through the
triangle and close by two and four, supplementing the 4-cycle.
So fix $a,b$ with $U\ne\emptyset$.
Suppose $c\in Z_0\setminus\{a,b\}$. Take $A=\{a,b\}$ and $Y=\{x,y,c\}\cup U$. Exterior vertices
see at most one of $A$ and one of $U$ by construction and exclusion
of $H_2$. No triple in $Y$ is seen. A common neighbor of
$x,y$ belongs to $Z_0$, and a common neighbor of $x,c,z$ with
$z\in U$ gives $H_3$.
From $A$ we have $[1,5]$ to $X$, $[2,5]$ to $c$ and
$\{1\}\cup[3,5]$ to $U$. Use $b_1=3,b_2=1$.
A component seeing $A$ is a triangle $rst$, $k=5$, giving $4,6,8$.
Each sees $U$ since seeing $a,x,y$ or $a,x,c$ gives $K_4$ or
a wheel. If $r,s$ see $a$, their neighbors $z,w$ in $U$ differ
since $K_4$ is forbidden. Use $xcyazrtswbx$ for ten.

Thus $a,b$ miss the exterior and $|U|\ge k-2\ge2$.
Use $A=U$, $Y=\{x,y,a,b,c\}$. Some component sees $U$ since each member
sees at most one other by wheel exclusion. If it misses $Y$ split
attachments without loss by exclusion of $H_2$ and close by
$zaxbw,zaxybw,zaxcybw$. Otherwise $m\le2$ and every pair in
$Y$ seen meets $X$. Use $b_1=3,b_2=2$ by $[2,6]$ from $U$ to
$X$ and $[3,6]$ to $c$ using a second member of $U$.
Thus $Z_0=\{a,b\}$ for every edge with at least two common neighbors.

Hence $D$ is excluded. The first row below the line now excludes
$H_1$, so $U$ is independent. Group $X$ against $\{a,b\}\cup U$.
A component seeing $X$ exists by degree at $x$ and sees the other
set by $3$-connectivity. For $z\in U$, the following paths give
lengths $[2,4]$ across the two sets, up to interchanging $x,y$
and $a,b$ independently.
\[
\begin{array}{c|ccc}
\text{ends}&2&3&4\\ \hline
x,a & xya & xbya & xybza\\
x,z & xaz & xyaz & xbyaz
\end{array}
\]
Thus some vertex loses a neighbor. It cannot see both $x,y$,
both $a,b$ or two members of $U$, by the definition of $Z_0,U$
and exclusion of $H_2$. Up to symmetry it sees $a$ and $z\in U$,
giving $H_4$.

The remaining rows apply with $d=3<k$. As the triangle exception
has been ruled out, $H_4$ forces a vertex seeing $v,z$, giving
$H_5$. This in turn forces $J_6$ or $J_7$, both excluded by the
last two rows.
\end{proof}

{\bf Proof of Theorem 1.1}

Suppose $G$ is a counterexample. By Lemma~\ref{cutall}, $k\ge4$.
Lemma~\ref{co:main}
gives a triangle and Lemma~\ref{dia:cyc} a diamond, contrary
to Proposition~\ref{bka:order}.
\hfill$\Box$

{\bf Proof of Corollary 1.3}

Let $f=(2t+1)/2$. A smallest counterexample $F$ must be a
single block. Indeed cycles lie in blocks and summing their bounds
gives $f\sum_B(|B|-1)=f(n-c)$ for $c$ components, with equality
in the conjecture precisely for $c=1$ and all blocks $K_{2t+1}$.
The bound $\binom n2$ settles $n\le2t+1$, since $K_{2t+1}$
has just $t-1$ even cycle lengths. Thus $n\ge2t+2$.
For each $v$, minimality gives $d_F(v)\ge f(n-1)-f(n-2)=f$,
so $\delta(F)\ge t+1$. For $t\ge2$ the proof of
Theorem~\ref{thm:main} with $k=t+1$ now applies. For $t=1$,
a chord or an ear of a cycle gives a theta, hence an even cycle.
Thus $F$ is a cycle, but $n<3(n-1)/2$.
\hfill$\Box$

\medskip

\noindent\textbf{Declaration of AI Use.} ChatGPT 6.3 Astra Pro was used to assist in developing the proof.
The authors take full responsibility for the mathematical content of the manuscript.

\noindent\textbf{Competing Interests Statement.} The authors declare none.

\noindent\textbf{Data Availability Statement.} No data was used in this research.

\noindent\textbf{Acknowledgment.} This research was supported by the NSFC grant 12271170 and Science and Technology Commission of Shanghai Municipality
 grant 22DZ2229014.

\vskip 5mm
\centerline{\Large{\bf Appendix}}
\appendix
\section{Paths in small graphs}\label{ap:cores}

We check the cores in Lemma~\ref{corethm} and
Proposition~\ref{sh:qthree}, omitting the immediate case $K_4$.
Number the rim of $W_5$ cyclically from $1$ to $4$ and its hub $0$.
The prism has triangles $abc,xyz$ and edges $ax,by,cz$.
In $D_3^-$ take parts $\{0,1,2,3\}$ and $\{4,5,6\}$, add $01,23$
and delete $06$.
Then $G_3$ contains $D_3^-$ in the order $6102345$.
For $F_8$ start with the complete bipartite graph with parts
$\{0,1\}$ and $\{2,3,4\}$. Add an edge $xy$ with both ends adjacent
to $2,3,4$, and a vertex $u$ adjacent to $0,1,2$.
For $F_{10}$ take parts $\{0,1,2\}$ and $\{3,4,5,6\}$ instead,
join $x,y$ to $3,4,5$, retain $xy$ and join $u$ to $0,1,6$.

Compute $L_Q(s,t)$ by the first-edge recurrence in
Subsection~\ref{sec:finish} for all induced subgraphs in increasing
order of size. For each graph of order $m$ subtract the lengths
for each pair of distinct ends from $[3,m-1]$. Only three graphs
have exceptions. Length three is missing at $01,23$ in $D_3^-$
and at $xy,2u$ in $F_8$. Lengths three and five are missing at
$xy,6u$ in $F_{10}$. For example in $F_{10}-x$ each of $3,4,5$ reaches $y$ in
$\{1,3\}\cup[5,8]$ steps. Restoring $x$ adds one step or gives
$xy$ directly, leaving exactly $3,5$ missing.
For each such length $\ell$ the exceptional pairs
form a matching. If all distinct pairs across $A,B$ belong to
it, then $|A\cup B|=2$, so $h=3<m-\ell$. Closing paths between
the ends of any other edge gives all required cycles. The preceding
calculation gives a Hamiltonian path between each pair of distinct
vertices. For $m\ge6$, the neighborhood argument at the beginning
of the proof of Lemma~\ref{corethm} now supplies lengths one and
two whenever required. In $W_5$ any
pair has a common neighbor, and if no edge joins $A,B$ then
$A\cup B$ lies in an opposite rim pair, so $h=3$.

\section{Ears of length three or four}\label{ap:ears}
Keep the notation of Lemma~\ref{co:main}. The odd girth is at least
$g=\max\{5,n-2\}$. No vertex outside a $g$-cycle sees it twice,
by the shortest-cycle argument. We omit the attachment edges at
the ends of paths, which translates all lengths by the same amount.
Write $\langle u,v\rangle=\{u,u+2,v,v+2\}$.

Orient the three arms, of lengths $p,q,r$ in any order, from $0$
to $a$. Positions $h>0$ apart on the first arm give $h,p-h+q,p-h+r$.
Internal positions $i,j$ on the first two give $i+j,p+q-i-j$
via one end and $i+r+q-j,p-i+r+j$ via both ends.
Take the union over the choices of ends in each pair of types,
using only zero for coincident ends. Read indices modulo $n$.
Reflection interchanges $0,a$. Ignore empty classes and stop if
a pair gives $\mathcal A_3$ of both parities.

\smallskip
\noindent\textbf{The case $\ell=3$.}
The types are $X_i=\{v_1,i\}$ and their reflections
$Y_i=\{v_2,a-i\}$. The three-edge ear via $v_1$ and a representative
of $X_i$ gives an odd arc of length $|i|$ with $a\le |i|\le5$,
$|i|<n$, by minimality of $a$ and odd girth.
If $n-5\ge a$, replacing the backward five-edge arc from zero
by this ear for $X_{-5}$ gives a $g$-cycle seen twice by $v_2$.
The same excludes $X_{-3}$ when $(a,n)=(1,5)$.
For $a=5$ or $(a,n)=(3,5)$ the odd cycle through $P$ has length
$g$, excluding $X_a$. At $(5,9)$, $X_{-5}$ gives a $5$-cycle
through $v_1,v_2,5,4$. Thus for $a=5$ only $n=7$ remains,
with $\langle4,5\rangle$ between $X_{-5},Y_{-5}$.

For $a=1$ isolate $X_5$ first if present. The arm formulas give
\[
\begin{array}{c|l}
 \text{other type}&\text{lengths from }X_5\\ \hline
 X_{-1},X_1,X_3&2,4,6,n-4,n-2,n\\
 Y_{-3},Y_{-1},Y_3&1,3,5,n-3,n-1,n+1\\
 X_{-3}\ (n=7)&1,3,5,4,6,8\\
 Y_1,\ Y_5\ (Y_5\text{ only for }n=7)&\langle1,n-5\rangle
\end{array}
\]
For example $5$ to $v_1$ gives $6,n-4,n-2$ and $5$ to $v_2$
gives $5,n-3$. For $n\ge9$, replacing $0,\ldots,5$ via $X_5$
gives a $g$-cycle seen twice by $X_{-3}$, and $Y_5$ would close
the arc $5,\ldots,n-4$ in five steps through the representatives,
giving an $(n-4)$-cycle.

For $a=3$ and $n\ge9$, $X_{-3},Y_{-3}$ cannot coexist.
The cycle through $0,v_1,v_2$, a representative of $Y_{-3}$
and $6,\ldots,n-1,0$ has length $g$ and is seen twice by $X_{-3}$.
For $a=3$ and $n\le7$ the pairs still needing a split are,
up to reflection,
\[
\begin{array}{c|l|l}
 n&\text{pair}&\text{lengths}\\ \hline
 5&X_{-3},Y_{-3}&1,2,4,5\\
 7&X_{-3},Y_{-3}&2,6,5,7\\
 7&X_{-5},X_5&4,6,3,7\\
 7&X_{-5},Y_3\ \text{or}\ X_{-5},Y_{-5}&\langle2,5\rangle\\
 7&X_3,Y_3\ \text{or}\ X_5,Y_5&\langle1,4\rangle
\end{array}
\]
Indeed the other pairs give $[1,6]$, except for $X_{-5},X_{-3}$
and $X_3,X_5$ giving $[2,7]$, and $X_{-3},X_5$ giving $[3,8]$.
No triple has all pairs listed. In the first three rows the
two vertices of each type are joined by a three-edge path, so a
second representative would see the resulting $5$-cycle twice.
Hence $(*)$ suffices there.

In the remaining cases ($a=1$, or $a=3$ and $n\ge9$) separate
all $X_i$ from all $Y_j$ with $\langle1,n-a\rangle$.
Indeed $v_1,v_2$ give $1,n-a+2$. For $a=1$ they
also give $3$, and $v_2$ to $i$ gives $n-1$ for $i\ne1$
(reflect if needed and use the long arc for $i=j=1$).
For $a=3$ use $v_2$ to $5$ or cycle positions three apart for
$3,n-3$. Within the $X$-class all types share $v_1$.
Isolate $X_{-3}$ with $\langle4,n-a-1\rangle$ (use the six-edge
arc from $-3$ to $3$ for $a=3$). Every remaining pair gives
$\langle0,n-a-1\rangle$. Reflect for the $Y$-class.

For a single $X_i$ take position $2$ if $a=1$ ($3$ for $i=5$)
and $1$ otherwise. For $a=1$ the formulas give
$\langle3,n-1\rangle$ if $i<0$, $\langle1,n-1\rangle$ for
$i=1,3$ and $\langle2,n-2\rangle$ for $i=5$.
For $a=3$ they give $2,4,n$ and $n-2$ or $n-4$,
and for $a=5$ they give $1,5,2,6$.

\smallskip
\noindent\textbf{The case $\ell=4$.}
The types are $W=\{v_1,v_3\}$ and $Z_i=\{v_2,i\}$.
For $i\ne0,a$ the two alternative four-edge ears give
$i\equiv u\equiv a+v\pmod n$ with $|u|,|v|$ even, less than
$n$ and in $[a,6]$. Thus $u-v=a$ or $a-2n$.
For $a=6$ the $g$-cycle through $P$ excludes $W,Z_0,Z_6$,
leaving only $Z_3$ at $n=9$. For $a=4$ the only extra indices
are $1,3$ at $n=7$. Split $W$ from the $Z_i$ with
$\langle5,n-3\rangle$, then use $\langle0,n-4\rangle$ between
any two $Z_i$.

For $a=2$ put $I=\{0,2,-2,4\}$. The other indices form
$J=\{1\},\{-4,6,1\},\{-4,6\}$ for $n=5,7,\ge9$, respectively.
From $v_2$ to $0,4,6$ (the last for $n\ge7$) we get
$\{2,4,n\},\langle4,n-2\rangle,\langle6,n-4\rangle$.
With $Z_{-4}$ or $Z_6$, $W$ gives $5,7,9,n-5,n-3,n-1$.
Thus if $W$ occurs, separate $W$ and the possible $Z_1$ from
the types indexed by $I$ with $\langle3,n-1\rangle$.
Between $W,Z_1$ use $\langle2,n\rangle$. Without $W$ split
$I$ from $J$ with $\langle4,n-2\rangle$. Within $J$ use
$\langle6,n-4\rangle$. Within $I$ isolate $Z_0,Z_2$ successively
with $\langle0,n-2\rangle$, then use $\langle4,n-2\rangle$
for $Z_{-2},Z_4$.

For single types take $1$ up to reflection, except take $3$
for $Z_1$. The formulas give $\langle2,n\rangle$ for $W$,
$\langle1,n-1\rangle$ for $Z_0$, and $2,6,3,5$ for $Z_1$.
For $a=2$ use $3,7,n-3,n+1$ for $Z_4$ and
$\langle3,n-1\rangle$ for $Z_6$. For $a=6$ use $2,6,3,7$
for $Z_3$. All the indicated positions are nonneighbors off
$\{0,a\}$ and give $(*)$.

\end{document}